\documentclass[11pt]{amsart}
\usepackage{mathtools,amssymb,amsthm}
\usepackage[margin=1.03in]{geometry}
\usepackage{xcolor}
\definecolor{ink}{rgb}{0.05,0.24,0.40}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered=true]{hyperref}
\DeclareFontShape{OMX}{cmex}{m}{n}{<-> cmex10}{}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\gap}{\operatorname{gap}}
\newcommand{\KL}{\operatorname{KL}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\cE}{\mathcal E}
\newcommand{\cD}{\mathcal D}
\newcommand{\Ent}{\operatorname{Ent}}
\newcommand{\av}{\operatorname{av}}
\newcommand{\T}{\mathsf T}
\newcommand{\R}{\mathbb R}
\newcommand{\cA}{\mathcal A}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\dd}{\mathrm d}
\newcommand{\stage}[2]{\par\medskip\noindent\textbf{#1.}\enspace\emph{#2}\enspace}
\newcommand{\division}[2]{\clearpage\phantomsection
\addcontentsline{toc}{section}{#1. #2}
\begin{center}\large\bfseries\color{ink}#1.\quad #2\end{center}\medskip}
\allowdisplaybreaks[1]
\makeatletter
\renewcommand{\@maketitle}{%
  \normalfont\normalsize
  \renewcommand{\thefootnote}{\fnsymbol{footnote}}%
  \let\thanks\footnote
  \begin{center}
    {\LARGE\bfseries\@title\par}
    \vspace{.8em}
    {\large\authors\par}
    \vspace{.4em}
    {\normalsize\@date\par}
  \end{center}%
  \@setabstract
  \medskip}
\makeatother

\title[A phase transition for Glauber dynamics of colourings on random regular graphs]{%
  Mixing beyond uniqueness and a phase transition\\[3pt]
  for Glauber dynamics of colourings\\[3pt]
  on random regular graphs}
\author[Matthew Jenssen and Leon Schiller]{%
  LLM Output produced by Matthew Jenssen\thanks{%
  MJ was supported by a UK Research and Innovation Future Leaders
  Fellowship \mbox{MR/W007320/2}. MJ received access to ChatGPT Pro
  through OpenAI's academic researcher support program.}\enspace
  and Leon Schiller.}
\date{December 28, 2026}
\hypersetup{
  pdftitle={Mixing beyond uniqueness and a phase transition for Glauber dynamics of colourings on random regular graphs},
  pdfauthor={LLM Output produced by Matthew Jenssen and Leon Schiller.},
  pdfsubject={The transition from rapid mixing to non-ergodicity}}
\begin{document}
\raggedbottom
\begin{abstract}
We locate a transition from rapid mixing to non-ergodicity for
Glauber dynamics on the proper $q$-colourings of a uniformly random
$d$-regular graph on $n$ vertices. With high probability as
$n\to\infty$, the transition occurs at
\[
    q=\frac{d}{\log d-2\log\log d+\log 2+o_d(1)}.
\]
Above the transition, the spectral gap is of order $1/n$ and the
worst-case mixing time is $O_{d,q}(n^2)$. Below the transition, the chain is
non-ergodic all the way down to the chromatic number. The transition
lies strictly between the uniqueness and reconstruction thresholds
for colourings of the infinite $d$-regular tree.
\end{abstract}
\maketitle

\section{Introduction}

How many colours are needed for the Glauber dynamics on the
proper colourings of a random $d$-regular graph to mix rapidly?
For the class of all graphs of maximum degree $d$ the answer
is $d+2$, as conjectured by Jerrum~\cite{jerrum} and recently
established in a preprint of Shi and Shao~\cite{ss}. The
necessity of $d+2$ colours is witnessed by the complete graph
$K_{d+1}$. In any proper $(d+1)$-colouring of this graph every
vertex sees all $d$ other colours in its neighbourhood, and so
the dynamics cannot make a single move.

The chromatic number of a random $d$-regular graph is typically
$(1+o_d(1))d/(2\log d)$~\cite{kpw,ceh}. We show that on such
a graph the Glauber dynamics mixes rapidly with asymptotically
twice as many colours as are needed for a proper colouring. We locate a
transition from rapid mixing to non-ergodicity to within
$o(d/(\log d)^2)$ colours.

\subsection*{Our results}
Let $G=(V,E)$ be a uniformly random simple $d$-regular graph on
$n$ labelled vertices. We take $d$ large and fixed. An event
holds \emph{with high probability} if its probability tends to
one as $n\to\infty$ through values for which $dn$ is
even. We write $o_d(1)$ for a quantity tending to zero as $d$
tends to infinity. All logarithms are natural unless otherwise
specified.

A proper $q$-colouring of $G$ is a map $\sigma:V\to[q]=\{1,\ldots,q\}$
assigning distinct colours to adjacent vertices. We write $\Omega$
for the set of proper $q$-colourings, $\chi(G)$ for the least $q$
for which $\Omega$ is nonempty and $\mu$ for the uniform measure
on $\Omega$ when $q\ge\chi(G)$. For $v\in V$, let $N(v)$ denote
its neighbourhood and write
\[
 A_v=A_v(\sigma)=[q]\setminus\sigma(N(v)),\qquad a_v=|A_v|.
\]
We call $A_v$ the \emph{list} at $v$ and its elements other than
$\sigma(v)$ the \emph{alternatives} at $v$.

The \emph{Glauber dynamics} is the Markov chain on $\Omega$ which
at each step chooses a vertex $v$ uniformly at random and assigns
it a uniformly random colour from $A_v$, possibly its current
colour. Its transition matrix $P$ is reversible with respect to
$\mu$. The chain is irreducible precisely when the
\emph{recolouring graph}, in which two colourings are adjacent if
they differ at a single vertex, is connected. A colouring is
\emph{isolated} if $a_v=1$ for every $v\in V$.

Write $\langle f,g\rangle_\mu=\E_\mu[fg]$ and
$\|f\|_\mu^2=\langle f,f\rangle_\mu$ for real functions on $\Omega$.
The spectral gap and worst-case mixing time of the chain are
\begin{align*}
 \gap(P)&=\inf_{\Var_\mu f>0}
       \frac{\langle f,(\Id-P)f\rangle_\mu}{\Var_\mu f},\\
 t_{\rm mix}(\xi)&=\inf\left\{t\in\{0,1,\ldots\}:
   \max_{\sigma\in\Omega}\|P^t(\sigma,\cdot)-\mu\|_{\rm TV}\le\xi\right\}.
\end{align*}
Here $\Id$ is the identity, total variation distance is half
the $\ell^1$ distance and $\inf\varnothing=\infty$.

\begin{theorem}\label{thm:main}
Fix $\varepsilon>0$. For all sufficiently large $d$, the following
statements hold simultaneously with high probability.

For every integer $q$ satisfying
\begin{equation}\label{eq:rapidrange}
     q\ge\frac{d}{\log d-2\log\log d+\log 2-\varepsilon},
\end{equation}
the recolouring graph is nonempty and connected, with diameter
$O_{d,q}(n)$. Moreover, for some $c_\varepsilon>0$,
\[
 c_\varepsilon\le n\gap(P)\le1,\qquad
 t_{\rm mix}(1/4)\le\left\lceil
 \frac{n}{c_\varepsilon}\left(\frac n2\log q+\log 2\right)\right\rceil .
\]

For every integer $q$ satisfying
\begin{equation}\label{eq:disconnectedrange}
     \chi(G)\le q\le
          \frac{d}{\log d-2\log\log d+\log 2+\varepsilon},
\end{equation}
the recolouring graph has at least $q!$ connected components.
In particular, $\gap(P)=0$ and $t_{\rm mix}(1/4)=\infty$.
\end{theorem}

The lower endpoint in \eqref{eq:rapidrange} and the upper
endpoint in \eqref{eq:disconnectedrange} differ by $(2\varepsilon+o_d(1))d/(\log d)^2$. In particular,
the theorem locates the transition at
\[
       q=\frac{d}{\log d-2\log\log d+\log 2+o_d(1)}.
\]
We make no assumption of monotonicity in $q$. On the rapid side
the order of the spectral gap in $n$ is best possible. The
quadratic bound on the mixing time follows from the gap by
a standard argument and need not be sharp.

\subsection*{The location of the transition}
We give a heuristic for the location of the transition, including
the constant $\log 2$. Suppose $q\sim d/\log d$ and let
$Z_{\rm iso}$ denote the number of isolated $q$-colourings of $G$.
There are $q^n$ maps from $V$ to $[q]$, and a uniformly random
map assigns distinct colours to the endpoints of a given edge
with probability $1-1/q$. Treating these events as independent
suggests that the exponential rate of the expected number of
proper colourings is
\[
     \log q+\frac d2\log(1-1/q)
           =\left(\frac12+o_d(1)\right)\log d .
\]

Now fix a vertex $v$. Given its colour, suppose that its $d$
neighbours are coloured independently and uniformly from the
other $q-1$ colours. The expected number of alternatives at $v$ is
\[
  (q-1)\left(1-\frac1{q-1}\right)^d
                =(1+o_d(1))q e^{-d/q}.
\]
A Poisson approximation suggests that the probability of having
no alternative is about $\exp(-q e^{-d/q})$. Applying this
approximation independently at each vertex leads us to expect
\[
       \frac1n\log\E Z_{\rm iso}
          \approx \log q+\frac d2\log(1-1/q)-q e^{-d/q}.
\]
Thus the critical number of colours should be the one for which
the expected number of alternatives is about $\tfrac12\log d$.
Indeed, for any fixed $b$, setting $q=d/(\log d-2\log\log d+b)$
and ignoring rounding gives
\[
  q e^{-d/q}=\frac{e^{-b}(\log d)^2}{\log d-2\log\log d+b}
                 =(e^{-b}+o_d(1))\log d .
\]
Equating the two leading constants gives $b=\log 2$.

The heuristic suggests what to look for on the two sides.
Above the transition the cost of having no choice is so high
that even after counting all proper colourings we can still
guarantee many choices. The difficulty is to turn this abundance
of moves into a lower bound on the spectral gap. Below the
transition we need only one colouring in which some vertices
can never move.

To prove non-ergodicity it suffices to find a colouring $\sigma$
and a nonempty set $S\subseteq V$ such that
\[
        \sigma(N(v)\cap S)=[q]\setminus\{\sigma(v)\}
                 \qquad\text{for every }v\in S.
\]
Indeed, on a path starting at $\sigma$ there can be no first
recolouring of a vertex in $S$. The same holds for every
permutation of the colours of $\sigma$. Since all $q$ colours
occur on $S$, the $q!$ resulting colourings lie in distinct
components. The largest such set, allowing the empty
set, is the \emph{frozen core} of $\sigma$. It is well defined
since the property is preserved under unions.

Close to the transition we find such a colouring with $S=V$
by a second moment argument. Farther below it we start with a
proper colouring and successively delete vertices which no longer
see every other colour. We show that for some starting colouring
the deletion process stops with vertices to spare.

\subsection*{Uniqueness and reconstruction}
There are two natural thresholds with which to compare
Theorem~\ref{thm:main}. Both concern the distribution of the
colour at the root of the infinite $d$-regular tree. This tree is the
local weak limit of the random $d$-regular graph, in the sense
that for every fixed $r$ the ball of radius $r$ about a uniformly
random vertex is a tree with high probability.

For $q\ge2$ consider a uniformly random proper colouring of the ball of
radius $r$ about the root. We say that \emph{uniqueness} holds
if, conditional on the colours at distance $r$, the distribution
of the root colour tends to uniform as $r\to\infty$, uniformly
over all feasible boundary conditions. Equivalently, there is a
unique Gibbs measure on proper colourings of the infinite tree.
Here a Gibbs measure is one for which the conditional law on
every finite set, given the colouring outside it, is uniform over
all proper extensions.

Uniqueness holds if and only if $q\ge d+1$~\cite{bw,jonasson}.
The necessity is easy to see. For $2\le q\le d$ we can colour the
tree so that the children of each vertex receive all $q-1$
colours different from that of their parent. In this case the
colouring on any level determines the colouring on every
preceding level. Thus Theorem~\ref{thm:main} gives rapid mixing
well into the non-uniqueness regime. The distinction is that
in the dynamics the boundary vertices can themselves change
colour. A frozen core provides a boundary condition that the
dynamics cannot change.

The \emph{reconstruction} problem asks whether a \emph{random}
boundary condition retains information about the root. More
precisely, we have non-reconstruction if the mutual information
between the root colour and the colours at distance $r$ tends
to zero as $r\to\infty$.

To compare the two transitions, Sly's bounds
\cite[Theorem~1]{sly} suffice. On a tree with $d-1$ children at
each vertex, the dividing value of $(d-1)/q$ lies between
\[
 \log q+\log\log q+1-\log 2+o_q(1)
 \quad\text{and}\quad
 \log q+\log\log q+1+o_q(1).
\]
Below the lower bound there is non-reconstruction and above the
upper bound there is reconstruction. An extra child at the root
does not change either conclusion. For reconstruction we can
ignore that child. In the other direction, conditional independence
given the root and subadditivity of entropy bound the information
from all $d$ branches by the sum of the contributions from the
individual branches, each of which tends to zero.

For $q=d/(\log d+O(1))$ we have
$\log q+\log\log q=\log d+o_d(1)$. Thus the reconstruction
threshold lies at $d/(\log d+O(1))$ colours. The mixing transition
in Theorem~\ref{thm:main} occurs strictly between the uniqueness
and reconstruction thresholds.

\subsection*{Sampling colourings}
The distinction between the mixing and reconstruction thresholds
has an algorithmic consequence. Galanis and Zhang~\cite[Theorem~1.4]{gzreg}
gave an algorithm for sampling a nearly uniform proper colouring
of a random $d$-regular graph for $q\ge d/\log d$ in expected time
at most $n^{2+\eps}$, for any fixed $\eps>0$ and sufficiently
large $d$. More recently, Galanis, \v{S}tefankovi\v{c} and
Zhang~\cite[Theorem~1.6]{gsz} gave a simulated annealing algorithm
which applies throughout the regime of strict non-reconstruction
on the infinite $d$-regular tree. Its running time is
$n^2(\log n)^{O(1)}$. Both guarantees hold with high probability
over the graph, with total variation error $n^{-\omega(1)}$.

For colourings, strict non-reconstruction means non-reconstruction
together with $(d-1)/(q-1)^2<1$. The latter condition holds
automatically when $q\sim d/\log d$. In particular, by Sly's
bound above, the annealing algorithm applies for
\[
       q\ge \frac{d}{\log d+1-\log 2-\eps}
\]
for any fixed $\eps>0$ and sufficiently large $d$
(see also~\cite[Appendix~C.4]{gsz}). This lower bound on $q$
is asymptotically twice the chromatic number. Comparing it with
the upper endpoint in \eqref{eq:disconnectedrange}, we obtain
an interval of
\[
           (2+o_d(1))\frac{d\log\log d}{(\log d)^2}
\]
consecutive values of $q$ for which, with high probability, one
can sample efficiently even though the recolouring graph has at
least $q!$ components.
The annealing algorithm starts with independent uniform colours
and gradually penalises monochromatic edges. Only at the end of
the interpolation must the colouring be proper.

For the binomial random graph $G(n,d/n)$, in which each edge is
present independently with probability $d/n$, Galanis and
Zhang~\cite[Theorem~1.1]{gz} gave a sampler for $q\ge d/\log d$
with expected running time at most $n^{8/5}$.

For comparison, on bipartite graphs of maximum degree at most
$\Delta$, Galanis, Guo, He, \v{S}tefankovi\v{c} and
Vigoda~\cite[Theorem~1]{gghsv} showed that for every
$3\le q<\Delta$ it is NP-hard to approximate the number of
proper $q$-colourings even within a factor of $\exp(c_q n)$
for some $c_q>0$. For random regular graphs we shall use a
counting result of Chen, Wang and Zhang~\cite[Theorem~4.3]{cwz}
in Section~\ref{sec:cores}.

\subsection*{Rapid mixing and connectivity}
For graphs of maximum degree $\Delta$, Jerrum~\cite{jerrum}
proved rapid mixing for $q>2\Delta$. By comparing the Glauber
dynamics with a chain which interchanges two colours on a
connected component of the subgraph they induce, Vigoda~\cite{vigoda}
improved the bound to $q>11\Delta/6$. This remained the best
known bound for nearly two decades until the work of Chen,
Delcourt, Moitra, Perarnau and Postle~\cite{cdmpp}.
Carlson and Vigoda~\cite{cv} subsequently obtained rapid mixing
for $q\ge1.809\Delta$ and $\Delta\ge125$.

Several recent advances on this problem rely on an approach
to bounding the spectral gap known as the \emph{Bochner method} (named after Bochner’s identity in Riemannian geometry).
The starting point is to expand the squared $L^2$-norm of the
generator applied to a test function as a sum over pairs of
moves. The challenge is then to understand how these moves
interact.

The application of this method to colourings was inspired by
work on independent sets. 
G\"obel, Jenssen, Michelen, Pappik, Perkins and Schiller~\cite{gjm}
recently used a discrete Bochner identity to give a new proof of
the spectral gap criterion of Chen, Chen, Chen, Yin and
Zhang~\cite{cccyz} for distributions on downward-closed families
of sets. They adapted an argument of Kondratiev,
Kuna and Ohlerich~\cite{kko} for continuum particle systems
to this discrete setting. The method has its roots in the
work of Boudou, Caputo, Dai Pra and Posta~\cite{bcdp} on
jump processes.

Chen and Liu~\cite[Section~1.4]{cl} credit the proof
in~\cite{gjm} as the main inspiration for their work on
colourings. For graphs of girth at least five they proved rapid
mixing for $q\ge(1+\eps)\Delta$ for any fixed $\eps>0$ and
sufficiently large $\Delta$~\cite[Theorem~1]{cl}. Haqi~\cite[Theorem~2]{haqi}
used a Bochner identity to obtain rapid mixing for $q\ge\Delta+5$
on line graphs. For general graphs, Li and Oveis Gharan~\cite[Theorem~1.7]{lo}
obtained $q\ge1.7408\Delta$ and Yang~\cite[Theorem~1]{yang}
obtained $q\ge(1+1/\mathrm e+\eps)\Delta$, again for large
$\Delta$. Most recently, Boban et al.~\cite[Theorem~1.1]{bob}
proved $O_\eps(n\log n)$ mixing for $q\ge(1+\eps)\Delta$ and
sufficiently large $\Delta$. Shi and Shao~\cite[Theorems~A and~B]{ss}
return to two-colour interchanges in their proof of Jerrum's
conjecture. They obtain polynomial mixing for all $q\ge\Delta+2$
and $O_\eps(n\log n)$ mixing if in addition $q\ge(1+\eps)\Delta$.
A key observation is that interchanges on components which are
trees already suffice to control the variance.

For $G(n,d/n)$, the maximum degree tends to infinity with $n$
even for fixed $d$. Here one would like bounds in terms of the
average degree. Efthymiou, Hayes, \v{S}tefankovi\v{c} and
Vigoda~\cite{ehsv} proved rapid mixing for $q\ge(\alpha+\eps)d$,
where $\alpha=1.7632\ldots$ solves $\alpha=e^{1/\alpha}$.
Li and Yang~\cite[Theorem~1.1]{ly} reached $q\ge(1+\eps)d$.
Using a Bochner inequality for block dynamics,
Schiller~\cite[Theorem~1.1]{schiller} obtained
$q\ge d+d^{1/2+\eps}$. These results hold with high probability
for fixed $0<\eps<1/2$ and sufficiently large $d$.
For random regular graphs, Schiller~\cite[Section~1.2.1]{schiller}
also observed that a bound on the least adjacency eigenvalue
gives rapid mixing for $q\ge d+C\sqrt d$. We describe this
argument below.

For connectivity of the recolouring graph there is a striking
precedent for the scale $d/\log d$. For the uniform random graph
with $dn/2$ edges, Anastos and Frieze~\cite[Theorem~1.1]{af}
proved that with high probability the recolouring graph is
connected and has diameter $O(n)$ for
\[
       q\ge\frac{d}{\log d-5\log\log d}+6(\log d)^6+1.
\]
In particular this holds for $q\ge(1+\eps)d/\log d$ for any
fixed $\eps>0$ and sufficiently large $d$. Our proof of
connectivity in Section~\ref{sec:paths} is also constructive.
We join each colouring to a fixed target colouring by fixing one
colour class at a time. We prove the spectral gap bound separately.

Isolated colourings are also known as \emph{fall colourings}
\cite{fall}. Equivalently, they are partitions of the vertex set
into $q$ labelled maximal independent sets. Bonamy, Bousquet and
Perarnau~\cite[Proposition~6]{bbp} showed that with high probability
a random $d$-regular graph has no isolated $(d+1)$-colouring for
each $d\ge3$. Another notion of freezing arises in the work of
Molloy~\cite{molloy}, who asks which vertices in a typical colouring
of a random graph with a fixed number of edges can change colour
along paths that may alter $o(n)$ vertices in a step. Our frozen
core is the $(\sigma,1)$-core of Coja-Oghlan, Efthymiou and
Hetterich~\cite[Definition~4.8]{ceh}. In a random regular graph
with a prescribed colouring and prescribed edge counts between
classes they study cores with many neighbours of each other
colour~\cite[Proposition~4.9]{ceh}.

\subsection*{An overview of the proof of rapid mixing}
Our starting point is the proof in~\cite{gjm} of rapid mixing
beyond uniqueness for the hard-core model on random regular
graphs. Recall that the hard-core model at activity $\lambda>0$
assigns to each independent set $I$ probability proportional to
$\lambda^{|I|}$. Chen, Chen, Chen, Yin and Zhang~\cite{cccyz}
proved rapid mixing on the random regular graph up to activities
of order $1/\sqrt d$, well beyond the tree uniqueness threshold
$(1+o_d(1))\mathrm e/d$. A useful feature of the proof
in~\cite{gjm} is that it shows directly how the least eigenvalue
of the adjacency matrix enters the bound on the spectral gap.

For colourings the starting point is especially simple. Run each
legal move at rate one. The squared norm of the generator applied
to a function $f$ is a sum of three terms. Moves at the same
vertex contribute a positive term weighted by the length of its
list. Moves at adjacent vertices to the same colour give a signed
term involving the adjacency matrix. All remaining pairs of moves
give a sum of squares, the discrete Hessian of $f$. A square
measures the change in the increment of $f$ along one move
when we perform a second move elsewhere.

At first sight, the Hessian is the easiest of the three terms
to deal with. Since we seek a lower bound on the squared norm
of the generator, we may simply discard it. Indeed, in several
applications of the Bochner method this is precisely what is
done (see, for instance, \cite{gjm,haqi}). In our setting,
discarding the Hessian, bounding the length of each list below
by $q-d$ and using the least eigenvalue of the adjacency matrix
already gives rapid mixing for $q\ge d+C\sqrt d$. This brings
us close to the tree uniqueness threshold.

A key idea in our proof of rapid mixing beyond uniqueness is
to retain the Hessian and exploit the information contained in
its squares. To see why this might be useful, consider the
indicator of a set of colourings. Only moves crossing the cut
contribute to its Dirichlet form. Even if every colouring has
long lists at nearly all vertices, the crossing moves might
all be at vertices with short lists.

Suppose, for example, that changing the colour of a vertex
$v$ from red to blue takes us across the cut. Now make a
second move elsewhere which is legal on both sides of the
cut. If the red-to-blue move at $v$ no longer takes us across
the cut, the corresponding square contributes to the Hessian.
Thus the very term we were tempted to discard controls how
the boundary of a set of colourings changes under local
resampling.

More generally, the Hessian is itself a sum of Dirichlet
forms, one for each possible move, applied to the corresponding
increment of $f$. This allows us to resample the neighbourhood
of the vertex being recoloured. Roughly speaking, either we
obtain a long list while preserving the increment, or the
change in the increment makes a substantial contribution to
the Hessian. Making this dichotomy quantitative is the
subject of Part~II.

The Hessian plays a second, quite different role in our
argument. The least adjacency eigenvalue gives a loss of
order $\sqrt d$, whereas near the transition a typical list
has length of order $\log d$. We use an observation of
Yang~\cite{yang}. Conditional on a suitable partial revelation
of the colouring, a single colour class has the law of a hard-core
model. In Part~III we apply the Hessian a second time, now to
average the increments on the two sides of an edge under this
conditional law. The two averages can then be compared on the
underlying graph.

\subsection*{A phase transition for the hard-core model}
In preparing this paper, the contributors came across a preprint
of Chengzong Zhang~\cite{zhang} on the mixing transition for the
hard-core model on random regular graphs. For sufficiently large
fixed $d$, Zhang proves mixing in time $O_d(n\log n)$ for
$0<\lambda\le1$. For each fixed $\lambda>1$ and sufficiently
large $d$, the chain started at any maximum independent set
takes exponential time to mix. Both results hold with high
probability.

A feature common to Zhang's proof of rapid mixing and ours is the use of the Hessian term in the Bochner identity to control increments which may be concentrated on a small set of vertices. Zhang uses estimates on trees and unicyclic graphs
together with a description of the possible limiting Gibbs
measures on the regular tree
\cite[Sections~3.1--3.3 and Appendix~E]{zhang}. In our setting,
even the underlying graph of the conditional hard-core model
depends on the colouring, and the activities are inhomogeneous.
Moreover the hard-core estimates control only the signed
adjacency term. For colourings, the list size at the vertex
selected by the Dirichlet form is itself a random variable which
can be very small. This is the reason for the second use of
the Hessian in our resampling argument.

\subsection*{Organisation}
Part~I gives the counting argument for connectivity and reduces
the spectral gap bound to two inequalities. Parts~II and III prove
these inequalities and complete the proof of \eqref{eq:rapidrange}.
Part~IV proves \eqref{eq:disconnectedrange} independently of the
mixing argument. We collect the estimates on the random graph in
the appendix.

\subsection*{Notation}
We write $u\sim v$ for adjacency, $N[v]=N(v)\cup\{v\}$ for the
closed neighbourhood of $v$, $B_j(v)$ for the set of vertices
at distance at most $j$ from $v$ and $G[S]$ for the subgraph
induced by $S\subseteq V$. We use $o_n(1)$ for a quantity
tending to zero at fixed parameters. In estimates involving
both limits, $o_d(1)$ allows a limit superior in $n$ first.
Auxiliary radii can be chosen arbitrarily large at fixed $d$
before $n$ is taken large. The letters $C,c$ also denote positive
absolute constants which may change from line to line. Subscripts
indicate permitted dependence. We write $\av$ for an arithmetic mean,
$\one_E$ for the indicator of an event $E$, and $\PP$ for probability.
For a real vector $\|\cdot\|$ denotes the Euclidean norm and for a
matrix $\|\cdot\|_{\rm op}$ the induced operator norm. A graph
event used below may be intersected with all preceding events at
the same fixed parameters.

\clearpage
\tableofcontents

\division{Part I}{Connectivity and the spectral gap}
\section{Preliminaries}\label{sec:transferone}

We use the pairing model. Give each vertex $d$ distinguishable
half-edges, called stubs, and match all $dn$ stubs uniformly in
pairs. There are $(dn-1)!!=(dn-1)(dn-3)\cdots 1$ such pairings. Joining the vertices of each pair gives a multigraph.
Conditional on simplicity this produces the required law, since
each simple graph has $(d!)^n$ representations. The probability
of simplicity stays bounded away from zero at fixed $d$,
as recalled in Appendix~\ref{sec:graphproof}.

Write $A_G$ for the adjacency matrix of $G$ and $-\rho$ for
its least eigenvalue. We shall use the following facts, proved
in Appendix~\ref{sec:graphproof}. Put $M_G=A_G-(d/n)\one\one^\T$,
where $\one$ is the all-ones vector.
With high probability
\begin{equation}\label{eq:expander}
 \|M_G\|_{\rm op}\le C\sqrt d,\qquad
 \sum_v\big((A_G z)_v-d\bar z\big)^2\le C^2d\sum_v z_v^2
 \quad(\bar z=n^{-1}{\textstyle\sum_v}z_v).
\end{equation}
In particular $\rho\le C\sqrt d$. Also, at every fixed radius,
each ball has at most one cycle and all but $o(n)$ balls are trees.
In particular a neighbourhood contains at most one edge and two
distinct vertices have at most two common neighbours. One more
consequence, by applying \eqref{eq:expander} to an indicator, is
\begin{equation}\label{eq:tiny}
 e_G(T)\le \tfrac12(d|T|/n+C\sqrt d)|T|,
\end{equation}
where $e_G(T)$ counts edges within $T$.

\subsection*{A coupon calculation}
Suppose independent draws, possibly from different distributions,
are made from a palette. Let $Z$ count the colours in a specified
subset missed by every draw. For every $s>0$,
\begin{equation}\label{eq:na}
 \E e^{-sZ}\le \exp(-(1-e^{-s})\E Z).
\end{equation}
Here is a proof of the negative association used in this bound.
For one draw record, for each colour, the indicator that it was
drawn. Increasing functions on disjoint groups of these indicators
have nonpositive covariance. Subtract their values at zero and the
two nonnegative remainders have product zero. This property is
preserved under independent unions, by conditioning on one family
at a time, and under increasing functions on disjoint groups, by
composition. Apply it to the hit indicators for individual colours.
The factors in $e^{-sZ}$ are increasing functions of these hit
indicators. Induction therefore bounds the expectation by
$\prod_i(1-(1-e^{-s})\PP(i\text{ missed}))$, with the product
over the specified subset. This gives \eqref{eq:na}. In particular
$\PP(Z\le(1-\delta)\E Z)\le e^{-\delta^2\E Z/2}$ for $0<\delta<1$,
by taking $s=\delta$.

\section{A count of short lists}\label{sec:absence}
We first prove the connectivity assertion in \eqref{eq:rapidrange}.
The same count will be the starting point for the gap bound.
For now suppose $q\le 2d$. Since $q e^{-d/q}$ increases with
$q$, substitution of the lower endpoint of \eqref{eq:rapidrange}
gives
\begin{equation}\label{eq:gain}
             q e^{-d/q}\ge \tfrac12 e^\varepsilon\log d .
\end{equation}
This is where we use the strict gain over the cost
$\tfrac12\log d$ in the heuristic.

We shall join every colouring to a common target, fixing a colour
class at a time. Since $q\ge d/\log d$, the chromatic number
bound~\cite{kpw,ceh} gives a target using at most
$q_0=\lceil3q/4\rceil$ colours with high probability.
Order its classes by decreasing size.

After we have fixed the first $j$ classes, at most $(1-j/q_0)n$
vertices remain. We can afford to put aside the $j$ corresponding
colours. The remaining graph has shrunk faster than the palette.

For $0\le j<q_0$ write $p'=q-j$. Consider any set $S$ of size
$tn\le(1-j/q_0)n$ and any proper colouring of $G[S]$ from a
palette of size $p'$. We always relabel this palette as $[p']$.
An alternative at $x\in S$ is a colour different from its present
one that does not occur on a neighbour in $S$.

We call $S$ the active set and the colouring on $S$ an active
colouring. The next lemma serves two purposes. For connectivity
we need a fixed number of alternatives and use the lemma
repeatedly as the graph shrinks. For the spectral gap we use it
only on the whole graph, where the number of alternatives matters.

\begin{lemma}\label{lem:poor}
There are constants $\eta,\delta>0$ and $0<\alpha<1/10$ depending
only on $\varepsilon$ with the following property. Call a vertex
\emph{poor} if it has fewer than $2\delta q e^{-d/q}$ alternatives
in the active graph. With high probability, simultaneously for
all stages, active sets and proper active colourings,
\begin{enumerate}
\item if $t\ge d^{-\alpha}$, at most $(1-2\eta)|S|$ vertices
are poor,
\item if $t\le1-\eta$ or $q>2d/\log d$, at most $d^{-\alpha}n$
vertices are poor.
\end{enumerate}
\end{lemma}
\begin{proof}
The expected number of alternatives in the independent
approximation is now about $p'e^{-dt/p'}$. How does the loss of
$j$ colours compare with the reduction in the number of neighbours?
Write
\[
       \xi=\frac dq-\frac{dt}{q-j}
           =\frac dq\,\frac{q(1-t)-j}{q-j}
           \ge \frac dq\,\frac{j}{4(q-j)} ,
\]
since $1-t\ge j/q_0$ and $q/q_0\ge5/4$ for large $d$.
For all $q$ we have
\[
        p'e^{-dt/p'}=q e^{-d/q}(1-j/q)e^\xi\ge \tfrac14 q e^{-d/q}.
\]
For $q\le2d/\log d$ we can do better. In this case
$\log(q/(q-j))\le j/(q-j)\le\xi/2$ for large $d$, whence
\begin{equation}\label{eq:shrink}
        p'e^{-dt/p'}\ge q e^{-d/q} e^{\xi/2}.
\end{equation}
If in addition $t\le1-\eta$, then $\xi\ge c_0\eta\log d$ for
an absolute $c_0>0$. Indeed, either $j\ge\eta q/2$ and we use
the bound above, or $q(1-t)-j\ge\eta q/2$.

We count first by the numbers of edges between colour classes,
and only then ask for specified vertices to be poor. In this
count we use the entropy and relative entropy of probability vectors,
\[
    H(x)=-\sum_i x_i\log x_i,\qquad
    \KL(x\|y)=\sum_{i:x_i>0}x_i\log(x_i/y_i),
\]
with $0\log0=0$ and infinite cost for positive mass over zero.
By convexity of $t\log t$, grouping coordinates can only decrease
relative entropy. We refer to this as the log-sum inequality.

Give label $0$ to vertices outside $S$.
Write $x_i$ for the fraction of vertices of label $i$, and $y_{ih}$
for the fraction of all stubs with source $i$ and target $h$.
Thus $y$ is symmetric with row sums $x$, $y_{ii}=0$ for $i>0$,
and $y_{00}$ is allowed. The expected count with profile $x,y$
before the poor-vertex requirement equals
\begin{multline*}
 \frac{n!}{\prod_i(nx_i)!}\,
 \frac{\prod_i(dnx_i)!}
 {(dn-1)!!\ \prod_{i<h}(dny_{ih})!\,
                 \prod_i2^{dny_{ii}/2}(dny_{ii}/2)!}\\
 =\exp\{n[H(x)-dK'/2]+O_{d,q}(\log n)\},
\end{multline*}
where $K'=\KL(y\|x\otimes x)$ and $(x\otimes x)_{ih}=x_ix_h$. Assign targets to stubs, match the
opposite pools and pair same-label stubs, then apply Stirling's
formula. There are polynomially many profiles. The forbidden
diagonal gives $K'\ge-\log(1-\sum_{i>0}x_i^2)\ge t^2/p'$ by
the log-sum inequality.

Specify also a set of $wn$ proposed poor vertices in $S$, with
fractions $w_i\le x_i$ at positive labels. This costs at most
$2^{tn}$ choices. We need only consider $t\ge d^{-\alpha}$ and
$w\ge (1-2\eta)d^{-\alpha}$, where $\eta<1/4$. Any relevant
profile may be assumed to have $K'=O\big(\frac{t\log d}{d}\big)$, since
$H(x)\le h(t)+t\log p'$ with
$h(t)=-t\log t-(1-t)\log(1-t)$ and
$h(t)/t\le\log(e/t)$. A sufficiently large absolute constant
in this restriction gives exponentially small total contribution
from all other profiles.

Given the profile, the stubs of each nonempty positive class $i$
have independent targets of probabilities $v_{ih}=y_{ih}/x_i$,
conditioned on their total histogram. These prescriptions are
independent between classes. Conditioning costs only a polynomial
factor by Stirling's formula for the multinomial mass at its mean.
For one vertex of label $i$ let $Z$ be the number of alternatives
under the independent draws. For every fixed $s_0>0$,
\[
 \E e^{-s_0 Z}\le
 \prod_{h>0,\,h\ne i}\big[1-(1-e^{-s_0})(1-v_{ih})^d\big].
\]
This is the product estimate in the proof of \eqref{eq:na}.

Put $z_i=\sum_{h>0}v_{ih}$. It is essential that the mean internal
mass for the \emph{selected} vertices is controlled. By the elementary entropy bound $\|y-x\otimes x\|_1\le\sqrt{2K'}$,
\begin{align*}
 \left|\frac1w\sum_{i>0}w_i z_i-t\right|
 &\le \frac1w\sum_{i>0}x_i |z_i-t|\\
 &\le \frac{\|y-x\otimes x\|_1}{w}
   =O\left(d^\alpha\sqrt{\frac{\log d}{d}}\right).
\end{align*}
For this entropy bound group the coordinates according to the
sign of the difference, using the log-sum inequality, then use
that binary relative entropy as a function of its first argument
has second derivative at least four.
Jensen's inequality over the $p'-1$ other labels and the selected
vertices therefore gives
\begin{align*}
 \frac1w\sum_{i>0}w_i\sum_{h>0,\,h\ne i}(1-v_{ih})^d
 &\ge (p'-1)\left(1-\frac{\sum w_i z_i}{w(p'-1)}\right)^d\\
 &=(1+o_d(1))p'e^{-dt/p'},
\end{align*}
uniformly since $p'\ge q/4$ and $\alpha<1/10$. If all specified
vertices are poor, the sum of their alternative counts is at most
$2\delta q e^{-d/q}wn$. By independence before histogram conditioning and the
exponential moment bound, the rate per $tn$ of the full count
is at most
\begin{equation}\label{eq:poor-rate}
 \begin{aligned}
 &\frac{h(t)}t+\log p'+\log 2-\frac{dt}{2p'}\\
 &\quad{}-\frac wt\left((1-e^{-s_0})(1-o_d(1))p'e^{-dt/p'}
                       -2\delta s_0 q e^{-d/q}\right),
 \end{aligned}
\end{equation}
up to $o_n(1)$.

Choose $s_0$ large, then $\eta,\delta>0$ small enough that
\[
     (1-2\eta)(1-e^{-s_0}-8\delta s_0)>\max\{e^{-\varepsilon},1/2\}.
\]
Since $p'e^{-dt/p'}\ge q e^{-d/q}/4$, the expression in
parentheses in \eqref{eq:poor-rate} is at least
$(1-e^{-s_0}-8\delta s_0-o_d(1))p'e^{-dt/p'}$.

Take $\alpha<\min\{1/10,c_0\eta/4\}$. For $q>2d/\log d$ we have
$q e^{-d/q}\ge 2\sqrt d/\log d$. For $q\le2d/\log d$ and
$t\le1-\eta$, we have
$p'e^{-dt/p'}\ge d^{c_0\eta/2}q e^{-d/q}$ by \eqref{eq:shrink}.
In either case the negative term dominates the $O(\log d)$
terms even for $w\ge(1-2\eta)d^{-\alpha}$. This proves the
second assertion and the first in these cases.

It remains to consider $q\le2d/\log d$, $t>1-\eta$ and
$w/t\ge1-2\eta$. If $q e^{-d/q}>10\log d$, the bound again
follows directly from \eqref{eq:shrink}. Otherwise
$d/q=\log d+O(\log\log d)$. Use $dt/p'=d/q-\xi$ in the first
line of \eqref{eq:poor-rate} and \eqref{eq:gain} and
\eqref{eq:shrink} in the second. The rate is at most
\[
  \big(\tfrac12+o_d(1)\big)\log d+\xi/2
                  -(\tfrac12+c)e^{\xi/2}\log d
\]
for some $c>0$. This is uniformly negative by $e^{\xi/2}\ge1+\xi/2$.
Summing over the polynomially many profiles and conditioning on
simplicity proves the lemma.
\end{proof}

\section{Joining two colourings}\label{sec:paths}
In each round delete all vertices with at least ten alternatives
in the active graph. The choice of ten leaves room for several
new colours while avoiding a prescribed one. Since
$2\delta q e^{-d/q}\ge10$ for large $d$ by \eqref{eq:gain},
every survivor was poor at the start of the round. By
Lemma~\ref{lem:poor}, after one round at most $(1-\eta)n$
vertices remain, and after two at most $d^{-\alpha}n$ remain.
Here and below we can stop as soon as the latter bound holds.
We show how to use the deletion order to clear one colour at
a time, without ever changing the classes already fixed.

Write $e_G(S)$ for the number of edges inside $S$. With high
probability simultaneously
\begin{align}
 e_G(S)&<B|S| &&(0<|S|\le d^{-\alpha}n),
        & B&=\lceil 100 e d^{1-\alpha}\rceil,
        \label{eq:sparse}\\
 e_G(S)&<2|S| &&(0<|S|\le d^{-3}n).
        \label{eq:sparser}
\end{align}
Indeed at size $s=tn$ the union bound for at least $hs$ internal
pairs, with $h=B$ or $2$, is
\[
 \binom ns\frac{(ds^2/n)^{hs}}{(hs)!}
       \le\left[\frac e t\left(\frac{ed t}h\right)^h\right]^s .
\]
Choose disjoint stub pairs and expose with probability at most
$(2/(dn))^{hs}$ since $hs\le dn/4$ in either range. The brackets
are increasing and below $1/2$ at the upper endpoints for large
$d$. Split the sum at $\sqrt n$ using the vanishing bracket at
$n^{-1/2}$ in the first part. Now condition on simplicity.
In particular every induced subgraph of size at most $d^{-3}n$
is $3$-degenerate, meaning every nonempty induced subgraph of it
has a vertex of degree at most three.

Here is the reason for choosing four candidates at a time. A
deletion order tells us which neighbours must vacate their old
colours. Two of these neighbours could still choose conflicting
new colours. We will gather all the vertices that need to move
in a small set, then use its $3$-degeneracy to choose their new
colours together.

Fix a stage $j$. The active vertex set $S$ has size at most
$(1-j/q_0)n$ and uses only the active palette of $p'$ labels.
The exterior uses none of these labels. Fix one active colour $c$
to clear. We will change vertices of colour $c$ without creating
any new occurrences of $c$.

\begin{lemma}\label{lem:batch}
From any proper colouring as above, any set of at most
$\lfloor d^{-9}n\rfloor$ vertices of colour $c$ can all be
recoloured by a legal sequence of at most $n$ moves inside $S$.
Each moved vertex changes only once, to a colour other than $c$.
\end{lemma}
\begin{proof}
First make a deletion order, without recolouring any vertices.
With the current colours on the remaining graph delete all vertices
with at least ten alternatives. After two such rounds the remainder
has size at most $d^{-\alpha} n$ by Lemma~\ref{lem:poor}. We stop these rounds
early if the size bound already holds. At deletion give each removed
vertex four candidate new colours among those alternatives, avoiding $c$.

For the next rounds delete simultaneously all vertices whose
degree in the remainder is at most $p'/2$. By \eqref{eq:sparse}
the fraction remaining after each round is at most
$4B/p'\le d^{-\alpha/2}$ for large $d$. After at most
$J=\lceil 18/\alpha\rceil$ rounds there are at most $d^{-9}n$
vertices left. Order this last set by successively removing a
vertex of degree at most three, by \eqref{eq:sparser}.
At each deletion after the first two rounds, including the last
serial deletions, at least $p'/2-2$ colours are available after
excluding the old colour and $c$. Choose four of them having
at most $C \log d$ neighbours each of that colour in the \emph{original}
active colouring. This is possible since the sum of the counts
is at most $d$, $p'\ge q/4$, and $C$ can be a sufficiently large
absolute constant. The same rule applies to any of these rounds
when one or both initial rounds were skipped.

We now turn the order into moves. For each vertex draw arrows
to \emph{all} its neighbours whose original colour is one of its
four candidates. Every arrow goes strictly backwards in the order.
There are no arrows within a simultaneous round. In either of the
first two rounds a vertex has at most $d$ outgoing arrows, and in
the later rounds at most $4C\log d$.

Let $D$ be the closure of the requested batch under following
these arrows. For an upper bound on its size we may add the entire
final serial set to the initial batch and take the closure again.
Starting with at most $2d^{-9}n$ vertices, we
can close the set by processing the simultaneous rounds in reverse,
since all arrows from the serial set end there or in an earlier
round. Including their destinations first, this gives
\[
 |D|\le 2d^{-9}n(1+4C\log d)^{J+1}(1+d)^2\le d^{-3}n
\]
for sufficiently large $d$ at fixed $\alpha$. Thus $G[D]$ is
$3$-degenerate and can be properly coloured from the four candidates
at each vertex. Simply use the reverse of a degeneracy order.

Finally recolour the vertices of $D$ in the \emph{original deletion
order}, to their chosen new colours. A neighbour already changed
does not obstruct the move, by properness of the new colouring on
$D$. Any neighbour whose original colour could obstruct it belongs
to $D$ and has already changed, by the arrows. The exterior cannot
interfere. Every move is legal and none introduces $c$.
\end{proof}

\begin{proof}[Proof of connectivity and the diameter bound for $q\le 2d$]
Choose the target described above, relabelling its classes as
$V_1,\ldots,V_{q_0}$ in decreasing size. Inductively keep the
first $j$ classes fixed at their target colours and use only
$\{j+1,\dots,q\}$ elsewhere. Clear $c=j+1$ from the remaining
graph by applying Lemma~\ref{lem:batch} repeatedly to batches of
current occurrences. Recompute the order and candidates after
each batch. No new occurrence is created, so for large $n$ at
most $2d^9+1$ batches suffice. Now recolour all vertices of
$V_{j+1}$ to $c$, in any order since this class is independent.
The inductive condition holds for the next stage.
This joins any starting state to the same target in at most
$q_0(2d^9+2)n$ moves. Reversing the second path joins any two
states. 
\end{proof}

\section{Squaring the generator}\label{sec:rates}
We turn to the spectral gap. Fix a graph with a nonempty set of
proper colourings. Give each legal move at $v$ rate $s_v$, a
positive function of $a_v$. We begin with the identity at unit
rates and then choose rates suited to short lists.

Let $\sigma_v^i$ set the colour of $v$ to $i$. Put
$g_{v,i}=f(\sigma_v^i)-f(\sigma)$ for $i\in A_v$, and zero
otherwise. This convention never requires evaluating $f$ on an
improper colouring. Write $\mathcal L_v$ for the generator at
one site, $\mathcal L$ for their sum and $\cE$ for its Dirichlet
form. Thus
\begin{align*}
 \mathcal L_v f&=s_v\sum_{i\in A_v}g_{v,i},\qquad
 \mathcal L=\sum_v\mathcal L_v,\\
 \cE&=-\langle f,\mathcal L f\rangle_\mu
     =\tfrac12\E_\mu\sum_{v,i}s_v g_{v,i}^2.
\end{align*}
The rate does not depend on the present colour at $v$, so the
generator is reversible. For the square of this generator we
will need a diagonal term $S$ and a signed term $J$, given by
\[
 S=\tfrac12\E_\mu\sum_{v,i}a_v s_v^2 g_{v,i}^2,\qquad
 J=\E_\mu\sum_v\sum_{u\sim v}\sum_i s_v s_u g_{v,i}g_{u,i}.
\]
All sums over two sites are ordered unless stated otherwise.

For $x\ne y$ write $\sum_{\square(x,y)}$ at $\sigma$ for the sum
over $i\ne\sigma(x)$, $j\ne\sigma(y)$ such that the two moves
$x\to i$, $y\to j$ and their simultaneous change are proper.
These moves can be made in either order. The resulting four
colourings form a \emph{square}. Its mixed difference is
\[
 \Delta=g_{x,i}(\sigma_y^j)-g_{x,i}(\sigma)
       =g_{y,j}(\sigma_x^i)-g_{y,j}(\sigma).
\]
Put
\begin{equation}\label{eq:h}
 H=\tfrac14\E_\mu\sum_{x\ne y}\sum_{\square(x,y)}s_xs_y\Delta^2 .
\end{equation}

\begin{lemma}[The square identity at unit rates]\label{lem:unit}
If $s_v=1$ for all $v$, then
\begin{equation}\label{eq:unit}
                      \|\mathcal L f\|_\mu^2=S+J+H.
\end{equation}
\end{lemma}
\begin{proof}
Condition on all colours except the one at $v$. If $\bar f_v$
is the conditional mean, then $\mathcal L_v f=a_vs_v(\bar f_v-f)$.
On two independent uniform entries of the list, the mean squared
difference is twice the conditional variance. Hence
\[
 \|\mathcal L_v f\|_\mu^2=\E_\mu [(a_vs_v)^2(f-\bar f_v)^2]
        =\tfrac12\E_\mu\sum_i a_v s_v^2 g_{v,i}^2 .
\]
Summing gives $S$. In the ordered cross
products the only two legal separate moves that cannot be made
simultaneously are moves at neighbours to the same new colour.
These products give $J$.

On the remaining terms fix an ordered pair of directions $x,y$.
Write $f_{00},f_{10},f_{01},f_{11}$ for the values at the four
corners, with the first index recording the move at $x$. Set
$D_\delta=f_{1\delta}-f_{0\delta}$ and
$F_\epsilon=f_{\epsilon1}-f_{\epsilon0}$. The corners have equal
mass. Their four cross products sum to
\[
 D_0F_0-D_0F_1-D_1F_0+D_1F_1
      =(D_1-D_0)(F_1-F_0)=\Delta^2 .
\]
Each corner gave the same square in \eqref{eq:h}, explaining the
factor $1/4$.
\end{proof}

At each colouring let $g_i=(g_{v,i})_{v\in V}$. The reason
for grouping the incompatible moves by their target colour is now
visible. At unit rates
\[
 J=\E_\mu\sum_i g_i^\T A_Gg_i
          \ge-\rho\,\E_\mu\sum_i\|g_i\|^2=-2\rho\,\cE ,
\]
where $\T$ denotes transpose. Hence \eqref{eq:unit} gives
\begin{equation}\label{eq:raw}
      J\ge-2\rho\cE,\qquad
      \|\mathcal L f\|_\mu^2\ge S+H-2\rho\cE .
\end{equation}

If we now use $a_v\ge q-d$ and discard $H$, the lower bound
becomes $(q-d-2\rho)\cE$. The next lemma explains how we turn this
calculation into a gap.

\begin{lemma}[Testing an eigenfunction]\label{lem:gap}
Suppose the recolouring graph is connected and
$\|\mathcal L f\|_\mu^2\ge\beta\cE(f)$ for every $f$, where
$\beta>0$. If $a_vs_v\le M$ for every list, then
$n\gap(P)\ge\beta/M$.
\end{lemma}
\begin{proof}
The generator is self-adjoint and $-\mathcal L$ is positive
semidefinite. Its null space consists of constants by connectivity
and the formula for $\cE$. For an eigenfunction of $-\mathcal L$
of eigenvalue $\omega>0$ the hypothesis reads $\omega^2\ge\beta\omega$.
Expansion in an orthonormal eigenbasis gives $\cE(f)\ge\beta\Var_\mu f$.
Finally the rate per colour in $n(P-\Id)$ is $1/a_v\ge s_v/M$,
so comparison of the two sums of squared increments proves the claim.
\end{proof}

At unit rates $M=q$, giving the familiar lower bound
$(q-d-2\rho)/q$ for $n\gap(P)$ when the numerator is positive
and the chain is connected. For $q\ge d+2$ connectivity is elementary. Fix
vertices in turn at their target colour, first moving any neighbours
carrying that colour. None is already fixed and each has a spare
colour. A target exists by greedy colouring. For $q>2d$ this gives
a path of length at most $(d+1)n$ and the asserted gap for large $d$
by \eqref{eq:expander}. Henceforth on the rapid side take $q\le2d$.

The unit-rate argument also gives rapid mixing for $q\ge d+C\sqrt d$
on the random regular graph. See Li and Oveis Gharan~\cite[Theorem~1.5]{lo}
and Haqi~\cite[Lemma~4]{haqi} for related bounds. On line graphs
$\rho\le2$ and Haqi~\cite[Theorem~2]{haqi} obtains $O_d(n\log n)$
mixing for $q\ge d+5$. Here we have to work with lists which can
be as short as one.

\subsection*{The two estimates we need}
Fix a large absolute constant $\kappa\ge100$. For the rest
of the mixing proof we use the rate
\begin{equation}\label{eq:cap}
                s_v=\frac{1}{\max\{\kappa\log d,a_v\}} .
\end{equation}
The total clock rate, counting the choice of the present colour,
is $\min\{1,a_v/(\kappa\log d)\}$. It is one on a long list.
On a short list we slow the clock to keep the rate of a move
to any particular colour small. We can now use Lemma~\ref{lem:gap}
with $M=1$, provided we can control the change of rates around
a square. We shall prove
\begin{equation}\label{eq:last}
           \|\mathcal L f\|_\mu^2\ge S/2+H/8+J .
\end{equation}
To apply Lemma~\ref{lem:gap} we can normalise $\cE=1$ and
assume $\|\mathcal L f\|_\mu^2\le1$. It remains to bound $S+H$
from below and to show that $J$ cannot cancel this gain.

The distinction between two ranges of $q$ will matter only in
these last estimates. Fix $K$ sufficiently large in terms of
$\kappa,\varepsilon$. We say that we are near the transition if
\begin{equation}\label{eq:window}
  q\ge\frac{d}{\log d-2\log\log d+\log 2-\varepsilon}
             \qquad\text{and}\qquad q e^{-d/q}\le K\log d .
\end{equation}
In this range
\begin{equation}\label{eq:windowchoices}
 \tfrac12 e^\varepsilon\log d\le q e^{-d/q}\le K\log d,\qquad
 d/q=\log d-2\log\log d+O_{\varepsilon,K}(1).
\end{equation}
Indeed $d/\log d\le q\le 2d/\log d$ by monotonicity, and we
can now take logarithms. We prove
\begin{align}
 1&\le C_{\kappa,\varepsilon,K}(S+H)+o_d(1),\label{eq:coercion}\\
 J&\ge-o_d(1)(1+H).\label{eq:sharpsign}
\end{align}
For larger palettes, meaning $q e^{-d/q}>K\log d$ and $q\le2d$,
we prove
\begin{align}
 1&\le C_{\rm list}(S+H)+o_d(1),\label{eq:mids}\\
 J&\ge-C_{\rm adj}\kappa^{-1/2}(1+H),\label{eq:coarse}
\end{align}
with absolute constants $C_{\rm list},C_{\rm adj}$. The reason for the different
errors is simple. A list of length $0.30\log d$ contributes
only $0.30/\kappa$ per unit of energy to $S$. Near the transition
we must therefore make the error in the signed term small
\emph{after} fixing $\kappa$. For larger palettes the typical
list is long enough for the full clock rate.

\subsection*{A move and its environment}
For example, a red-to-blue move at $x$ is possible exactly when
all its neighbours avoid both red and blue. This explains why the
same environment can be used on the two sides of a move.
For each $\gamma=(x,a,i)$ with $x\in V$ and $a,i\in[q]$ distinct,
let $\pi_\gamma$ be the
uniform law on proper colourings $\tau$ of $G-x$ with all neighbours
of $x$ avoiding $a,i$. Omit empty spaces. Put
$w_\gamma=|\operatorname{supp}\pi_\gamma|/|\Omega|$,
$h_\gamma=f(\tau,x=i)-f(\tau,x=a)$, and write
\[
         [Z]=\tfrac12\sum_\gamma w_\gamma \E_{\pi_\gamma} Z_\gamma .
\]
The brackets are an unnormalised sum over directed moves.
For instance $[1]=\tfrac12\E_\mu\sum_x(a_x-1)$. The notation
$(\tau,x=a)$ means that we complete $\tau$ by giving $x$ colour
$a$. Evaluate the original lists and rates in this completion.
Let $\widehat A_y$ be the list at $y\ne x$ after excluding colours on
neighbours in $G-x$ and also $a,i$ when $y\sim x$. Put
$p_y=|\widehat A_y|$ and $p_x=a_x$. For $y\ne x$, $p_y\le a_y\le p_y+1$.
For a real function $F$ of the environment write
\[
 \cD_\gamma(F)=\tfrac12\E_{\pi_\gamma}
    \sum_{y\ne x}\sum_{j\in \widehat A_y}s_y\big(F(\tau_y^j)-F(\tau)\big)^2 .
\]
When using brackets on a scalar such as $\cD_\gamma(F)$ the
inner expectation does nothing. From now on we suppress the
subscript on $h_\gamma$ inside brackets. The possible changes at
$y$ are exactly the second moves in the squares through $\gamma$,
apart from the harmless choice of staying put. In particular at
unit rates $H=[\cD_\gamma(h)]$. The two factors of $1/2$, one
from the brackets and one from the Dirichlet form, give the
factor $1/4$ in \eqref{eq:h}. Thus $H$ measures the variation
of a move's increment under changes in its surroundings.

\subsection*{The error on a square}
On the square with directions $x,y$ write
$\chi_x=\one_{\{s_x(\sigma_y^j)\ne s_x(\sigma)\}}$, and define
$\chi_y$ by exchanging the two moves. Put
\begin{equation}\label{eq:B}
 B=\E_\mu\sum_{x\ne y}\sum_{\square(x,y)}
                     s_x^3s_y\chi_x g_{x,i}^2 .
\end{equation}
Only adjacent pairs contribute to \eqref{eq:B}.
\begin{lemma}\label{lem:square}
For $\kappa\ge1$ and $d$ large enough, with an absolute constant $C$,
\[
             \|\mathcal L f\|_\mu^2\ge S+J+\tfrac14 H-CB .
\]
\end{lemma}
\begin{proof}
The diagonal and the incompatible moves give $S+J$ just as
in Lemma~\ref{lem:unit}. Use the same four corners.
Write $u_\delta$ for the rate at $x$ along the edge with second
index $\delta$, and $v_\epsilon$ for the rate at $y$ along the
edge with first index $\epsilon$. The four products,
with the common probability of a corner removed, sum to
\[
 (u_1D_1-u_0D_0)(v_1F_1-v_0F_0).
\]
Since $D_1-D_0=F_1-F_0=\Delta$, expand the first factor
as $u_1\Delta+(u_1-u_0)D_0$, and similarly the second. Since
$|u_1-u_0|\le u_1u_0\chi_x$ and likewise at $y$, the product is
at least
\[
 u_1v_1\left[\tfrac12\Delta^2-
            C(u_0^2\chi_xD_0^2+v_0^2\chi_yF_0^2)\right]
\]
by Young's inequality. Here the rate difference bound follows
by taking reciprocals in \eqref{eq:cap}, since changing one
neighbour changes the list length by at most one.
Average this bound over the four choices
of starting corner, reversing axes as needed. The mean of $u_1v_1$
is the mean of $s_xs_y$ over the corners. The ratios of corresponding
rates are at most $1+1/(\kappa\log d)$. The two errors are bounded by the
contributions to $CB$ in the two orders. After summing over the squares we may therefore keep at least
$H/4$ and subtract $CB$.
\end{proof}

In the environment of a move we have
\begin{equation}\label{eq:env}
 \cE=[s_xh^2],\quad S=[a_xs_x^2h^2],\qquad
 [\cD_\gamma(\sqrt{s_x}h)]\le C(H+B).
\end{equation}
For the inequality use
$|\sqrt{s'_x}-\sqrt{s_x}|\le C s_x^{3/2}\chi_x$
and $s'_x\le 2s_x$, where a prime means evaluation after the
second move. This observation will allow us to use the same
Dirichlet form for all the error estimates.

\subsection*{How often can the rate change?}
Fix a colour missing from $N(x)$. If it is easy for many neighbours
to move to that colour, then it is unlikely to be missing. The
calculation below uses this observation even when a squared
increment favours the unlikely event. The local graph assumptions
are those of Section~\ref{sec:transferone}.
\begin{lemma}\label{lem:rates}
For $q\le2d$ and $\kappa\ge1$, with an absolute constant $C$,
\[
             B\le \frac C\kappa S+\frac{C}{\kappa\log d}H
\]
when $d$ is large enough.
\end{lemma}
\begin{proof}
Recolouring $y$ alters $a_x$ by at most one. A decrease requires the
new colour $j$ to be missing at $x$ before the move. If the rate
changes, the larger list has size strictly above $\kappa\log d$.
For an increase
reverse the $y$-move to get a decrease. In this reversal $s_y$ is
unchanged, $s_x$ changes by a factor at most two, and
$g_{x,i}^2$ before reversal is at most twice its value afterwards
plus $2\Delta^2$. Thus, putting $F=\sqrt{s_x}h$,
\begin{equation}\label{eq:reverse}
 B\le \frac{C H}{(\kappa\log d)^2}+
 C\left[F^2\one_{\{a_x>\kappa\log d\}}s_x^2\sum_{j\in A_x}\sum_{y\sim x}s_y\one_{\{j\in \widehat A_y\}}\right].
\end{equation}
Indeed the $\Delta^2$ terms contain an extra $s_x^2\le(\kappa\log d)^{-2}$
relative to $H$. We enlarged the list of allowable second moves
after reversal, which only increases the upper bound.

Fix $\gamma$. Omit both endpoints of any edge in $N(x)$ and
condition on all colours except the remaining neighbours $Y$.
The omitted sites contribute at most $2/(\kappa\log d)$ per missing colour.
The law $\nu$ on $Y$ is a product of uniform lists $\widehat A_y$ with
$p_y$ and $s_y$ fixed. Put
\[
          W_j=\sum_{y\in Y}s_y\one_{\{j\in \widehat A_y\}},\qquad
          Z=\sum_{j:W_j>10\log d}W_j\one_{\{j\in A_x\}} .
\]
For any set $J_0$ of colours, the chance of missing all of them
is at most
\[
 \prod_{y\in Y}\left(1-\frac{|\widehat A_y\cap J_0|}{p_y}\right)
               \le \exp\left(-\sum_{j\in J_0}W_j\right)
\]
since $s_y\le1/p_y$. Expanding a product with nonnegative coefficients
therefore gives
\[
           \log \E_\nu e^{Z/2}
              \le\sum_{j:W_j>10\log d} e^{-W_j/2}
              \le 2d^{-4}.
\]
In particular the terms of weight at most $10\log d$ in
\eqref{eq:reverse} cost at most
$10a_x s_x^2\log d\le (10/\kappa)a_xs_x$ before multiplication by $F^2$.
The two omitted sites cost at most $2a_xs_x^2/(\kappa\log d)$.
The remaining expression to bound on this fibre is
$\E_\nu[F^2Z]/(\kappa\log d)^2$.

For a nonnegative function $X$ under a finite law $\nu$, put
$\Ent_\nu(X)=\E_\nu[X\log(X/\E_\nu X)]$, with zero terms
interpreted by continuity. For real $Y'$ we have
\begin{equation}\label{eq:var}
 \E_\nu F^2 Y'\le\Ent_\nu(F^2)
                    +\log(\E_\nu e^{Y'})\,\E_\nu F^2 .
\end{equation}
This is Jensen's inequality with density $F^2/\E_\nu F^2$, with
the zero case immediate. On a product of uniform lists, let
$\cD_{\nu,y}$ denote the single-coordinate form with jump rate
$s_y$ to each entry. Then
\begin{equation}\label{eq:entropy}
 \Ent_\nu(F^2)\le
   \sum_{y:p_y\ge2}
    \frac{2(\log p_y+2)}{p_y s_y}\cD_{\nu,y}(F).
\end{equation}
For a uniform list of size $m$ normalise $\E F^2=1$. On
$[0,\sqrt m]$ the function $z^2\log z^2-z^2+1$ vanishes to second
order at one and has second derivative bounded above by
$2\log m+4$ on the interior. Thus the entropy is at most
$(\log m+2)\E(|F|-1)^2\le 2(\log m+2)\Var(F)$.
The form is $ms_y\Var(F)$. To pass to a product, use
\[
 \Ent_{\nu_1\otimes\nu_2}(X)=
 \E_{\nu_1}\Ent_{\nu_2}(X)+\Ent_{\nu_1}(\E_{\nu_2}X)
 \le \E_{\nu_1}\Ent_{\nu_2}(X)+\E_{\nu_2}\Ent_{\nu_1}(X).
\]
The identity follows by expansion and the inequality by convexity
of entropy, or directly by the log-sum inequality. Induction
proves \eqref{eq:entropy}.

Since $1/s_y\le \kappa\log d+p_y+1$, the coefficient in
\eqref{eq:entropy} is $O(\kappa\log d)$. Use \eqref{eq:var}
with $Y'=Z/2$ to obtain
\[
 \frac{\E_\nu F^2Z}{(\kappa\log d)^2}\le
    \frac{C}{\kappa\log d}\sum_{y\in Y}\cD_{\nu,y}(F)
                  +\frac{4d^{-4}}{(\kappa\log d)^2}\E_\nu F^2 .
\]
Since $a_xs_x\ge1/(\kappa\log d)$, the last term is at most
$4d^{-4}\E_\nu[a_xs_x F^2]/(\kappa\log d)$. Average over the fibres
and then the moves. Equations~\eqref{eq:reverse} and \eqref{eq:env}
give
\[
 B\le \frac C\kappa S+\frac{C}{\kappa\log d}(H+B).
\]
Absorb the last term involving $B$.
\end{proof}

Combining Lemmas~\ref{lem:square} and \ref{lem:rates} proves
\eqref{eq:last} for sufficiently large absolute $\kappa$.
Whenever $\cE=1$ and $\|\mathcal L f\|_\mu^2\le1$, we also have
\begin{equation}\label{eq:bounded}
             H\le C_d=8\left(1+\frac{2d}{\kappa\log d}\right).
\end{equation}
Indeed $J\ge-2d/(\kappa\log d)$ by the adjacency norm and $s_v\le1/(\kappa\log d)$.

\division{Part II}{The list at a legal move}
\section{A uniform vertex under a nonuniform law}\label{sec:emp}
Our aim in this part is to prove \eqref{eq:coercion} and
\eqref{eq:mids}. Assume throughout that $\cE=1$ and
$\|\mathcal L f\|_\mu^2\le1$. We first study the list at a
uniform vertex, then transfer the estimate to the vertex of a
move chosen according to its contribution to $\cE$.

Put $F_\gamma=\sqrt{s_x}h_\gamma$. For $\cE=1$ we have a probability
law $\tau_*$ on moves and environments given by
\[
         \E_* Z=[F_\gamma^2 Z],\qquad S=\E_*[a_xs_x].
\]
Thus the move is chosen in proportion to its contribution to the
Dirichlet form. In the example of the indicator of a cut from
Section~1 this means picking a crossing edge with probability
proportional to its rate, then orienting it uniformly. Its location $x$ may be very far from uniform.
Under \eqref{eq:bounded}, \eqref{eq:env} and Lemma~\ref{lem:rates}
give $[\cD_\gamma(F_\gamma)]\le C'_d$ since $S\le1$.
We now show that at a second, uniformly chosen vertex this change
of law has very little effect on a resampling calculation.
\subsection*{An empirical resampling identity}
At $z$ remove $x$ from $N(z)$ if present and remove both endpoints
of any edge within $N(z)$. Expose all colours outside the remaining
independent set. This fixes the lists $\widehat A_y$ there. For a prescribed
number $m$ also expose the colours at the sites with $p_y<m$.
Write $Q_z$ for conditional expectation on this fibre. The
unexposed sites have independent uniform colours from their lists.
We also use the one-site experiment at $z\ne x$, resampling $z$
uniformly on its list, with the identity at $x$.

A fibre is the set of fillings consistent with the exposed data.
If $0\le Y_z\le1$ is any local test depending on the colours
within a fixed radius of $z$, then for either experiment
\begin{equation}\label{eq:emp}
        \E_*\left|\frac1n\sum_z(Y_z-Q_zY_z)\right|=o_n(1).
\end{equation}
Here the test and fibre may depend on the move, and the graph is
fixed. To see this let $R_z=Y_z-Q_zY_z$ and
$D=n^{-1}\sum_z R_z$. On a fibre at $z$, at most $O_d(1)$ of
the terms of $D$ vary since every $R_w$ is local. Thus $D$ differs
from $Q_zD$ by $O_d(1/n)$. In $[F^2R_zD]$ first make this
replacement, then replace $F^2$ by $(Q_z F)^2$, after which the
term is zero. Factoring the difference of squares and applying
Cauchy--Schwarz gives
\[
 \E_*D^2\le O_d(1/n)+2\left(\frac1n
              \sum_z[(F-Q_zF)^2]\right)^{1/2}=o_n(1).
\]
Indeed the conditional variance on each product fibre is at most
$C_d$ times the form on the resampled sites by variance
tensorisation and $p_ys_y\ge 1/(\kappa\log d+1)$. Each site occurs in at
most $d+1$ experiments. This proof is uniform in the function
and requires no mixing assumption for the full environment.

\section{From a few long lists to nearly all lists}\label{sec:improve}
Lemma~\ref{lem:poor} gives a fraction of long lists that might be
arbitrarily small as $\varepsilon$ decreases to zero. One cannot simply
discard all other neighbours in the coupon calculation. Instead
we keep their colours fixed, and use the random edges among
these vertices to estimate how many labels they leave.

Here is the estimate we will need.
\begin{proposition}\label{prop:rare}
For some $\theta_*>0$ depending only on $\varepsilon$,
\[
  \PP_*\big(|\{v:p_v<\theta_* q e^{-d/q}\}|>n/(\log d)^{16}\big)=o_n(1).
\]
\end{proposition}
For $q>2d/\log d$ take $\theta_*\le\delta$ in
Lemma~\ref{lem:poor}. Since $p_v\ge a_v-1$, at most
$d^{-\alpha}n<n/(\log d)^{16}$ vertices can fail the bound.
For the rest of the proof we may therefore assume
$d/\log d\le q\le2d/\log d$.

\subsection*{Exposing the edges at vertices with short lists}

For this step we use the independent-edge graph
$G(n,d/n)$ in which each possible edge is present independently
with probability $d/n$. Two observations make this useful.
First, conditioning on regularity costs at most $d^n$ for
large $d,n$. Indeed the probability of regularity is
\begin{multline*}
 \frac{(dn-1)!!}{(d!)^n}\PP_{\rm pair}(\text{simple})
   (d/n)^{dn/2}(1-d/n)^{\binom n2-dn/2}\\
 =\exp\{-n(\log(d!)-d\log d+d)+o_n(n)\}
\end{multline*}
by Stirling's formula. Second, if each vertex test uses only edges incident to that vertex,
then for any specified set of vertices, one test per vertex,
\begin{equation}\label{eq:twotest}
     \PP(\text{all fail})\le\prod_z \PP(z\text{ fails})^{1/2}.
\end{equation}
Integrate the independent edge variables one at a time, using
Cauchy--Schwarz on the at most two factors containing the current
variable. Each is replaced by its conditional $L^2$ norm.
This also works conditionally after some edges have been revealed.

\begin{lemma}[The exposure]\label{lem:expose}
Suppose $d/\log d\le q\le 2d/\log d$. Use the neighbour
experiment at threshold $m=\delta_0 q e^{-d/q}$ for
any fixed $\delta_0>0$, with $T=\{y\ne x:p_y<m\}\cup\{x\}$
and $t=|T|/n$. In the independent-edge graph fix the move,
the proposed colouring and the proposed set $T$. Reveal only
edges with at least one endpoint outside $T$.
For each $z\in T$ with external degree at most $d(1-t)+q/10$,
there are nonnegative numbers $\alpha_i,\beta_i$ determined
by this exposure and independent indicators $J_i$ at this
centre, such that on every valid completion
\begin{equation}\label{eq:reveal}
 \begin{gathered}
 Q_zp_z\ge\sum_{i=1}^q e^{-\alpha_i}J_i-4,\qquad
 \E J_i\ge e^{-\beta_i},\\
 \frac1q\sum_i\beta_i=\frac{dt}{q}+o_n(1),\qquad
 \frac1q\sum_i(\alpha_i+\beta_i)\le \frac dq+C_{\delta_0}.
 \end{gathered}
\end{equation}
The indicators use only unexposed edges at $z$.
A valid completion here has the proposed environment and $T$,
and satisfies the local graph assumptions.
\end{lemma}
\begin{proof}
The exterior lists are known, and we can ignore exposures with
any $p_y<m$ off $T$. We do not condition on validity.
Let $T_i$ be the class of colour $i$ in $T$ and set
\begin{align*}
 t_{y i}&=\one_{\{i\in \widehat A_y\}}/p_y,&
 w_i&=\prod_{y\in N(z)\setminus T}(1-t_{y i}),\\
 \alpha_i&=\frac m{m-1}\sum_{y\in N(z)\setminus T}t_{y i},&
 \beta_i&=-|T_i|\log(1-d/n).
\end{align*}
We have
$w_i\ge e^{-\alpha_i}$ and
\[
 q^{-1}\sum_i(\alpha_i+\beta_i)
 \le q^{-1}\bigg(\frac m{m-1}(d(1-t)+q/10)+dt\bigg)+o_n(1)
 \le \frac dq+C_{\delta_0}.
\]
Let $J_i$ indicate that $z$ has no neighbour in $T_i$.
These are independent over $i$ at fixed $z$, with means at
least $e^{-\beta_i}$. On any completion with the stated
properties,
\[
 Q_zp_z\ge \sum_i w_i J_i-4 .
\]
Indeed the frozen internal neighbours rule out just their colours.
Counting $x$ as a possible blocker can only lower this bound.
Removing factors for omitted triangle endpoints increases the
products, and fixing their colours rules out at most two labels.
Base restrictions cost at most two more.
Replacing $w_i$ by its lower bound gives \eqref{eq:reveal}.
The cost over $d/q$ in the average is at most
$1/10+(d/q+1/10)/(m-1)+o_n(1)$, which is bounded by
\eqref{eq:gain}.
\end{proof}

Here is the useful consequence. For $0<M\le1$ truncate each
summand to at most $M$, putting
$Z=\sum_i\min(e^{-\alpha_i},M)J_i$. For any real $R$,
\begin{equation}\label{eq:tangent}
 e^R\E Z\ge \sum_i(1+R-\alpha_i-\beta_i)
              -\sum_i(1+R-\beta_i-M e^{R-\beta_i})_+ .
\end{equation}
Indeed the first sum is the tangent bound for the exponential,
and the second bounds the possible deficit from truncation.
Here $a_+=\max(a,0)$. A deficit is at most $\log(1/M)$,
by maximising $1+s-Me^s$ over $s$. The advantage is that
\[
            \PP(Z\le \E Z/2)\le\exp(-\E Z/(8M)).
\]
Indeed the exponential moment argument for independent variables
in $[0,1]$ applies to $Z/M$. Convexity lets us replace each
summand by a Bernoulli variable of the same mean. Truncation
can therefore buy a large factor in the exponent while losing
little in the mean.

The following lemma trades a smaller output threshold for a
smaller exceptional set. Here $h$ denotes a fraction, unrelated
to the increment $h_\gamma$.

\begin{lemma}[Changing the threshold]\label{lem:round}
Fix $\delta_0>0$, $0<t_0<t_1<1$, and an exponent $P>0$ with
$P(1-t_1)>1$. Use $m=\delta_0 q e^{-d/q}$ in the neighbour experiment.
There is $c_0>0$ such that with high probability, for all moves
and environments with
$T=\{y\ne x:p_y<m\}\cup\{x\}$ and $|T|\le t_0n$, and simultaneously
for $h$ in any prescribed finite grid in $[(\log d)^{-14},1]$ on which
$h^{Pt_1}\log d\to\infty$ uniformly as $d\to\infty$,
\begin{equation}\label{eq:round}
       |\{z\in T:Q_zp_z<c_0 h^{Pt_1} q e^{-d/q}\}|\le hn .
\end{equation}
The grid may depend on $d$. For a single fixed $h>0$ the divergence condition is automatic.
\end{lemma}
\begin{proof}
Put $T=\{y\ne x:p_y<m\}\cup\{x\}$, $t=|T|/n$.
It is important that we test only centres in $T$.
For all but $hn/4$ of these centres the number of neighbours
outside $T$ is at most $d(1-t)+q/10$, by \eqref{eq:expander}
since $d/q^2=o_d((\log d)^{-14})$.
Use the exposure in Lemma~\ref{lem:expose} on the proposed
colouring and $T$, and apply \eqref{eq:tangent} with
\[
 M=M_* h^P,\qquad R=d/q+C_{\delta_0}+t_1\log(1/M),
\]
where $M_*\in(0,1)$ is a small fixed constant. Each deficit
is at most $\log(1/M)$.
The deficit vanishes for $\beta_i\le \sqrt{t_0/t_1}\,d/q$ for
large $d$, since $M$ is at least an inverse power of $\log d$ times
a constant. By the sum of the $\beta_i$ the other indices
number at most $(\sqrt{t_0t_1}+o_n(1))q\le t_1 q$.
It follows on summing the tangents that
\[
                   \E Z\ge q e^{-R}\ge c_{\delta_0}M^{t_1}q e^{-d/q}.
\]
By the grid hypothesis the last lower bound diverges uniformly. The summands lie
in $[0,M]$. Thus the probability of $Z$ below half this lower
bound is at most $\exp(-c_{\delta_0,\varepsilon}M^{t_1-1}\log d)$ by \eqref{eq:gain} and the
multiplicative Chernoff bound. Take $c_0$ small enough to
accommodate the four lost labels.

Use \eqref{eq:twotest} on the conditional failures.
If \eqref{eq:round} fails there are at least $hn/2$ failures
passing the degree test. Since
$hM^{t_1-1}\ge M_*^{t_1-1}$ we can choose $M_*$ small enough
to make their joint cost at most $d^{-5n}$.
The $nq^2(4q)^n$ choices per grid point and the cost of
conditioning on regularity are absorbed by this bound.
\end{proof}

\subsection*{Why a reciprocal appears}
A first application with fixed $h$ reduces the exceptional fraction
to a small constant. A second, on geometric scales, bounds the
mean reciprocal list length. A final resampling then delivers
a common threshold of order $q e^{-d/q}$ with a very small exceptional
fraction. The reciprocal arises because a draw from a list of
length $p$ contributes $-p\log(1-1/p)=1+O(1/p)$ to the total
logarithmic cost of avoiding colours, for $p\ge2$.

\begin{proof}[Proof of Proposition~\ref{prop:rare}]
For any application of Lemma~\ref{lem:round} put
$w=c_0 h^{Pt_1}q e^{-d/q}$, decreasing $c_0$ so that $w/2<m$.
Use \eqref{eq:emp} with
$Y_z=\one_{\{p_z<w/2,\ Q_zp_z\ge w\}}$.
The mean condition is constant on its fibre and $Q_zY_z\le
e^{-cw}$ by \eqref{eq:na}. The remaining vertices with
$p_z<w/2$ necessarily belong to $T$ and are counted by
\eqref{eq:round}. Hence, on the input size condition, apart
from an event of $\tau_*$-probability $o_n(1)$,
\begin{equation}\label{eq:dist}
       n^{-1}|\{z:p_z<w/2\}|\le 2h
\end{equation}
provided $e^{-cw}<h/2$. This argument never conditions a
resampling on the input size condition.

\stage{1}{A small exceptional fraction.}
Use $\delta_0=\delta$, $t_0=1-\eta$, $t_1=1-\eta/2$
and $h=1/1000$, taking $P$ sufficiently large. The input
condition holds for every environment by Lemma~\ref{lem:poor}
with $S=V$ and $j=0$. Indeed $p_y<\delta q e^{-d/q}$ implies
$a_y-1\le p_y<2\delta q e^{-d/q}$, and the one extra site $x$
is absorbed by the margin $\eta n$. We obtain a fixed $\delta_1>0$ such
that the fraction with $p_y<\delta_1 q e^{-d/q}$ is at most $1/500$
outside an event of probability $o_n(1)$.

\stage{2}{The mean reciprocal.}
Use $\delta_0=\delta_1$, $t_0=1/200$, $t_1=1/100$, $P=2$
and $h=2^{-j}$ down to the first value below $(\log d)^{-13}$.
All these thresholds $w$ are at least $c'(\log d)^{0.73}$ for
large $d$. There are finitely many tests at fixed $d$.
Summing \eqref{eq:dist} over the resulting intervals gives
\begin{equation}\label{eq:recip}
                         \frac1n\sum_y\frac1{p_y}\le C_\varepsilon/\log d
\end{equation}
outside a set of probability $o_n(1)$. Indeed the interval
between successive thresholds costs at most
$C 2^{-j}2^{(j+1)/50}/\log d$, the part above the first costs
$O(1/\log d)$ and the remainder costs $O((\log d)^{-13})$.

\stage{3}{A common length.}
Resample every eligible neighbour, including lists of
size one. By \eqref{eq:expander} applied to $1/p_y$, on
\eqref{eq:recip} all but $O_\varepsilon((\log d)^2 n/d)$ centres have
$\sum_{y\sim z}1/p_y\le (C_\varepsilon+1)d/\log d$. At each such centre at
most $(C_\varepsilon+1)d/\log d$ neighbours have singleton lists. This alone
would be too many. Instead use the last grid point also, which
bounds the fraction of singleton lists by $2(\log d)^{-13}$.
By \eqref{eq:expander} all but $O((\log d)^4 n/d)$ centres have
at most $d/(\log d)^2$ singleton neighbours.
Exclude these fixed colours, the triangle endpoints and the base
restrictions. At least $q'\ge q-d/(\log d)^2-5$ labels remain.
For each of the other draws use $-\log(1-t)\le t+2t^2$
for $0\le t\le1/2$. The sum of the negative logarithms of all
avoidance factors over remaining labels is at most
$d+2(C_\varepsilon+1)d/\log d$. Jensen's inequality therefore gives
\[
 Q_z p_z\ge q'\exp(-(d+2(C_\varepsilon+1)d/\log d)/q')\ge 2\theta_* q e^{-d/q}
\]
for a sufficiently small fixed $\theta_*>0$, since $d/q\le\log d$
and the change in the exponent is $O_\varepsilon(1)$. Apply \eqref{eq:emp}
once more to the event $p_z<\theta_* q e^{-d/q},\ Q_zp_z\ge2\theta_* q e^{-d/q}$.
The conditional probability is at most $d^{-c\theta_*}$,
and the fraction of exceptional centres is $O_\varepsilon((\log d)^4/d)$.
Both are below $(\log d)^{-16}/4$ for large $d$. This proves the claim.
\end{proof}

Set $\theta=\theta_*/2$, decreasing $\theta_*$ if necessary
so that $0<\theta<0.01$. In view of \eqref{eq:gain}, the
proposition applies in particular at threshold $\theta\log d$.
Choose $K\ge\max\{100\kappa,2\kappa/\theta_*\}$.
For larger palettes we have proved all we need at a uniform vertex,
namely
\begin{equation}\label{eq:midtyp}
  \PP_*\big(|\{v:p_v<\kappa\log d\}|>n/(\log d)^{16}\big)=o_n(1).
\end{equation}
For these palettes one can proceed directly to Section~\ref{sec:sweep}.
For the next two sections assume \eqref{eq:window}.

\section{Balance for a single colour}\label{sec:balance}
Continue to work under $\tau_*$ and complete the colouring with
$x=a$. We will need estimates valid for \emph{every} colour, since
the target of the move is itself random. Write $I_i=\sigma^{-1}(i)$.

We need two facts. Very few members of any one colour class
should have a short list. Also, a positive fraction of all lists
should have length at most a constant times $\log d$. The second
statement may seem to go in the wrong direction. Upper bounds
on list lengths give \emph{lower} bounds on the activities of the
independent sets hidden in the colouring.

For any $I\subseteq V$ put
$D(I)=\{v\notin I:N(v)\cap I=\varnothing\}$. If $I$ is a colour
class, $D(I)$ is the set of possible arrivals into that class.
\begin{lemma}\label{lem:holes}
With high probability every independent set has size less than
$4\frac{n\log d}{d}$. Given any fixed $\zeta>0$, there is a constant $C_\zeta$
such that simultaneously for every independent set $I$ of size
$tn/d$,
\[
 t\ge d/q+C_\zeta\ \Longrightarrow\ |D(I)|<\zeta n (\log d)^2/d.
\]
For each fixed $C_1>0$ there is $C_2$ such that
$t\ge d/q-C_1$ implies $|D(I)|\le C_2 n(\log d)^2/d$.
\end{lemma}
\begin{proof}
The chance that a specified set of size $m$ is independent
in the pairing is at most $\exp(-dm(dm-1)/(2dn))$. Expose
its stubs in order, avoiding those remaining in the set.
A union bound at $m=\lceil4\frac{n\log d}{d}\rceil$ proves the first assertion.

Fix such a set of size $tn/d$ with $t\le4\log d$. Given independence
its partners are a uniform subset of $tn$ exterior stubs.
Choose them instead by independent marking with probability
$t/(d-t)$ and condition on the total. The conditioning costs a
polynomial factor at fixed $d$. The number of unmarked exterior
vertices before conditioning is binomial of mean at most $n e^{-t}$
(where an unmarked vertex has no marked stub). The number of
candidate sets of one size is at most $\exp(5n(\log d)^2/d)$.
For any fixed $A>0$ the probability of at least $A n(\log d)^2/d$
unmarked vertices before conditioning is bounded by
\[
 \left(\frac{e d e^{-t}}{A (\log d)^2}\right)^{A n (\log d)^2/d}
\]
whenever the base is below one. The dependence on the palette
enters only here. By \eqref{eq:windowchoices},
\[
       \frac{d e^{-d/q}}{(\log d)^2}
         =\frac{d}{q\log d}\,\frac{q e^{-d/q}}{\log d}
         \le K .
\]
For $t\ge d/q+C_\zeta$ and $A=\zeta$ the base is at most
$K e^{1-C_\zeta}/\zeta$. Taking $C_\zeta$ large makes its
logarithm smaller than $-6/\zeta$. For $t\ge d/q-C_1$ the
base is at most $K e^{1+C_1}/A$, so we get the same bound
$\exp(-6n(\log d)^2/d)$ by taking $A=C_2$ large. Sum over
sizes and condition on simplicity.
\end{proof}

The next lemma comes from balancing arrivals into a colour
class against departures from it.
\begin{lemma}\label{lem:balance}
There are fixed $\epsilon_0,c_1,C_1>0$ such that, apart from
an event of $\tau_*$-probability $o_n(1)$,
\begin{align}
 |\{v\in I_i:a_v\le 2\epsilon_0 \log d\}|&\le n/(d(\log d)^4)
                 &&(i\in[q]),\label{eq:pin}\\
 |\{v:a_v\le C_1 \log d\}|&\ge c_1 n .\label{eq:many}
\end{align}
\end{lemma}
\begin{proof}
Use the neighbour experiment with threshold $\theta \log d$ from
Proposition~\ref{prop:rare}. If at most $d/(\log d)^2$ neighbours
have $p_y<\theta \log d$, the conditional mean of $p_z$ is at least
$4\epsilon_0 \log d$ for small fixed $\epsilon_0>0$. Indeed, omitting
the frozen labels, $x$, base restrictions and triangle endpoints,
at least $q'\ge q-d/(\log d)^2-5$ labels remain. Jensen gives the lower
bound $q'\exp\big(-\frac{d}{q'}\frac{\theta\log d}{\theta\log d-1}\big)$.
To check the number of exceptions, let $B$ be the set with
$p_y<\theta \log d$. When $|B|\le n/(\log d)^{16}$, a centre with more
than $d/(\log d)^2$ neighbours in $B$ has deviation at least $d/(2(\log d)^2)$
from $d|B|/n$. By \eqref{eq:expander} there are at most
$C|B|(\log d)^4/d\le C n/(d(\log d)^{12})$ such centres.
Apply \eqref{eq:emp} to
\[
 Y_z=\one_{\{\sigma(z)=i,\ p_z\le2\epsilon_0\log d,\
                             Q_z p_z\ge4\epsilon_0\log d\}} .
\]
Both the colour at the centre and the conditional mean are
fixed on this fibre. The sum of the conditional expectations is
at most $|I_i|d^{-c\epsilon_0}$ by \eqref{eq:na}. Use
$|I_i|\le4\frac{n\log d}{d}$ and $a_z\ge p_z$ to obtain \eqref{eq:pin}.
At fixed $d$ we can take simultaneous errors below any fixed
positive multiple of $n$ for all $q$ tests.

Now use the single-site experiment with the indicator of
$\sigma(z)=i$. Apart from $x$ and its neighbours its conditional
mean is $\one_{\{i\in A_z\}}/a_z$. Thus for every $i$,
\begin{equation}\label{eq:flow}
 \left|\sum_{v\in I_i}(1-1/a_v)-
                  \sum_{v\in D(I_i)}1/a_v\right|\le n/d^3
\end{equation}
except with probability $o_n(1)$. For the incoming term we
also need that short lists elsewhere cannot provide the flow.
Apply the same identity to
$\one_{\{\sigma(z)=i,\ a_z\le2\epsilon_0 \log d\}}$, using the
fact that the list is independent of the colour at its site.
By \eqref{eq:pin},
\[
 \sum_{v\in D(I_i):a_v\le2\epsilon_0 \log d}1/a_v
                  \le n/(d (\log d)^4)+n/d^3 .
\]
In particular, whenever $t_i=d|I_i|/n\ge \tfrac{1}{2}\log d$, the right-hand
sum of \eqref{eq:flow} over longer lists alone is at least
$\frac{n\log d}{3d}$ for large $d$. Hence $|D(I_i)|\ge
\epsilon_0 n (\log d)^2/(2d)$. Lemma~\ref{lem:holes} implies
$t_i\le d/q+C$ for every colour, with $C$ fixed.

The average of the $t_i$ is exactly $d/q$, so at least half the
indices have $t_i\ge d/q-2C-1$. Call this set $J_0$.
Lemma~\ref{lem:holes} gives
$\sum_{i\in J_0}|D(I_i)|\le C' n \log d$.
By \eqref{eq:flow} their combined incoming sum is at least
$n/7$. The portion with $a_v>C_1\log d$ is at most $C'n/C_1$.
Choose $C_1$ large enough that this is at most $n/14$.
Since each vertex contributes at most one to the combined sum,
\eqref{eq:many} follows.
\end{proof}

\section{The list at a uniformly chosen vertex}\label{sec:typical}
The threshold $\theta$ obtained in Section~\ref{sec:improve}
by Proposition~\ref{prop:rare} may be
very small. In this section we recover a definite fraction of
the coupon prediction. We prove
\begin{equation}\label{eq:typical}
              \PP_*(|\{v:p_v<0.30\log d\}|>n/(\log d)^{10})=o_n(1).
\end{equation}
Why should the constant improve? When we redraw a neighbour
uniformly on a list of length $\theta \log d$, the logarithmic error
in the avoidance calculation, summed over $d$ draws and divided
by $q$, can be of order $1/\theta$. On the other hand, if we
allow the list itself to vary, the neighbour's colour may spread
over far more than $\theta \log d$ labels. The sum of the squares of
its colour probabilities measures this improvement.

We therefore resample an entire ball. This introduces a genuine
issue. With the exterior fixed, the colourings of a ball might
fall into several components. The square energy can only control
differences within one component. The way around this is to
allow a temporary change a little farther out.

For a set $D$ write $P_D$ for conditional expectation under
$\pi_\gamma$ given the exterior of $D$, always omitting $x$.
Thus $P_D$ averages a function over all proper fillings of $D$
consistent with the given exterior and the move.
\begin{lemma}\label{lem:bridge}
For each fixed $j$ and tests $|Y_v|\le1$ depending on colours
within any fixed distance of $v$,
\[
 \E_*\left|n^{-1}\sum_v(Y_v-P_{B_j(v)}Y_v)\right|=o_n(1).
\]
Here $B_j(v)$ is the closed ball of radius $j$ in $G$, and
$N[v]=N(v)\cup\{v\}$.
\end{lemma}
\begin{proof}
We give details of the component issue. Delete simultaneously
vertices with at least ten alternatives in the remaining graph,
using the original completed colouring. After a fixed number of
rounds the undeleted fraction can be made less than any prescribed
$\xi>0$, uniformly in the colouring. Indeed the first two rounds
and the subsequent degree estimates in Lemma~\ref{lem:batch}
take the fraction below $d^{-9}$. In particular, once the
remaining graph is small, deleting all vertices with ten
alternatives includes every deletion based on degree at most
$q/2$. From then on, any survivor
has degree at least $q-10$ in the preceding set, which spans
fewer than twice its size in edges. The fraction shrinks by a
factor at most $4/(q-10)$.

Let $m$ be the chosen number of rounds. Apart from $O_{d,j}(\xi)n$
centres and $o(n)$ others, the ball of radius $j+m+4$ is a tree,
is disjoint from $N[x]$, and every vertex at level $j+2$
was deleted by time $m$. Such a vertex can change in its own
branch keeping its parent fixed. At its deletion choose one
alternative different from the parent's original colour.
Every child blocking the alternative was deleted strictly earlier.
Change each such child by the same recursive rule, then move
the vertex. The recursion stops within $m$ levels.

To be precise, call the exterior successful if the larger ball is
a tree disjoint from $N[x]$ and each vertex at level $j+2$ can
change colour within its own branch while its parent and the
outermost level remain fixed. This is a property of the colours
outside $B_j(v)$. Deletion by round $m$ is only a sufficient
certificate for this property. Thus every environment has at
most $O_{d,j}(\xi)n+o(n)$ unsuccessful centres. The distinction
matters because the deletion round can depend on the filling.

On a successful exterior any two proper fillings of $B_j(v)$
are joined by moves within the larger ball leaving the exterior
restored at the end. First join them on the free tree by removing
a leaf, lifting a path inductively, moving the leaf to a third
colour before a collision, and restoring its target colour.
For a vertex $y$ at level $j+1$ consider each maximal interval
during which its parent uses the original colour of $y$. It has
a preceding and following parent colour by properness of the
two endpoints. Just before the interval, choose a spare colour
different from those two and the original colour of $y$.
Free it by changing each blocking child in its branch as above,
and move $y$. Immediately after the interval undo these moves.
Different branches are disjoint. This proves the claim.

Use the proof of \eqref{eq:emp} with
$R_v=Y_v-P_{B_j(v)}Y_v$ and $D=n^{-1}\sum_vR_v$. Replace the average $D$ in that proof
by its conditional expectation off the larger ball, changing it
by $O_{d,j,m}(1/n)$. Replace $F$ by its projection onto the
component of the single-site chain within that larger ball.
The averaged squared error is $O_{d,j,m}(1/n)$, since there
are only finitely many possible finite chains at fixed parameters,
each nonsingleton component has positive gap, and each site is
charged a bounded number of times. On successful exteriors this
projection is constant over the smaller fillings. The success
test is exterior-measurable for the smaller ball, so the term
with $R_v$ integrates to zero there. Explicitly, if $\Pi_v$ is
this component projection, $D_v$ the exterior average of $D$
for the larger ball, and $E_v$ the success event, then
\[
       [\one_{E_v} D_v(\Pi_v F)^2 R_v]=0
\]
by conditioning on the smaller exterior. The error in replacing
$F^2$ on $E_v$ is at most $C[(F-\Pi_vF)^2]^{1/2}$ by
Cauchy--Schwarz. On failures we may keep
the original $F$ and bound the averaged contribution by
$O_{d,j}(\xi)+o_n(1)$ by the deterministic count. Let $\xi$
decrease to zero after taking the limit in $n$.
Equivalently, for any required tolerance one fixes $m$ first
and uses just the corresponding high-probability graph event.
\end{proof}

\subsection*{Aligning the balls}
We use a common radius for adjacent vertices. For $Y$ a
single spin indicator and $D\subseteq D'$ nearby balls of
bounded radii, the preceding lemma gives, after averaging over
centres, the usual projection identity for
$(P_DY-P_{D'}Y)^2$ up to $o_n(1)$ in $\E_*$.
Indeed the cross product has the same average as $Y P_{D'}Y$
by resampling $D$, and this in turn as $(P_{D'}Y)^2$ by resampling
$D'$. The argument also holds when the balls are centred at
specified neighbours of the averaging vertex, by regrouping the
bounded number of tests at each centre. Comparing $B_j(v)$ and
$B_j(w)$ for $w\sim v$ to $B_{j+1}(w)$ and telescoping between
$B_{j-1}(w)$ and $B_{j+1}(w)$ gives
\begin{equation}\label{eq:telcol}
 \E_*\av_{2\le j\le R+1}
 \frac1n\sum_v\sum_{w\sim v}\sum_i
 \left|P_{B_j(v)}\one_{\{\sigma(w)=i\}}-
        P_{B_j(w)}\one_{\{\sigma(w)=i\}}\right|^2
 \le O_d(1/R)+o_n(1).
\end{equation}

More explicitly, for nested domains the vertex-averaged
expectation of the squared difference is that of
$(P_DY)^2-(P_{D'}Y)^2$ up to $o_n(1)$. Nonnegativity allows
one to enlarge the interval of domains to the two extreme balls
above. The difference of their squares telescopes separately
on even and odd radii. There are $dq$ terms per vertex,
a fixed number for the limit in $n$.

Here and below a convenient precise convention is the following.
If an exceptional probability is bounded by
$O_d(1/R)+o_n(1)$ for every fixed $R$, and the event in the
conclusion is independent of $R$, its limiting probability is
zero. All estimates are uniform over the functions in
\eqref{eq:bounded}. One can also work along any sequence of
graphs satisfying the fixed-radius properties for every fixed
radius eventually. Such sequences are sufficient by a diagonal
choice of a slowly increasing list of graph events.

\subsection*{The conditional colour probabilities}
The argument has three steps. Removing the root restores
independence of its branches. Next, for most colours, we find
many vertices at which that colour has probability at least
a constant times $\frac{\log d}{d}$. Expansion then makes the same colour
unlikely at nearly every vertex. Finally we return to the coupon
calculation with the improved second moments.
\begin{proof}[Proof of \eqref{eq:typical}]
Draw the radius uniformly as in \eqref{eq:telcol}, independently
of the move. Write $P_v=P_{B_j(v)}$ and
$\pi_{vi}=P_v\one_{\{\sigma(v)=i\}}$. The symbol $\pi_{vi}$
here is a number. With probability at least
$1-O_d(1/R)-o_n(1)$ the following deterministic conditions hold.
\begin{enumerate}
\item Except at most $d^{-4}n$ vertices, the ball is a tree
away from $N[x]$ and the sum of absolute discrepancies in
\eqref{eq:telcol} at that centre is at most $d^{-3}$.
This follows from Cauchy--Schwarz and Markov.
\item The average of $P_v\one_{\{p_v<\theta \log d\}}$ is at most
$2(\log d)^{-16}$ and that of $P_v\one_{\{p_v\le C_1\log d\}}$ is at least
$c_1/2$. Moreover
$d n^{-1}\sum_v\pi_{vi}=t_i+O(d^{-2})$ simultaneously for all
$i$. These follow from Lemma~\ref{lem:bridge},
Proposition~\ref{prop:rare} and Lemma~\ref{lem:balance}.
Here $t_i=d|I_i|/n\le d/q+C$ as in that proof.
\end{enumerate}
\stage{1}{Remove the root.}
Call a vertex regular if it passes the first test and
$P_v\one_{\{p_v<\theta \log d\}}\le (\log d)^{-2}$. All but $O(n/(\log d)^{14})$
vertices are regular, and for such vertices
$\max_i\pi_{vi}\le1/(\theta \log d)+(\log d)^{-2}$ by conditioning off
the site. Put $z_{vi}=\pi_{vi}$ on regular vertices and zero
elsewhere.

At a regular $v$ remove the root from the conditional tree.
Under the uniform law on this forest, with its exterior fixed,
the components are independent. Write $x_{wi}^{(v)}$ for the
probability that the child $w$ has colour $i$ in this law.
When the root is clear we suppress the superscript and put
\[
 W_i=\prod_{w\sim v}(1-x_{wi}),\qquad Z_v=\sum_i W_i .
\]
The root has distribution $\pi_{vi}=W_i/Z_v$. Indeed fixing
the root to $i$ forbids just $i$ on each branch. Conditional
on root colour $h$, the child $w$ uses its forest law conditioned
to avoid $h$. Thus its marginal in the full tree satisfies
\[
 \pi'_{wi}:=P_v\one_{\{\sigma(w)=i\}}
     =x_{wi}\sum_{h\ne i}\frac{\pi_{vh}}{1-x_{wh}},
 \qquad x_{wi}\le \frac{\pi'_{wi}}{1-\pi_{vi}} .
\]
A term with $x_{wh}=1$ is omitted because then $\pi_{vh}=0$.
The sum in the formula is at least $1-\pi_{vi}$. When $w$ is
also regular we know $|\pi'_{wi}-\pi_{wi}|\le d^{-3}$ from the
first test at $v$. Thus all $x_{wi}=O_\varepsilon(1/\log d)$ and the sum is
also at most $1+O_\varepsilon(1/\log d)$. We obtain
$x_{wi}=(1+O_\varepsilon(1/\log d))\pi'_{wi}$.

In the independent child
experiment let $N$ count the available root colours. The actual
child law is biased by $N/Z_v$, so
$P_v(1/p_v)=\PP(N>0)/Z_v\le1/Z_v$.
By the second condition above at least $c n$ regular vertices
have $P_v\one_{\{p_v\le C_1\log d\}}\ge c_1/4$, so on this set $Y$
we have $1/Z_v\ge c_1/(4C_1\log d)$ and $Z_v\le C' \log d$.

We record why the neighbours of exceptional sites cause no
problem. By \eqref{eq:expander} all but $O(n/(d(\log d)^2))$ sites
have at most $d/(\log d)^3$ irregular neighbours. At a regular centre
satisfying this last bound, discard the labels with $x_{wi}>1/2$
at any irregular child, losing at most $d/(\log d)^3$ labels.
For the rest, the sum of negative log avoidance factors is at most
$d+O_\varepsilon(d/\log d)$, since regular children have maximum $O_\varepsilon(1/\log d)$
and each irregular child contributes at most two. Jensen
gives $Z_v\ge c_\varepsilon' \log d$.
Call the resulting set of regular centres $V_0$.

\stage{2}{Spread each colour.}
For a colour $i$ put $m_i=d n^{-1}\sum_v z_{vi}$ and
$R_{vi}=\sum_{w\sim v}z_{wi}$. Except for colours with
\[
          m_i<\tfrac{1}{3}\log d \quad\text{or}\quad
          \frac dn\sum_{w\ {\rm irregular}}\pi_{wi}>(\log d)^{-2},
\]
we have $\tfrac{1}{3}\log d\le m_i\le 2\log d$. The fraction of excluded colours
is $O_\varepsilon(1/\log d)$, as follows. The average over colours of the second expression is
$O((\log d)^{-13})$, so the second exclusion removes only an $O((\log d)^{-11})$
fraction. Among the rest, $m_i<\tfrac{1}{3}\log d$ implies $t_i<\tfrac{1}{2}\log d$.
Since $t_i$ has mean $d/q$ and maximum at most $d/q+C$, these
indices form an $O_\varepsilon(1/\log d)$ fraction.

Fix a nonexcluded colour. By \eqref{eq:expander},
$n^{-1}\sum_v(R_{vi}-m_i)^2=O_\varepsilon(1)$.
The total child mass in this colour from irregular neighbours
is small. Indeed, by the first condition and the child marginal
bound,
\[
 \sum_{v\ {\rm regular}}\sum_{w\sim v,\ w\ {\rm irregular}}
         x_{wi}^{(v)}
 \le 2\left(d\sum_{w\ {\rm irregular}}\pi_{wi}+n d^{-3}\right)
 \le 3n/(\log d)^2.
\] Thus on at least
$c n/2$ sites of $Y\cap V_0$ we have
$|R_{vi}-m_i|\le C''$ and that irregular child mass is below
$1/2$. For the regular children,
\[
 \sum_{w\sim v,\ w\ {\rm regular}}-\log(1-x_{wi})
 \le (1+O_\varepsilon(1/\log d))(R_{vi}+d^{-3})\le m_i+O_\varepsilon(1)
\]
there. The irregular factors cost at
most one. It follows that on these sites
$z_{vi}\ge c' e^{-m_i}/\log d\ge c'' \frac{\log d}{d}$, since $m_i\le d/q+C+1$.
By \eqref{eq:expander} applied to their indicator, all but
$O_\varepsilon(n/d)$ vertices have at least $c d/4$ neighbours among them.
At such a vertex of $V_0$ each of those neighbours has
$\pi_{wi}\ge c''\frac{\log d}{d}$, hence $\pi'_{wi}\ge c''\frac{\log d}{d}-d^{-3}$.
The comparison of child probabilities above gives
$\sum_{w\sim v}x_{wi}\ge c'''\log d$. Thus
$W_i\le d^{-c'''}$ and $\pi_{vi}\le C_\varepsilon d^{-c'''}/\log d$.
The lower bound and the last upper bound are compatible. The
exponent $c'''$ can be much smaller than one. What matters is
that this last bound is $o_d(1/\log d)$.

Summing over colours gives
\begin{equation}\label{eq:smallsecond}
                 \frac1n\sum_v\sum_i z_{vi}^2=o_d(1/\log d).
\end{equation}
Indeed, each colour has mass at most $2\frac{n\log d}{d}$, so the excluded
colours have total mass $O_\varepsilon(n/\log d)$ and
all $z_{vi}\le C_\varepsilon/\log d$. The regular vertices outside $V_0$
cost $o(n/\log d)$. For the other colours the $O_\varepsilon(n/d)$ exceptions
per colour cost $O_\varepsilon(qn/(d (\log d)^2))$, and on the remainder use
the bound $C_\varepsilon d^{-c'''}/\log d$ times the total mass.

\stage{3}{Return to the list length.}
Apply \eqref{eq:expander} to $\sum_i z_{vi}^2$ and to the
irregular-set indicator. Except at $O_\varepsilon((\log d)^6 n/d)$ centres,
the neighbour sum of squares is $o_d(d/\log d)$ by \eqref{eq:smallsecond}
and there are at
most $d/(\log d)^3$ irregular neighbours. For the first assertion one may take deviation $d/(\log d)^2$
in \eqref{eq:expander} and use $\sum_i z_{vi}^2\le1$.
At the remaining regular centres, the squared probabilities of
the regular children also sum to $o_d(d/\log d)$, since the sum
of discrepancies at a centre is at most $d^{-3}$ and
$x_{wi}=(1+O_\varepsilon(1/\log d))\pi'_{wi}$ for regular children.
Remove at most $d/(\log d)^3$ labels as before. The sum of negative
logarithms on the remaining labels is at most
\[
          d+2\sum_{w\ {\rm regular}}\sum_i x_{wi}^2+2d/(\log d)^3
                       =d+o_d(d/\log d).
\]
Here the sum is over regular neighbours of the centre.
Dividing by $q-O(d/(\log d)^3)$ gives $d/q+o_d(1)$, so
$Z_v\ge(1-o_d(1))q e^{-d/q}$ by Jensen. The total number of omitted
centres is $O_\varepsilon(n/(\log d)^{14})$.

For all these typical centres, under independent children,
$N$ has mean $Z_v\ge(1-o_d(1))q e^{-d/q}\ge\tfrac12\log d$
by \eqref{eq:windowchoices} for large $d$. Hence
$\PP(N<0.30\log d)\le d^{-c}$ by \eqref{eq:na}.
Biasing by $N/Z_v$ can only lower this probability.
Use Lemma~\ref{lem:bridge} for the short-list indicator and
then let $R$ increase. This proves \eqref{eq:typical}.
\end{proof}

\section{The list at the distinguished vertex}\label{sec:sweep}
We return to the full range of palettes. Set
\[
 (m,r)=
 \begin{cases}
   (0.30\log d,5) & \text{in \eqref{eq:window}},\\
   (\kappa\log d,1)&\text{for larger palettes}.
 \end{cases}
\]
By \eqref{eq:typical} and \eqref{eq:midtyp}, with probability
$1-o_n(1)$ under $\tau_*$ at most $n/(\log d)^{10}$ vertices
have $p_v<m$. We want to use this information at $x$, which
could be the most exceptional vertex of all.

We resample $r$ layers of neighbours, from the outside in.
For larger palettes a single layer suffices. Near the transition
the one-layer estimate applied to lists of length $0.30\log d$
would guarantee only about $\tfrac12 e^{-1/0.30}\log d$ choices.
Even using the quadratic term in the Taylor expansion of the
logarithm gives only $\tfrac12 e^{-1/(2\cdot0.30)}\log d$.
The gain comes from allowing the lists of the neighbours to
change. We track the sum of squared colour probabilities at
each successive level. The key estimate is \eqref{eq:four}.

\subsection*{The calculation on a tree}

Consider a rooted tree of depth $r$ in a ball in $G$, with the
colour of the parent of the root fixed if present. The root
may itself be $x$, in which case we only measure $p_x$.
All other vertices to be updated lie outside $\{x\}$. Along a
branch every internal vertex has all its children present,
apart from at most a bounded number of omitted neighbours whose
colours are held fixed. From level $r$ down to level one,
independently redraw the colour at each site $y$ from
$\widehat A_y$ provided $p_y\ge b$, where
\[
 b=\begin{cases}
      0.01\log d & (r=5),\\
      m-1 & (r=1).
    \end{cases}
\]
Otherwise leave its colour unchanged. Never update the root.
Branches use independent randomness. The starting colouring is
arbitrary and fixed for this calculation.

A leaf passes if its starting list has size at least $m-1$.
A vertex above the leaves passes if at most $d/(\log d)^3$
of its children fail. Thus at a passing vertex we can treat
all but $d/(\log d)^3+O(1)$ neighbours as passing children.

\begin{lemma}\label{lem:sweep}
If the root passes, the probability that its final list has size
less than $m$ is at most $d^{-c}$ for an absolute $c>0$.
\end{lemma}
\begin{proof}
First take $r=1$. Condition on the colours of all failing children
and omit their labels and the bounded number of fixed restrictions.
At least $q'\ge q-d/(\log d)^3-O(1)$ labels remain. For each
passing child the sum over these labels of the negative logarithms
of their avoidance probabilities is at most $(m-1)/(m-2)$.
Jensen's inequality gives a mean list size of at least
\[
  q'\exp\left(-\frac{d}{q'}\frac{m-1}{m-2}\right)
       \ge \tfrac12 q e^{-d/q}\ge 4m .
\]
Indeed the change in the exponent is at most $1/\kappa+o_d(1)$.
Apply \eqref{eq:na}.

Now take $r=5$. For large $d$ we have $m-1\ge0.299\log d$.
A passing leaf has an output law of maximum atom at most
$1/(0.299\log d)$ and sum of squares at most $v_0/\log d$ with
$v_0=1/0.299$. Suppose the passing children have maximum atom
$O(1/\log d)$ and sum of squares at most $(v+o_d(1))/\log d$.
Before updating their parent, these child colours are independent
because it has kept its original colour throughout. Condition on
the draws at failing children and exclude the labels they use,
together with the parent colour above the current vertex and
all fixed restrictions. There remain $q'\ge q-d/(\log d)^3-O(1)$ labels.
If $x_{wi}$ is the probability of label $i$ at a passing child
$w$, put
\[
 t_i=-\sum_w\log(1-x_{wi}),\qquad W_i=e^{-t_i},\qquad Z=\sum_i W_i
\]
on the remaining labels. The number $N$ of available labels
has mean $Z$. Expanding the logarithm gives
\[
 \sum_i t_i\le d+\frac{(v+o_d(1))d}{2\log d},\qquad
 Z\ge Z_*:=q'e^{-R},\quad
 R=\frac{d+(v+o_d(1))d/(2\log d)}{q'} .
\]
Choose the error in $R$ to be a uniform upper bound. Thus
$Z_*\ge (\frac12 e^{-v/2}-o_d(1))\log d$ by
\eqref{eq:windowchoices}, since $d/q\sim\log d$ and the
omitted labels change the exponent by $o_d(1)$.

A crude bound $W_i^2\le W_i$ would give $1/Z_*$ for the
next sum of squared probabilities. It would lose too much.
We gain a factor of four by observing that a label with $W_i$
near one contributes almost its entire mass to the slack in
Jensen's inequality. The same tangent that gives
$Z\ge Z_*$ yields
\begin{equation}\label{eq:four}
    \sum_i W_i^2\le Z-Z_*+o_d(1)Z,\qquad
    \sum_i (W_i/Z)^2\le \frac{1+o_d(1)}{4Z_*}.
\end{equation}
Indeed the tangent at $R$ is $e^{-R}(1+R-t_i)$ and its sum
is at least $Z_*$. For $t_i\le R/2$ its positive part is
$o_d(1) W_i$, so $W_i^2$ is at most the tangent deficit plus
$o_d(1)W_i$. For $t_i>R/2$ use $W_i^2\le e^{-R/2}W_i$ and
nonnegativity of the deficit. Finally $(Z-Z_*)/Z^2\le1/(4Z_*)$.
A concentrated law requires some large avoidance probabilities.
Those same probabilities increase the normalising sum.

By \eqref{eq:na} the probability that $N<(1-(\log d)^{-1/4})Z$ is
at most $\exp(-c\sqrt{\log d})$, by taking $s=(\log d)^{-1/4}$ and using
$1-e^{-s}\ge s-s^2/2$. In the recursion below $Z_*/\log d>0.09$
for large $d$, so the update takes place on the complementary
event. The subprobability vector of its output on that event
is bounded coordinatewise by $W_i/((1-(\log d)^{-1/4})Z)$.
The exceptional part has total mass $o_d((\log d)^{-2})$, even if
the update is skipped. Hence the output has maximum $O(1/\log d)$
and sum of squares at most
$(\frac12 e^{v/2}+o_d(1))/\log d$. These bounds persist on averaging
over the failing children, by convexity.

To check the constants we need only upper bounds on the
coefficients $v_j$ and lower bounds on the corresponding mean
coefficients. The entries below can be checked from left to
right using $v_0=1/0.299$, $v_{j+1}=\tfrac12 e^{v_j/2}$,
rounding the upper bounds upwards at each step.
\[
\begin{array}{c|ccccc}
 j&0&1&2&3&4\\ \hline
 v_j\text{ at most}&3.345&2.663&1.894&1.290&0.954\\
 \tfrac12 e^{-v_j/2}\text{ at least}
       &0.093&0.132&0.193&0.262&0.310
\end{array}
\]
Starting with the leaf law, there are four applications of the
recursion before the last calculation at the root. At the root
we leave the colour fixed and find $Z\ge(0.310-o_d(1))\log d$. The lower
tail bound \eqref{eq:na} proves the lemma.
\end{proof}

\subsection*{Charging a sweep}
Each level of updates on an independent set preserves
$\pi_\gamma$. Indeed after conditioning on the other sites the
decision to update is fixed, and the resampled coordinates have
a product law. If $\tau,\tau'$ are the initial and final
environments of the sweep, initially distributed according to
$\pi_\gamma$, and $Y$ contains all sites used, then
\begin{equation}\label{eq:sweepdir}
 \E(F(\tau')-F(\tau))^2\le C_\kappa\cD_{\gamma,Y}(F).
\end{equation}
Here $\cD_{\gamma,Y}$ is the form restricted to sites in $Y$.
Telescope over the $r$ levels, apply Cauchy--Schwarz, and use
twice the conditional variance at each level. The product
variance bound applies since on an updated site $p_ys_y\ge
1/(100\kappa+1)$. For $r=1$ we even have $p_ys_y\ge1/2$,
so here and in all subsequent uses of \eqref{eq:sweepdir} we
can take $C_\kappa$ absolute in that case. This proof works for simultaneous sweeps on
disjoint trees with no edges between their updated vertices.
It uses no gap estimate for a colouring tree with boundary.

Define sets from the observed environment by
\begin{align*}
 T_0&=\{v:p_v<m\},\\
 T_j&=\{v:|N(v)\cap T_{j-1}|>d/(\log d)^3\}\qquad (1\le j\le r).
\end{align*}
Call $T_0\setminus T_r$ the terminal vertices. If a root lies
outside $T_r$ in the \emph{final} environment of a sweep, it
passed in the starting environment. To see this, restrict the
neighbour tests to the downward children. At level $r$ a leaf
outside final $T_0$ has starting list length at least $m-1$,
since only its parent can have changed among its neighbours.
Induct upwards.
Consequently, from a start that fails, terminal status at the
end is impossible. From a start that passes, Lemma~\ref{lem:sweep}
bounds its probability by $d^{-c}$. This gives a uniform bound
from every start.

For the sweep at $x$ we may discard the at most two branches
meeting a cycle of its ball. More precisely, keep the branches
off the root which are trees attached by a single edge and
disjoint from all other branches to depth $r$, in the induced
ball. A unicyclic ball loses at most two such directions.
Reserve the discarded colours as fixed restrictions. The
previous argument implies, by stationarity and
$F(\tau')^2\le 2F(\tau)^2+2(F(\tau')-F(\tau))^2$,
\begin{equation}\label{eq:rootterm}
 \E_{\pi_\gamma}F^2\one_{\{x\ {\rm terminal}\}}
 \le 2d^{-c} \E_{\pi_\gamma}F^2+C_\kappa\cD_\gamma(F).
\end{equation}

\subsection*{Why test many neighbours together?}
The failure probability $d^{-c}$ tends to zero, which was
enough at $x$. It need not absorb even the factor $d$ from
testing all its neighbours, let alone a change in the distance
weights. We amplify the estimate before moving it across the
graph. A vertex that needs help has many short neighbours. If
many of those are terminal, test them at the same time.

Let $P_0$ denote the set of sites with at least $d/(2(\log d)^3)$
terminal neighbours. For any fixed site $z$, sweep down from
the neighbours of $z$ as roots, keeping $z$ and the roots
fixed. Discard branches meeting a cycle and any branch
containing $x$ (unless $x=z$). This loses at most three roots
and the other sweeps use disjoint branches. Conditional on the
starting state, the probability that $z\in P_0$ at the end is
smaller than any fixed inverse power of $d$. Indeed, even
after the omissions this event requires at least
$\lceil d/(3(\log d)^3)\rceil$ successful tests, where success
means a terminal root. Taking $h=\lceil d/(3(\log d)^3)\rceil$,
we obtain the bound
\begin{equation}\label{eq:manyterm}
  \binom dh d^{-ch}\le
  \big(3e(\log d)^3d^{-c}\big)^h\le d^{-110}
\end{equation}
for large $d$. We chose the power $110$ to cover the later
factor $d^{100}$. To justify the product bound, a
final terminal root must have passed initially and have short
final list. These necessary events use independent randomness
on the retained branches, even if full terminal status uses
information outside a branch. The sites used
are contained in $B_6(z)$.

We also need this test simultaneously for all $z$ at a given
distance $j\le8$ from $x$. Here are details for a possible
cycle. In the induced ball $B_{15}(x)$ choose a breadth-first
spanning tree rooted at $x$. There is at most one extra edge.
At all level-$j$ centres use their descendant subtrees, with
their children as sweep roots. Discard any child subtree
containing an endpoint of the extra edge. At most two such
subtrees are discarded. For each centre only its parent, the
possible extra edge and these discarded children are lost.
All remaining sweeps use independent branches with no interacting
updates, and leaves have only their parents updated. The bound
\eqref{eq:manyterm} still holds for large $d$.
Union bound over the centres for the final event, and use
\eqref{eq:sweepdir} only once per level. As in \eqref{eq:rootterm}
this gives
\begin{equation}\label{eq:near}
 \E_{\pi_\gamma} F^2\one_{\{P_0\cap B_8(x)\ne\varnothing\}}
 \le o_d(1)\E_{\pi_\gamma}F^2+C_\kappa\cD_\gamma(F).
\end{equation}

\subsection*{Moving the estimate to a distant site}
Let $T_+=\bigcup_{j=1}^r T_j$. If $|T_0|\le n/(\log d)^{10}$
then $|T_+|\le n/(\log d)^{10}$ for large $d$. Indeed for any
$T$ this small, \eqref{eq:expander} bounds the number of vertices
with more than $d/(\log d)^3$ neighbours in $T$ by
$O((\log d)^6/d)|T|=o_d(1)|T|$. Iterate this $r$ times.
Every vertex of $T_+\setminus P_0$ has at least $d/(2(\log d)^3)$
neighbours in $T_+$. For membership in
$T_j$, $j\ge2$, this follows directly. For $T_1$ use that
every nonterminal vertex of $T_0$ belongs to $T_r$.

It remains to treat the event
\[
 \mathcal J=\{|T_0|\le n/(\log d)^{10},\ x\in T_0\cap T_r,\
                                      P_0\cap B_8(x)=\varnothing\}.
\]
Give an edge length one in a direction entering $T_+$ and
$\ell=2\log_2 d$ otherwise. Let $D(y)$ be the shortest directed
distance from $x$ and
$u_y=2^{-D(y)}$, $m_y=u_y/\sum_w u_w$, with weight zero at
unreachable sites. On $\mathcal J$,
\begin{equation}\label{eq:weights}
           \sum_{z\in P_0}m_z\ge1/2,\qquad
                 \max_z m_z\le d^{-7} .
\end{equation}

Indeed $x\in T_+$. Charge each reachable vertex outside $T_+$
to its predecessor on a shortest path. Its weight is $d^{-2}$
times that of its predecessor, so the total weight outside $T_+$
is at most $1/d$. Adjacent weights in $T_+$ differ by at most
a factor of two. Thus, writing $U_t=\{v\in T_+:m_v\ge t\}$, we have
\[
 \sum_{v\in T_+}m_v|N(v)\cap T_+|
      \le 3\int_0^\infty e_G(U_t)\,\dd t
      \le O\big(d/(\log d)^{10}\big).
\]
The first inequality sums $m_v+m_w\le3\min(m_v,m_w)$ over
edges and the second follows from \eqref{eq:tiny} and
$\int_0^\infty |U_t|\,\dd t\le1$.
Dividing by $d/(2(\log d)^3)$ bounds the weight of
$T_+\setminus P_0$ by $O((\log d)^{-7})$.
For the second assertion, each reached vertex of $T_+$ before
level eight has at least $d/(3(\log d)^3)$ children in $T_+$
in the breadth-first tree. Each such descendant at level eight
has $u_y\ge2^{-8}$. Thus
$\sum_y u_y\ge (d/(6(\log d)^3))^8\ge d^7$ for large $d$.

The experiment testing $z\in P_0$ changes colours only in $B_6(z)$.
The short-list test adds one level, and the at most five successive tests
defining $T_+$ add five more. Thus membership in $T_+$ can change
only in $B_{12}(z)$. On any shortest path, replace the stretch
from its first to its last visit to this ball by a walk through
$z$ of at most $24$ edges. Including the edge entering the ball
costs at most $25\ell$. The same comparison in reverse proves
that every finite distance changes by at most $25\ell$, so each
$u_y$ changes by at most a factor $d^{50}$. After normalising,
$m_z(\tau')\le d^{100}m_z(\tau)$.
Now use stationarity of this sweep, with final multiplier
$m_z\one_{\{z\in P_0\}}\one_{\mathcal J}$. On the squared
difference term use the cap from \eqref{eq:weights} and
\eqref{eq:sweepdir}. On the starting square use the weight
ratio and \eqref{eq:manyterm}. Sum over $z$ to obtain
\[
 \tfrac12\E_{\pi_\gamma} F^2\one_{\mathcal J}
  \le 2d^{-10}\E_{\pi_\gamma}F^2+
                  \frac{C_\kappa}{d}\cD_\gamma(F).
\]
Here each site occurs in at most $2d^6$ balls, which explains
why we sought a bound of $d^{-7}$ on the largest weight.
In particular the weight ratio never multiplies the Dirichlet form.

Finally take $F=F_\gamma$ and sum in the brackets. If $p_x<m$,
then either $|T_0|$ exceeds its bound, or $x$ is terminal, or
$P_0$ meets $B_8(x)$, or $\mathcal J$ occurs. Using
\eqref{eq:typical} or \eqref{eq:midtyp} for the first event,
\eqref{eq:rootterm} and \eqref{eq:near} for the next two, and
the preceding estimate for the last gives
\[
       \PP_*(p_x<m)\le C_\kappa[\cD_\gamma(F)]+o_d(1).
\]
On the complementary event $a_xs_x\ge1/(4\kappa)$ for $r=5$
and $a_xs_x=1$ for $r=1$. Recall that $S=\E_*a_xs_x$ and
$[\cD_\gamma(F)]\le C(S+H)$ by \eqref{eq:env} and
Lemma~\ref{lem:rates}. This proves \eqref{eq:coercion} and
\eqref{eq:mids}, with an absolute constant in the latter.

\division{Part III}{The interaction between adjacent moves}
\section{The independent set inside a colouring}\label{sec:lift}
It remains to prove \eqref{eq:sharpsign} and \eqref{eq:coarse}.
Following Yang~\cite{yang}, we consider one target colour $c$
at a time. Call it blue. The blue vertices form an independent
set. To exploit this observation we would like to reveal the
other colours while keeping the locations of the blue vertices
uncertain. We do so by letting some blue vertices record an
alternative colour and then forgetting which vertices did this.

\subsection*{The background experiment}
The hard-core model on a graph assigns probability proportional
to $\prod_{v\in I}\lambda_v$ to each independent vertex set $I$.
The parameter $\lambda_v$ is called the activity of $v$, since
it gives the odds of occupying $v$ when all its neighbours are
vacant. We allow $\lambda_v$ to depend on the list length,
subject to
\[
 s_v\le\lambda_v\le M_1s_v,\qquad (a_v-1)\lambda_v\le1,
              \qquad\lambda_v\le\lambda ,
\]
where $M_1\ge1$ and $\lambda$ are constants for the experiment.
Keep $s_v$ as the jump rate in $\mathcal L$. Given $\sigma$
uniform, choose a colour $c$ to analyse. At each site of colour
$c$, independently choose each other available label with
probability $\lambda_v(\sigma)$ per label, and leave $c$ pinned
with probability $\rho_v=1-(a_v-1)\lambda_v(\sigma)$.
Write $\eta$ for the resulting background and $I$ for the set
of replacements. The original $c$-class is independent, so the
background is proper. Write $W$ for the vertices outside the pins
and their neighbours.

Given $\eta$, $I$ is a hard-core independent set on $G[W]$ with
activities $\lambda_v=\lambda_v(\eta)$. Indeed every independent
set in $W$ gives a unique preimage $\sigma$ by placing $c$ on
$I$, and its joint probability with the recorded choices is
\[
 \frac1{|\Omega|}\prod_{v:\eta(v)=c}\rho_v(\eta)
                         \prod_{v\in I}\lambda_v .
\]
No neighbour of any site in either product changed colour.
The same is true at any vacant $v\in W$ with no neighbour in
$I$. These sites are exactly those with a nontrivial legal move
to $c$ in $\sigma$. Prohibiting neighbours of pins in $W$ takes
care of the occurrences of $c$ that were never replaced.

For instance, if $a_v=3$ a blue site with alternatives red and
green records red or green with probability $\lambda_v$ each.
It stays blue with probability $1-2\lambda_v$. At a pinned site
there is no ambiguity when we reconstruct the original colouring.

For any such hard-core model write $\nu$ for the probability
proportional to $\prod_{v\in I}\lambda_v$ and $\cA$ for the
available vertices (vacant with no occupied neighbour in $W$).
Here a birth means adding one available vertex to $I$, and a death
means deleting an occupied vertex. A \emph{field} is a family of
real functions $G_v(I)$, extended by zero when $v\notin\cA$.
Write $G_{vw}=G_v(I\cup\{w\})-G_v(I)$ for distinct nonadjacent
$v,w\in\cA$, and zero otherwise. Define
\begin{align*}
 \mathsf E&=\E_\nu\sum_v\lambda_v G_v^2,&
 \mathsf H&=\E_\nu\sum_{v,w}\lambda_v\lambda_w G_{vw}^2,\\
 \mathsf J&=\E_\nu\sum_v\sum_{u\sim v}\lambda_v\lambda_u G_v G_u .
\end{align*}
On our backgrounds take
\[
          G_v=\frac{s_v(\eta)}{\lambda_v}g_{v,c}(\sigma)
                         \quad(v\in\cA).
\]
This field need not be an exact birth gradient. The ratio is
fixed on the background, and
$1\le\lambda_v/s_v(\eta)\le M_1$.
With $\E_c$ denoting the background average,
\begin{equation}\label{eq:transfer}
 \sum_c\E_c\mathsf J=J,\qquad
 \sum_c\E_c\mathsf E\le 2\cE,\qquad
 \sum_c\E_c\mathsf H\le 4M_1 H .
\end{equation}
On availability the list at $v$ is the same in $\eta$ and
$\sigma$. Thus $\lambda_vG_v=s_v(\sigma)g_{v,c}(\sigma)$,
also off availability if both sides are set to zero.
The first equality follows by multiplying on each edge and averaging.
The second uses $s_v^2/\lambda_v\le s_v$. Each mixed difference
is the original square difference times $s_v/\lambda_v$,
since the birth at $w$ leaves the list at $v$ unchanged.
The coefficient of the mixed square is
$s_v^2\lambda_w/\lambda_v\le M_1 s_vs_w$. Each ordered square
used has both new colours equal to $c$, so is used for just one
choice of $c$. This proves the last inequality in \eqref{eq:transfer}.

\subsection*{Two choices of the background law}
For larger palettes simply take $\lambda_v=s_v$, so $M_1=1$.
The following bound will give \eqref{eq:coarse} immediately
by \eqref{eq:transfer}.

\begin{proposition}[Uniform bound on the signed sum]\label{prop:hc}
Fix $\kappa\ge1$, set $\lambda=1/(\kappa \log d)$, and let $d$ be
sufficiently large. With high probability, simultaneously on every
induced subgraph $G[W]$, for every choice $0<\lambda_v\le\lambda$
and every field,
\begin{equation}\label{eq:ordinaryHC}
             \mathsf J\ge-C\sqrt{\lambda \log d}(\mathsf E+\mathsf H).
\end{equation}
The constant is absolute.
\end{proposition}

Near the transition this uniform bound is too costly. It allows
$W$ to be quite small. We can do better by arranging for few pins
and keeping many vertices with appreciable activity.
Fix $\epsilon_0$ from Lemma~\ref{lem:balance}, decreasing it
below $1/2$ if necessary. Define
\[
  \lambda_v(\sigma)=\frac{1}{\max\{\epsilon_0\log d,a_v(\sigma)-1\}},
  \qquad \lambda=\frac{1}{\epsilon_0\log d} .
\]
Then $s_v\le\lambda_v\le M_1s_v$ with
$M_1=\max(2,\kappa/\epsilon_0)$ for large $d$, and
$(a_v-1)\lambda_v\le1$. In particular \eqref{eq:transfer}
continues to hold. The change makes a decisive difference to
pinning. A site with $a_v-1\ge \epsilon_0\log d$ now certainly records an
alternative. Under the choice $\lambda_v=s_v$ it could have
remained pinned even on a long list.

Call a background \emph{sufficient} if
\begin{equation}\label{eq:bulk}
     |\{v\in W:\lambda_v\ge c_2/\log d\}|\ge c_2 n
\end{equation}
for a small fixed $c_2>0$. Lemma~\ref{lem:balance} gives
\begin{equation}\label{eq:wrong}
      \sum_c\E_c\left[\mathsf E\one_{\{\text{insufficient}\}}\right]
                         =o_n(1)
\end{equation}
when $\cE=1$ and \eqref{eq:bounded} holds.
Indeed under $\tau_*$ the move has target $c$ and the distribution
of the original colouring and that move is weighted by
$s_v g_{v,c}^2/2$. Given this pair, the background experiment
is unchanged. The new energy weights are at most twice these.
On \eqref{eq:pin} at most $n/(d(\log d)^4)$ sites can be pinned, since
pins have $a_v<\epsilon_0\log d+1$. Thus $|V\setminus W|\le 2n/(\log d)^4$.
At any site replacing any number of neighbours of the same
colour increases the list size by at most one. Hence the
$c_1 n$ sites of \eqref{eq:many} have $a_v(\eta)\le C_1\log d+1$,
proving \eqref{eq:bulk} for all outcomes there.

We will prove that on sufficient backgrounds
\begin{equation}\label{eq:signed}
               \mathsf J\ge -o_d(1)(\mathsf E+\mathsf H)
\end{equation}
uniformly for all fields. On other backgrounds the bound
$\mathsf J\ge-d\lambda\mathsf E$ suffices by \eqref{eq:wrong}.

Both bounds follow from a common reduction to a weighted adjacency
matrix. We prove the reduction in Sections~\ref{sec:branch}
and~\ref{sec:passage}, then prove \eqref{eq:ordinaryHC} in
Section~\ref{sec:spatial} and \eqref{eq:signed} in Section~\ref{sec:two}.

Consider an edge $vu$ in a tree. With both ends vacant the two
branches are independent. If $G_v$ looked only at the side of
$v$, and $G_u$ only at the side of $u$, their product would
factor. Section~\ref{sec:branch} bounds the cost of replacing each field
by such a branch average using $\mathsf H$. We then put
these averages on the same ball at each vertex, so we have one
vector on the graph. The resulting quadratic form has weights
given by conditional occupation probabilities. The tree recursion
makes those weights small where their neighbours are numerous.
That is the gain over \eqref{eq:raw}.

\section{Vacant neighbours and branch averages}\label{sec:branch}
In the hard-core estimates all balls and distances are
taken in the ambient regular graph. When conditioning in a hard-core
model, intersect the domains with its vertex set $W$. Write
$P_D$ for conditional expectation under $\nu$ given the spins
outside $D$. Set $\xi_v=\one_{\{v\in I\}}$ for the occupation indicator,
with zero spins off $W$. For each $v\in W$, let $\pi_v$ be $\nu$
conditioned on $v\in\cA$. This is the hard-core law off $N[v]$,
where $N[v]=N(v)\cup\{v\}$, with $N[v]$ vacant.
For a function $F$ under $\pi_v$, let $\cD_{v,Y}(F)$ denote the
form with birth rates $\lambda_w$ and death rates one on the
sites of $Y$. Explicitly it is
\[
    \E_{\pi_v}\sum_{w\in (Y\cap\cA)\setminus N[v]}
                 \lambda_w(F(I\cup\{w\})-F(I))^2 .
\]
Each birth accounts for both directions by reversibility.
Summing the squared birth increments under $\pi_v$ gives
\begin{equation}\label{eq:trace}
 \sum_v\lambda_v\nu(v\in\cA)\cD_{v,V}(G_v)=\mathsf H .
\end{equation}
This identity is the reason for keeping the square energy.

To understand the next estimate, imagine a vertex with many
unblocked children. Its availability requires \emph{every} child
to be vacant. The product law makes this corner rare, but a
function may concentrate there. The following bound measures the
price of that concentration.
\begin{lemma}[The vacant corner]\label{lem:corner}
Let $\xi_i$ be independent variables in $\{0,1\}$ with odds $\lambda_i\le1$, so that
$\PP(\xi_i=1)=t_i=\lambda_i/(1+\lambda_i)$. Put
$A=\sum_i\lambda_i$, $w=\PP(\xi=0)$, and let
$\cD(F)=\sum_i(1+\lambda_i)\E\Var_i(F)$ where $\Var_i$ varies
the $i$th bit alone. Then
\[
              (1+A)wF(0)^2\le C(\E F^2+\cD(F)).
\]
\end{lemma}
\begin{proof}
Omit any deterministic zero bits. Expand in products $\psi_S$ of
the centred, variance-one bits. The form dominates
$\sum_{S\ne\varnothing}|S|\widehat F(S)^2$, where
$\widehat F(S)=\E[F\psi_S]$. Since $\psi_S(0)^2=\prod_{i\in S}\lambda_i$,
Cauchy--Schwarz gives
\[
 w|F(0)-\E F|^2
 \le \cD(F)\sum_{S\ne\varnothing}\frac{w\psi_S(0)^2}{|S|}
 =\cD(F)\E\left[\frac{\one_{\{Z>0\}}}{Z\vee1}\right],
 \qquad Z=\sum_i\xi_i .
\]
The expectation is at most
$2\E(1+Z)^{-1}=2\int_0^1\prod_i(1-t_i(1-x))\,dx
\le C/(1+A)$ since $\sum_i t_i\ge A/2$. Finally
$w\le e^{-A/2}$. Bound the square of the constant term by
$\E F^2$ to conclude.
\end{proof}

Put $K_u=\sum_{v\sim u,\,v\in\cA}\lambda_v$. In sums over
available edges $K_u>0$. In particular for \emph{any} subset
of ordered edges, summing first over $v$ gives
\begin{equation}\label{eq:dual}
 \sum_{v,u}\lambda_v\lambda_u\E_\nu
  \left[\one_{\{v,u\in\cA\}}\frac{G_u^2}{K_u}\right]\le\mathsf E,
\end{equation}
with a zero summand off joint availability. This explains the
weight in the corner estimate.

\begin{lemma}[Sparse edges and forests]\label{lem:forest}
Suppose $0<\lambda_v\le\lambda\le1$, each neighbourhood spans
at most one edge and two vertices have at most two common neighbours.
If a set of unordered edges admits an orientation of outdegree at
most $b$, its contribution in both orders to $\mathsf J$ has
absolute value at most
\[
                  C\sqrt{b\lambda}\,(\mathsf E+\mathsf H).
\]
In particular the birth-and-death chain on any forest, with
arbitrary feasible exterior pins, has gap at least $1/2$ for
sufficiently small absolute $\lambda$.
\end{lemma}
\begin{proof}
For an oriented edge $v\to u$, work under $\pi_v$. From the
neighbours of $u$ in $W$ remove $N[v]$ and both endpoints
of any internal edge in the neighbourhood. At most five sites
are lost, by the common-neighbour and triangle assumptions.
Call the remaining independent set $Y$. Conditional on the other
spins the unblocked sites in $Y$ have product law. On availability
of $u$ they are all vacant, and $K_u$ is at most their total
activity plus $5\lambda$. Thus Lemma~\ref{lem:corner} gives
\[
 \E_{\pi_v}\big[\one_{\{u\in\cA\}}K_u G_v^2\big]
 \le C\big(\E_{\pi_v}G_v^2+\cD_{v,Y}(G_v)\big).
\]
Multiply by $\lambda_v\lambda_u\nu(v\in\cA)$, sum the oriented
edges, and use \eqref{eq:trace}. The bound is
$Cb\lambda(\mathsf E+\mathsf H)$. Pair with \eqref{eq:dual}
by Cauchy--Schwarz and double to include the other order.

For this paragraph take $G_v=F(I\cup\{v\})-F(I)$ on availability.
The hard-core generator $\mathcal B$, with births at rate $\lambda_v$
and deaths at rate one, satisfies
\[
 \|\mathcal B F\|_\nu^2
  =\sum_v\lambda_v(1+\lambda_v)\E_\nu G_v^2
        +\mathsf H+\mathsf J,\qquad
 -\langle F,\mathcal B F\rangle_\nu=\mathsf E.
\]
The diagonal follows by reversing one birth. For two distinct
nonadjacent sites condition off the pair. If both are unblocked,
the four cross products for one order, after factoring out the
probability of the vacant corner and $\lambda_v\lambda_w$,
sum to $G_{vw}^2$ there by taking two differences. A blocked
site contributes zero. For adjacent sites only the doubly vacant
corner contributes. This proves the identities. Orient a forest
towards its roots, so $b=1$. The first part now gives
$\|\mathcal B F\|^2\ge\mathsf E/2$ for small $\lambda$.
The empty set connects all states by single-site moves, so testing
on eigenfunctions gives the gap. Exterior pins merely remove
vertices or force them vacant.
\end{proof}

\subsection*{Averaging on opposite sides of an edge}
For $N[v]\subseteq D$ write
\[
              p_{v,D}=P_D\xi_v,\qquad b_{v,D}=P_D G_v .
\]
By the birth-to-death ratio,
$P_D\one_{\{v\in\cA\}}=p_{v,D}/\lambda_v$. Fix an integer $R$
and let $T$ consist of the vertices in $W$ whose ambient
radius-$(R+4)$ balls are trees. Write $\sum^*$ for the ordered
edges in $G[T]$. For $2\le j\le R+1$ put
$D=D_{vu,j}=B_j(v)\cup B_j(u)$ on the edge $vu$.

\begin{lemma}\label{lem:branches}
For $\lambda$ sufficiently small and each such radius $j$,
\[
 \left|\sum_{v,u}^*\lambda_v\lambda_u\E_\nu
 \left[G_vG_u-\frac{b_{v,D}b_{u,D}}{1-p_{v,D}-p_{u,D}}\right]\right|
 \le C\sqrt{\lambda}\,(\mathsf E+\mathsf H).
\]
\end{lemma}
\begin{proof}
Fix the exterior of $D$. Given both endpoints vacant, the two
sides of the ambient tree with their centres removed, denoted
$X_v,X_u$, carry independent forest laws $\nu_v,\nu_u$.
These include any isolated components left by intersecting with
$W$. Write $C_v$ for vacancy of the children of $v$ on its side,
and define $C_u$ similarly. If $s$ denotes the conditional
probability of both endpoints vacant, then
\[
 s=1-p_{v,D}-p_{u,D},\qquad p_{v,D}=\lambda_v s\nu_v(C_v),
 \qquad p_{u,D}=\lambda_u s\nu_u(C_u).
\]
On availability of $v$, average $G_v$ over $X_u$ with law
$\nu_u$ and call the result $h_{vu}$. Put $e_{vu}=G_v-h_{vu}$
there. The law given availability of $v$ is
$\nu_v(\cdot\mid C_v)\otimes\nu_u$. Thus on joint availability,
$h_{vu}$ and $h_{uv}$ are independent, the first having mean
$\lambda_v b_{v,D}/p_{v,D}$, and the second the analogous mean.
Since the probability of joint availability is
$s\nu_v(C_v)\nu_u(C_u)$, we obtain
\[
       P_D[\one_{\{v,u\in\cA\}}h_{vu}h_{uv}]
                   = b_{v,D}b_{u,D}/s .
\]
All the denominators here are positive, as the interior can be
made vacant.

The cost of removing the opposite branch is small because, at
a fixed vertex, different neighbours use disjoint branches.
The conditional forest gap gives
$\E_{\pi_v}e_{vu}^2\le 2\cD_{v,X_u}(G_v)$. Moreover
\[
 \E_{\pi_v}[\one_{\{u\in\cA\}}K_u e_{vu}^2]
              \le C\cD_{v,X_u}(G_v).
\]
Indeed condition off the children of $u$. On their vacant corner
$K_u$ equals the sum of the unblocked children's activities plus
$\lambda_v$. Apply Lemma~\ref{lem:corner}, observing that on these
children $e_{vu}$ has the same increments as $G_v$, and then use
the forest estimate for its second moment. For a fixed $v$ the
sets $X_u$ are disjoint as $u$ varies. Multiplying the last two
bounds by $\lambda_v\lambda_u\nu(v\in\cA)$ and using \eqref{eq:trace}
bounds each sum by $C\lambda\mathsf H$.
Finally, on joint availability expand
\[
 G_vG_u-h_{vu}h_{uv}
    = e_{vu}G_u+e_{uv}G_v-e_{vu}e_{uv}.
\]
For the first two products use the weighted bound and \eqref{eq:dual}.
For the last use the unweighted bound. The resulting error is
at most $C\sqrt{\lambda\mathsf H\mathsf E}+C\lambda\mathsf H$.
\end{proof}

\section{From edge averages to a common field}\label{sec:passage}
Put $p_{v,j}=P_{B_j(v)}\xi_v$, $b_{v,j}=P_{B_j(v)}G_v$ for
$v\in W$, extended by zero outside. Write $\av_j$ for the
average over $2\le j\le R+1$. We need an estimate on conditional
probabilities \emph{under the squared gradient}. Ordinary
mean-square convergence of the probabilities would allow large
gradients to concentrate on the exceptional configurations.

For example $P_{B_j(v)}G_v$ is a function of the exterior of
the ball, averaging over all its possible fillings.
The edge averages in Lemma~\ref{lem:branches} depend on the
neighbour as well as the vertex. The next lemma explains why
changing the radius by a bounded amount costs little on average.
\begin{lemma}[Weighted projections]\label{lem:proj}
At a fixed vertex $v$, let $D_j,D'_j$ be deterministic domains
between $B_{j-2}(v)$ and $B_{j+2}(v)$, inclusive. For any $B$
of finite second moment and $|Y|\le1$, write $B_j'=P_{B_j(v)}B$.
Then
\begin{align}
 \av_j\E_\nu |P_{D_j}B-P_{D'_j}B|^2
                      &\le C R^{-1}\E_\nu B^2 ,\label{eq:proj1}\\
 \av_j\E_\nu (B'_j)^2|P_{D_j}Y-P_{D'_j}Y|
                      &\le C R^{-1/2}\E_\nu B^2 .\label{eq:proj2}
\end{align}
\end{lemma}
\begin{proof}
We prove the stronger squared estimate
\[
  \av_j\E_\nu (B'_j)^2 |P_{D_j}Y-P_{D'_j}Y|^2
                                      \le C R^{-1}\E_\nu B^2.
\]
It gives \eqref{eq:proj2} by Cauchy--Schwarz. The trick is to
track the conditional means of $B$ and $Y$ together. For a
domain $D$ put $b_D=P_D B$, $t_D=2+P_DY$ and
\[
                  V(D)=\E_\nu\big(b_D^2+b_D^2/t_D\big).
\]
The shift by two keeps $1\le t_D\le3$. If $D\subseteq E$ then
conditioning off $E$ reveals less. The tower property gives
an exact identity expressing the convexity of $(b,t)\mapsto b^2/t$.
\[
 V(D)-V(E)=\E_\nu\left((b_D-b_E)^2+
               \frac{(b_D-b_E t_D/t_E)^2}{t_D}\right).
\]
Indeed expand the squares and use $P_E b_D=b_E$, $P_E t_D=t_E$.
The expressions $b_D-b_E$ and $b_D-b_E t_D/t_E$ differ by
$b_E(t_D-t_E)/t_E$. Consequently
\[
 \E_\nu\left((b_D-b_E)^2+b_E^2(t_D-t_E)^2\right)
                                  \le C(V(D)-V(E)).
\]
Take $E=B_{j+2}(v)$. Compare both $D_j$ and $D'_j$ to $E$.
We can replace the weight $b_E^2$ by $(B'_j)^2$ at the cost of
a constant factor and an error $O(\E_\nu(B'_j-b_E)^2)$, using
$|t_D-t_E|\le2$ and $(B'_j)^2\le2b_E^2+2(B'_j-b_E)^2$.
Thus the two squared errors at $j$ are bounded by a constant
times
\[
            V(B_{j-2}(v))-V(B_{j+2}(v)).
\]
Summing separately in the four residue classes telescopes,
and $0\le V(D)\le2\E_\nu B^2$. This proves both estimates.
\end{proof}

\subsection*{The local reduction}
For fixed $R,d$, with high probability all but $o(n)$ ambient
vertices have radius-$(R+4)$ balls that are trees. Indeed a
non-tree ball meets a cycle of length at most $2R+9$, and the
expected number of such cycles is bounded at fixed $R,d$ by
the pairing computation. These exceptional vertices and their
neighbours together have size at most $d^{-3}n$ with high
probability. By the small-set estimate \eqref{eq:sparser} their
incident edges have an orientation of outdegree at most three.
Lemma~\ref{lem:forest} treats these edges at cost
$C\sqrt\lambda(\mathsf E+\mathsf H)$, uniformly in $W$.

Apply Lemma~\ref{lem:branches} to the remaining edges and average
over $j$. Lemma~\ref{lem:proj} allows us to use just one ball
at each vertex. We may replace the main term there by
\begin{equation}\label{eq:mainedge}
       \av_j\E_\nu\sum_{v,u}^*
          \frac{\lambda_v\lambda_u b_{v,j}b_{u,j}}
                          {1-p_{v,j}-p_{u,j}}
\end{equation}
at cost $C_d R^{-1/2}\mathsf E$. To check this, keep the old
denominator first, which is bounded below by $1-2\lambda$.
Replace the two $b$ factors in turn using \eqref{eq:proj1} with
$B=G_v$ or $G_u$, and Cauchy--Schwarz with the second factor.
For each ordered edge the error is at most
$CR^{-1/2}(\lambda_v\E_\nu G_v^2+\lambda_u\E_\nu G_u^2)$.
The reciprocal denominator is Lipschitz with an absolute constant
in both probabilities. Its multiplier is bounded in absolute value
by $\lambda_v b_{v,j}^2+\lambda_u b_{u,j}^2$.
Apply \eqref{eq:proj2} at either endpoint, with $Y$ the spin at
either endpoint, to obtain the same bound. Sum over at most
$d$ neighbours.

For $v\in T$ the conditional law on $B_j(v)$, given the exterior
and vacancy of $v$, has independent branches. For $u\sim v$ in
$W$, its occupation probability in this law is
$P_{B_j(v)}\xi_u/(1-p_{v,j})$, since occupation forces $v$ vacant.
Comparing occupation with availability at $v$ gives
\[
 \frac{p_{v,j}}{1-p_{v,j}}
  =\lambda_v\prod_{u\sim v}\left(1-
          \frac{P_{B_j(v)}\xi_u}{1-p_{v,j}}\right),
 \qquad
 p_{v,j}\le\lambda\exp\left(-\sum_{u\sim v}P_{B_j(v)}\xi_u\right).
\]
Discard from $T$ those $v$ for which
$\sum_{u\sim v}|P_{B_j(v)}\xi_u-p_{u,j}|>1$.
The loss in \eqref{eq:mainedge} is at most
$C_d R^{-1/2}\mathsf E$. Indeed bound the indicator of discarding
$v$ by that sum, and each incident term by
$C(\lambda_v b_{v,j}^2+\lambda_w b_{w,j}^2)$ for the edge $vw$.
Both domains in the discrepancy lie between the radius-$(j-2)$
and radius-$(j+2)$ balls even about $w$. Use \eqref{eq:proj2}
with $Y=\xi_u$ at both roots. There are at most $O(d^2)$ terms
per root. This step does not condition the projections on which
vertices were discarded.

\subsection*{The form that remains}
At each sample and radius put $p_v=p_{v,j}$ and
$z_v=\lambda_v b_{v,j}/\sqrt{p_{v,j}}$ on the retained sites,
zero elsewhere. The factor $\sqrt{p_{v,j}}$ has a specific
purpose. Conditional Cauchy--Schwarz on the event of availability
gives $b_{v,j}^2\le(p_{v,j}/\lambda_v)P_{B_j(v)}G_v^2$. Thus
\begin{equation}\label{eq:zbound}
                 z_v^2\le\lambda_v P_{B_j(v)}G_v^2,\qquad
                 \E_\nu\sum_v z_v^2\le\mathsf E.
\end{equation}
As setting probabilities to zero only lowers the neighbour sums,
every retained row satisfies
\begin{equation}\label{eq:row}
     p_v\le e\lambda e^{-R_v},\qquad R_v=\sum_{u\sim v}p_u .
\end{equation}
Extend $p$ and $z$ by zero on the other sites. The cost of the
discrepancy test was to allow the factor $e$ in this inequality.
Define
\[
        \mathcal Q_p(z)=\sum_v\sum_{u\sim v}
                 \frac{\sqrt{p_vp_u}}{1-p_v-p_u}z_vz_u .
\]
The retained part of \eqref{eq:mainedge} is exactly the mean of
$\mathcal Q_p(z)$. We have proved the reduction
\begin{equation}\label{eq:reduction}
 \mathsf J\ge \av_j\E_\nu\mathcal Q_p(z)
 - C\sqrt\lambda(\mathsf E+\mathsf H)-C_d R^{-1/2}\mathsf E .
\end{equation}
Here $p,z$ depend on the sample and $j$. On the sites of $W$
that remain, $p_v>0$ since one may clear the interior and occupy
the centre. No division by a zero occupation probability occurs.

\section{Using the tree inequality on the graph}\label{sec:spatial}
In this and the next section $p_v$ denotes a real
weight in $[0,\lambda]$. We use two consequences of random
regularity. Both hold for weights chosen after seeing the graph.
For $0\le a,b\le1$ coordinatewise, with $A=\sum a_v$ and
$B'=\sum b_v$, the first is
\begin{equation}\label{eq:cut}
 |a^\T M_G b|\le C\left(\sqrt{(d/n)AB'(A+B')\log d}+(A+B')\log d\right).
\end{equation}
The second is the following weighted version of the spectral estimate.
\begin{lemma}\label{lem:weighted}
With high probability, simultaneously for every $z\in[0,1]^V$
and $D\ge \log d$ satisfying
\[
           \sum_{y\sim x}z_y\le D\quad\text{whenever }z_x>0,
\]
and every real vector $u$, one has
\begin{equation}\label{eq:weighted}
 \left|\sum_{x,y}z_x u_x (M_G)_{xy} z_y u_y\right|
            \le C\sqrt{D\log d}\sum_x z_x u_x^2
\end{equation}
for an absolute constant $C$.
\end{lemma}

We prove both in Appendix~\ref{sec:graphproof}. If $z$ is the
indicator of a set, the hypothesis of Lemma~\ref{lem:weighted}
is a maximum degree bound on its induced graph. The scale on the
right is then governed by that degree, even when the ambient
degree is much larger. We need the same observation with fractional
vertex weights.

\begin{lemma}\label{lem:spatialfirst}
If $0\le p_v\le\lambda\le 1/\log d$ satisfy \eqref{eq:row}, then
\[
           \mathcal Q_p(z)\ge -C\sqrt{\lambda \log d}\sum_v z_v^2.
\]
\end{lemma}
\begin{proof}
It suffices first to omit the denominators in $\mathcal Q_p$.
Two simple rules will be useful again.

\stage{1}{Sparse edges.}
If a collection of edges can be oriented with outdegree at most
$h'$, Cauchy--Schwarz gives
\[
 \sum_{v\to w}\sqrt{p_vp_w}|z_vz_w|\le
 (h'\sum_v z_v^2)^{1/2}(\sum_w p_w R_w z_w^2)^{1/2}
 \le\sqrt{h'\lambda}\sum_v z_v^2
\]
since $p_wR_w\le\lambda$ by \eqref{eq:row}.
Double the bound for both orders. This is the spatial counterpart
of the argument with $K_u$ in Lemma~\ref{lem:forest}.

\stage{2}{Small weights.}
On any set where $p_v\le a$ and $R_v\le D_1$, put the weights
$p_v/a$ into Lemma~\ref{lem:weighted}, zero elsewhere. Use
$D=\max(\log d,D_1/a)$ and inputs $z_v/\sqrt{p_v}$ where $p_v>0$,
zero otherwise. The rank-one term removed by centring is
positive semidefinite. The negative contribution of the induced
edges is therefore at most
\begin{equation}\label{eq:smallweights}
                   C a\sqrt{D\log d}\sum_v z_v^2.
\end{equation}

\stage{3}{Divide the graph.}
Set $m=d\sum_v p_v/n$. By \eqref{eq:cut} applied to
$\one_X,p/\lambda$ and multiplied by $\lambda$, for $s=|X|$,
\begin{equation}\label{eq:rowcut}
 \left|\sum_{v\in X}R_v-ms\right|
 \le C\left(\sqrt{ms(\lambda s+mn/d)\log d}+(\lambda s+mn/d)\log d\right).
\end{equation}
It follows that outside $O(\frac{n\log d}{d})$ exceptional sites,
\[
 R_v\le C_1(m+\lambda \log d),\qquad
 R_v\ge m/2\quad\text{if }m>C_2
\]
for large absolute constants. Indeed for $s\ge C_4 \frac{n\log d}{d}$
the cut discrepancy per vertex is bounded by
$C(\sqrt{m(\lambda \log d+m/C_4)}+\lambda \log d+m/C_4)$.
For the upper bound use $2\sqrt{ab}\le a+b$ and choose
$C_1$ larger than the resulting coefficient. For the lower
bound, divide by $m$. Since $\lambda \log d\le1$, the relative
error is below $1/2$ for $C_4,C_2$ sufficiently large. Taking
$X$ to be the set violating either particular bound gives a
contradiction if that set has at least $C_4 \frac{n\log d}{d}$ vertices.
The edges meeting the exceptional sites have an orientation
of outdegree $O(\log d)$. Indeed for any vertex set $D'$ of size
$s$, use \eqref{eq:cut} from its exceptional vertices to $D'$.
The centring term is $O(s\log d)$ and the error is $O(s\log d)$.
Consequently this edge set has a vertex of degree $O(\log d)$ in
every induced subgraph. Repeatedly remove one such vertex,
directing its edges to the remaining vertices, and use rule 1.

On the other sites set $D_1=C_1(m+\lambda \log d)$ and
$a=\lambda$ for $m\le C_2$, $a=e\lambda e^{-m/2}$ otherwise.
Then $p_v\le a$ and $aD_1\le C\lambda$.
Rule 2 now costs at most $C\sqrt{\lambda \log d}\sum z_v^2$.
To restore the denominators apply the result to
$(e^{tp_v}z_v)_v$ and integrate against $e^{-t}\,dt$ over
$t\ge0$. Indeed $\int_0^\infty e^{-t(1-p_v-p_w)}\,dt=
(1-p_v-p_w)^{-1}$. The loss is at most $(1-2\lambda)^{-1}$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:hc}]
Apply Lemma~\ref{lem:spatialfirst} sample by sample in
\eqref{eq:reduction} and use \eqref{eq:zbound}. At fixed $d$
choose $R$ large enough that $C_d R^{-1/2}\le\sqrt{\lambda \log d}$.
Now take $n$ sufficiently large for the graph events at this
radius. All estimates were uniform in the induced graph,
activities and field.
\end{proof}

\section{The improvement near the transition}\label{sec:two}
We first isolate the deterministic part of the improvement. As
in Section~\ref{sec:spatial}, $p_v$ is now a real weight.
Suppose we have a reverse inequality to \eqref{eq:row} on a
positive fraction of the graph. If $R_v$ were close to its mean
$m$ everywhere, the two inequalities would suggest
$m e^m$ of order $d/\log d$, or $m=\log d-2\log\log d+O(1)$. We need enough
accuracy in this calculation to find many sites of weight at
least a constant times $\frac{\log d}{d}$.

\begin{lemma}\label{lem:spatial}
Suppose $0\le p_v\le\lambda=1/(\epsilon_0 \log d)$ satisfy
\eqref{eq:row}, and for some fixed $c_3,C_3>0$,
\begin{equation}\label{eq:lower}
 p_v\ge (c_3/\log d)\exp(-(1+C_3/\log d)R_v)
                 \quad\text{on at least }c_3 n\text{ vertices}.
\end{equation}
On the graph events specified in the proof, for every $z\in\R^V$,
\begin{equation}\label{eq:spatial}
                    \mathcal Q_p(z)\ge -o_d(1)\sum_v z_v^2 .
\end{equation}
\end{lemma}
\begin{proof}
\stage{1}{Estimate the mean to within a bounded error from above.}
Set $m=d\sum_v p_v/n$. Since $\sum R_v=nm$, Jensen on
the set in \eqref{eq:lower} implies
$m\ge c_3^2(d/\log d)\exp(-(1+C_3/\log d)m/c_3)$, and hence
$m\ge c\log d$. By \eqref{eq:cut} with the two inclusion vectors
$p/\lambda$, multiplying through by $\lambda^2$,
\[
   \frac{\sum_v p_vR_v}{\sum_v p_v}
       \ge m-C\big(\sqrt{m\lambda \log d}+\lambda \log d\big).
\]
The left side is at most $\log(e\lambda d/m)$ by \eqref{eq:row}
and concavity of $t\log(e\lambda/t)$. Thus $m=O_\varepsilon(\log d)$.
Apply \eqref{eq:rowcut}, which holds for every $\lambda>0$.
It follows that at most $C_\varepsilon \frac{n\log d}{d}$ rows have $R_v<m/2$.
Indeed, for $s\ge K \frac{n\log d}{d}$, divide the right side of \eqref{eq:rowcut} by $ms$ and use
$\frac{\lambda\log d}{m}=o_d(1)$ and sufficiently large fixed $K$.
These rows carry mass at most $O_\varepsilon(n/d)$.

To refine the upper bound for $m$, set $p'_v=0$ on these rows
and $p'_v=p_v$ elsewhere. Put $m'=d\sum p'_v/n=m-O_\varepsilon(1)$.
Then $\|p'\|_\infty\le e\lambda e^{-m/2}$.
Use \eqref{eq:cut} again with this smaller maximum and both
vectors equal after scaling. Since $m=O_\varepsilon(\log d)$, the error
$O(\sqrt{m'\|p'\|_\infty \log d}+\|p'\|_\infty \log d)$ is $o_d(1)$.
The upper row bound still holds after setting entries to zero.
Indeed each new row sum is smaller, so the right side of
\eqref{eq:row} only increases.
We obtain
\[
        m'\le\log(e\lambda d/m')+o_d(1),
           \qquad m\le \log d-2\log\log d+O_\varepsilon(1).
\]

\stage{2}{Find a positive fraction of sites with weight of order $\frac{\log d}{d}$ or larger.}
By \eqref{eq:expander}, $n^{-1}\sum_v(R_v-m)^2
\le C d n^{-1}\sum_v p_v^2\le C\lambda m=O_\varepsilon(1)$.
On a set $Y$ of at least $c_3 n/2$ sites in \eqref{eq:lower}
we have $R_v\le m+O_\varepsilon(1)$. Thus $p_v\ge c' \frac{\log d}{d}$ on $Y$.
Apply \eqref{eq:expander} to $\one_Y$. Outside some set $X_0$
of size $O_\varepsilon(n/d)$ each vertex has at least $c_3d/4$ neighbours
in $Y$. This proves $R_v\ge c'' \log d$ outside $X_0$.

\stage{3}{Treat the exceptions.}
We explain how to handle edges incident to $X_0$. Their graph
admits an orientation of outdegree $o_d(\log d)$. For an induced
subset $D$ of size at most $n\sqrt{\log d}/d$ this follows at the level
of average degree from \eqref{eq:smallpair}. For larger $D$
put $X=X_0\cap D$. A direct use of the absolute discrepancy
estimate can lose a factor $\log d$ here. Instead suppose the number
of these edges is at least $h|D|$ with $h=\lceil 20\log d/\log\log d\rceil$.
For fixed $D,X$, if $h|D|\le dn/4$ the pairing bound is at most
\[
             \left(\frac{2e d |X|}{nh}\right)^{h|D|}.
\]
Choose the stub pairs with one end in $X$ and the other in $D$,
divide by $(h|D|)!$, and expose the pairs. For larger $h|D|$
the event is impossible since $d|X|\le O_\varepsilon(n)$.
The number of choices for a given $s=|D|$ is at most
$\binom ns2^s$. As $d|X|/n=O_\varepsilon(1)$ and $\log(en/s)\le \log d+1$,
summing over $s$ gives $o_n(1)$, uniformly for all possible
$X_0$. Include this event in our graph assumptions. Removing
a vertex of small degree repeatedly proves the orientation claim.
Rule 1 in Lemma~\ref{lem:spatialfirst} therefore charges only
$o_d(1)\sum z_v^2$ for these edges.

On the rest $p_v\le a=e\lambda d^{-c''}$.
To use \eqref{eq:smallweights} we must bound also
the largest row sum on the support. If $p_v<d^{-2}$, all edges
touching these vertices contribute $o_d(1)\sum z_v^2$ in absolute
value by the adjacency norm $d$ and $d\sqrt{\lambda d^{-2}}=o_d(1)$.
At all other retained sites $R_v\le 3\log d$ by \eqref{eq:row}.
Use Lemma~\ref{lem:weighted} with weights $p_v/a$ on these sites, zero
elsewhere, inputs $z_v/\sqrt{p_v}$, and $D=\frac{3\log d}{a}$.
After restoring the scale, the centred form costs at most
$C a\sqrt{D\log d}\sum z_v^2=o_d(1)\sum z_v^2$.
The removed constant matrix is positive semidefinite.
This proves the lower bound without denominators.
Apply it to $e^{tp_v}z_v$ and integrate against $e^{-t}\,dt$
for $t\ge0$. This restores the denominators and changes
the bound by a factor at most $(1-2\lambda)^{-1}$.
\end{proof}

\subsection*{Preserving the lower bound after projection}
Return to the proof of \eqref{eq:reduction} with
$\lambda=1/(\epsilon_0 \log d)$. All estimates through that formula
hold for this choice for large $d$. In particular $\lambda=o_d(1)$,
and the forest bound needs only a sufficiently small absolute
upper bound on $\lambda$. In deriving \eqref{eq:reduction}, discarding a vertex
preserved \eqref{eq:row} automatically. To apply \eqref{eq:lower}
we must now check how many vertices were discarded.
We use empirical resampling once more, now under the hard-core law. Here the relevant
measure may even include a projection of the field. Write
$\operatorname{err}_j$ for the average squared discrepancy
between the two choices of ball, summed over neighbours.
\[
 \operatorname{err}_j=\frac1n\sum_v\sum_{u\sim v}
                   |P_{B_j(v)}\xi_u-p_{u,j}|^2 .
\]
We first show
\begin{equation}\label{eq:empHC}
 \av_j\E_\nu\sum_w\lambda_w G_w^2 \operatorname{err}_j
 \le (C_d/R)\mathsf E+
                     o_n(1)(\mathsf E+\mathsf H)
\end{equation}
uniformly in the model and field, at fixed $R,d$.

Fix a root $w$ and work under $\pi_w$, so $N[w]$ is vacant.
For a test $Y$ of absolute value at most one, replace $Y$
by $P_DY$ in $\E_{\pi_w}G_w^2Y$, where $D$ is a ball of
radius at most $R+2$ disjoint from $N[w]$ and inducing a
forest. This costs at most
\[
 C(\E_{\pi_w}G_w^2)^{1/2}
             (\cD_{w,D}(G_w))^{1/2}.
\]
Indeed the conditional expectation on this ball agrees with
that under $\pi_w$, and the term with $(P_D G_w)^2$ gives
zero error. Factor the difference of squares and apply the
conditional forest gap. For each radius the sum of the forms
over centres is at most $C_{R,d}\cD_{w,V}(G_w)$ by bounded
overlap. The exceptional centres or neighbours, where the
ball meets $N[w]$ or fails the tree test, are $o(n)$ uniformly
in $w$. Thus in a vertex average the total substitution error
after summing with weights $\lambda_w\nu(w\in\cA)$ is
$o_n(1)(\mathsf E+\mathsf H)$ by Cauchy--Schwarz and
\eqref{eq:trace}.

As in \eqref{eq:telcol}, compare both projections in $\operatorname{err}_j$ with the
one on $B_{j+1}(u)$. For nested balls $D\subseteq D'$ in this
comparison the cross product
$(P_D\xi_u)(P_{D'}\xi_u)$ can be replaced in the average by
$\xi_u P_{D'}\xi_u$ and then by $(P_{D'}\xi_u)^2$, at the
cost just proved. Thus the squared difference averages to the
difference of squares up to that error. By the same argument
one may increase the upper bound by replacing the smaller ball
by $B_{j-1}(u)$, using nonnegativity of a squared difference.
The resulting sum telescopes over $j$, proving \eqref{eq:empHC}.
The comparison domains are all specified before sampling.

The same bound holds with $G_w^2$ replaced by
$P_{B_j(w)}G_w^2$. Indeed by self-adjointness we then replace
$\operatorname{err}_j$ by $P_{B_j(w)}\operatorname{err}_j$, changing it pointwise by at most
$C_{R,d}/n$ since only a bounded number of local summands
can change. This addresses the change of measure from the
actual squared increment to the projected one.

\begin{proof}[Proof of \eqref{eq:signed}]
Take $p,z$ as in \eqref{eq:reduction}. If $\operatorname{err}_j\le d^{-5}$ the number
discarded for discrepancies is at most $nd^{-4}$, by
Cauchy--Schwarz at each vertex. Excluding these sites, the exceptional tree balls
and all their immediate neighbours still leaves at least
$c_2 n/2$ sites of \eqref{eq:bulk} which were retained and
lost no neighbour in $W$. There the tree recursion in Section~\ref{sec:passage}
also gives
\[
 p_v\ge \frac{c_2}{2\log d}
    \exp\left(-\frac{1}{1-2\lambda}
                          \left(1+\sum_{u\sim v}p_u\right)\right).
\]
Indeed $-\log(1-t)\le t/(1-t)$, $p_{v,j}\le\lambda$,
and $P_{B_j(v)}\xi_u\le\lambda$. Hence \eqref{eq:lower}
holds for fixed $c_3,C_3>0$. The retained sum in
\eqref{eq:mainedge} equals the form in Lemma~\ref{lem:spatial}.
Its lower bound on these samples is $-o_d(1)\sum z_v^2$ by \eqref{eq:spatial}.
On the rest use the crude bound $-2d\lambda\sum z_v^2$.
Equations~\eqref{eq:empHC} and \eqref{eq:zbound} bound the
latter loss by
\[
                 (C_d/R)\mathsf E+o_n(1)(\mathsf E+\mathsf H).
\]
Using \eqref{eq:reduction} proves \eqref{eq:signed}
by taking $R$ sufficiently large at fixed $d$, followed by $n$
sufficiently large at fixed $R,d$. In particular the constants
depending on $d$ in the projection errors need no uniform bound.
\end{proof}

\section{Conclusion of the rapid mixing argument}
\begin{proof}[Proof of Theorem~\ref{thm:main} in the range \eqref{eq:rapidrange}]
For $q>2d$, Section~\ref{sec:rates} gives the diameter bound
and the lower bound on the gap. For $q\le2d$ the recolouring
graph is connected and has diameter $O_{d,q}(n)$ by
Section~\ref{sec:paths}. Normalise $\cE=1$. We can suppose
$\|\mathcal L f\|_\mu^2\le1$, so \eqref{eq:bounded} holds.

For larger palettes, Proposition~\ref{prop:hc} and \eqref{eq:transfer}
give \eqref{eq:coarse}. Choose $\kappa$ so large that
$C_{\rm adj}/\sqrt\kappa\le\min\{1/16,1/(32 C_{\rm list})\}$ for the absolute
constants in \eqref{eq:mids} and \eqref{eq:coarse}. By \eqref{eq:last},
\[
 \|\mathcal L f\|_\mu^2
 \ge \tfrac1{16}(S+H)-C_{\rm adj}/\sqrt\kappa
 \ge \frac1{32 C_{\rm list}}-o_d(1).
\]

In \eqref{eq:window}, use \eqref{eq:transfer} and split the background average
according to \eqref{eq:bulk}. On sufficient backgrounds use
\eqref{eq:signed}. On the others use
$\mathsf J\ge-d\lambda\mathsf E$ and \eqref{eq:wrong}. Thus
\[
        J\ge-o_d(1)(2+4M_1 H)-d\lambda\,o_n(1).
\]
Since $M_1$ is fixed and $n$ tends to infinity first, this is
\eqref{eq:sharpsign}. With \eqref{eq:last} and \eqref{eq:coercion}
we conclude
\[
    \|\mathcal L f\|_\mu^2
      \ge \tfrac1{16}(S+H)-o_d(1)
      \ge (16C_{\kappa,\varepsilon,K})^{-1}-o_d(1).
\]

We chose $\kappa$ absolute and $K$ depending only on $\kappa$
and $\varepsilon$. Thus in both cases we have
$\|\mathcal L f\|_\mu^2\ge c_\varepsilon\cE(f)$ after undoing
the normalisation. Lemma~\ref{lem:gap} applies with $M=1$.
At fixed $d$ we intersect the finitely many events for $q\le2d$
with the single event used for all $q>2d$.

For the upper bound $n\gap(P)\le1$ throughout \eqref{eq:rapidrange}, take
a function of the colour at a single vertex with positive
variance, which exists by colour symmetry. Only one site's
update contributes to its form, and the mean conditional variance
is at most its variance by the law of total variance.

Finally $P$ is an average of orthogonal conditional expectation
projections, so its spectrum is nonnegative. The $L^2(\mu)$
norm of the starting density minus one is at most
$\sqrt{|\Omega|}\le q^{n/2}$. Thus the total variation distance
after $t$ steps is at most $\frac12 q^{n/2}e^{-c_\varepsilon t/n}$,
which proves the stated time bound.
\end{proof}

\division{Part IV}{Non-ergodicity}
\section{Finding a colouring that cannot move}\label{sec:other}
We now prove the second assertion of Theorem~\ref{thm:main}.
It suffices to find a proper colouring with a nonempty frozen
core. We start near the transition, where we can find a colouring
in which every vertex is frozen. We will only use its existence.

\begin{lemma}\label{lem:isolated}
For every fixed $\varepsilon>0$ and sufficiently large $d$, if
\begin{equation}\label{eq:range}
     \frac{d}{\log d+10}\le q\le
          \frac{d}{\log d-2\log\log d+\log 2+\varepsilon},
\end{equation}
then with high probability there is an isolated $q$-colouring.
\end{lemma}

The two arguments overlap. We choose the point $d/(\log d+10)$
so that the deletion estimate in Section~\ref{sec:cores} takes a
particularly simple form. The proof of Lemma~\ref{lem:isolated}
works with any fixed constant in place of $10$.

In a proper colouring the neighbours of $v$ can use any of the
$q-1$ colours other than its own. For $v$ to be unable to move,
they must use all of them. Let $p$ be the probability that $d$
independent uniform draws from $[q-1]$ hit every label. Put
\[
              s=\log q+\frac d2\log(1-1/q)+\log p .
\]
The first two terms describe ordinary proper colourings. The
last is the logarithmic cost of making every vertex unable to
move. The quantity $s$ is the rate predicted in the introduction.

In this range $d/(q-1)\sim\log q\sim\log d$. At the upper
endpoint the ratio $q e^{-d/q}/\log d$ tends to
$e^{-\varepsilon}/2$. Thus, by monotonicity of $q e^{-d/q}$,
for some fixed $\gamma>0$ we have throughout \eqref{eq:range}
\begin{equation}\label{eq:scales}
       (q-1)e^{-d/(q-1)}\le q e^{-d/q}
                    \le(\tfrac12-\gamma)\log d .
\end{equation}

We will use only the lower bound
\[
 p\ge \big(1-e^{-(d-d^{2/3})/(q-1)}\big)^{q-1}-e^{-c d^{1/3}}
       =\exp\{-q e^{-d/q}+o_d(1)\}.
\]
Indeed, take a Poisson number of draws with mean $d-d^{2/3}$.
Then the label counts are independent Poisson random variables.
Subtract the probability of exceeding $d$ draws and use
\eqref{eq:scales} to expand the logarithm. In particular
$-\log p=O(\log d)$ and $s\ge(\gamma+o_d(1))\log d$.

\subsection*{Why the same constant occurs twice}
Imagine two balanced colourings with $j$ matching colour classes,
and with the others well mixed. The cost in entropy is about
$\frac{j\log d}{q}$ per vertex. Making the two proper saves about
$\frac{j\log d}{2q}$. The two coupon collectors need collect each
matching colour just once between them, saving about $j e^{-d/q}$.
To leading order the net cost is positive when
$q e^{-d/q}<\tfrac12\log d$. The issue is to keep this
accounting valid for arbitrary overlaps, including those with just
one nearly matching class and those infinitesimally close to
independence.

We adapt the small subgraph conditioning strategy for ordinary
colourings in \cite{kpw}. Here the neighbours of each vertex must
satisfy an extra constraint. This changes both the maximization
problem and the cycle weights.

We count one colouring
and then a pair by recording a word of length $d$ at each vertex.
A variational argument locates the unique maximum of each count.
The estimates for the two words in
Section~\ref{sec:coupon} give the global maximum in
Section~\ref{sec:global}. Sections~\ref{sec:local}
and \ref{sec:lattice} compute the Gaussian factors at these maxima. Their ratio has a second interpretation as
the entire contribution from short cycles. Conditioning on
these cycles in Section~\ref{sec:cycles} turns a positive-probability statement into one
holding with high probability.

\section{Counting by the words at vertices}\label{sec:words}

Return to the pairing model of Section~\ref{sec:transferone}, ordering the $d$ stubs at each vertex.
A loop precludes a proper colouring. Parallel edges are allowed
for now. For $\eta>0$ let $Y$ count isolated colourings in which
all class proportions differ from $1/q$ by at most $\eta$.
We choose $\eta$ small at fixed $d,q$, independently of $n$.
Allowing a small open neighbourhood of balance will simplify
the fluctuation calculation.

For a moment of order $m\in\{1,2\}$ the type of a vertex is an
element of $\cA=[q]^m$. Types $a,b$ are compatible, denoted
$a\sim b$, if they differ in every coordinate. Each type has
$(q-1)^m$ compatible types. A \emph{word} at $a$ lists the types at the
opposite ends of its $d$ stubs. A valid word uses compatible types
and covers in each coordinate all $q-1$ allowed letters. There are
$((q-1)^d p)^m$ such words, since the coordinates are separate. Let
$\nu_a$ be uniform on them.

For each vertex independently choose its type uniformly and its word
according to $\nu_a$. Write $N_{ab}$ for the number of stubs of type
$a$ aimed at $b$, $x_a$ for the proportion of centres of type $a$,
and $y_{ab}=N_{ab}/(nd)$. Thus $x$ is the row sum of $y$. Let
$\mathcal B_\eta$ be the event that in each coordinate the proportions
meet the balance restriction. Matching stubs in opposite pools gives
the exact identity
\begin{equation}\label{eq:exact}
 \E Y^m=\frac{(q(q-1)^dp)^{mn}}{(nd-1)!!}
 \E\left[\one_{\mathcal B_\eta}\one_{\{N=N^{\mathsf T}\}}
                   \prod_{\{a,b\}:a\sim b}N_{ab}!\right].
\end{equation}
The second expectation runs only over independent decorated vertices.
In particular, a pair of colourings is counted even if the two coincide.

\subsection*{The exponential rate}
For a probability vector $u$ write $H(u)=-\sum_i u_i\log u_i$
and $\KL(u\|v)=\sum_i u_i\log(u_i/v_i)$, with zero summands omitted.
Use $u_j$ for the uniform law on a set of size $j$ when the subscript
indicates a dimension. Let $\pi_a$ be the empirical law of words
at type $a$, and $v_a$ its mean fraction of occurrences of each target.
Thus $y_{ab}=x_av_{ab}$. A row with $x_a=0$ contributes zero to
all weighted sums. The method of types and Stirling's formula give
the exponential rate of a symmetric profile in \eqref{eq:exact} as
\begin{equation}\label{eq:phi}
 \begin{aligned}
 \Phi={}&H(x)+md\log(q-1)+m\log p\\
        &-\sum_a x_a\KL(\pi_a\|\nu_a)+\frac d2\sum_{ab}y_{ab}\log y_{ab}.
 \end{aligned}
\end{equation}
Indeed the word counts at fixed centres contribute their multinomial
probabilities and the factorials in the numerator sum over half of
the oriented entries. Errors in log counts are $O_{d,q}(\log n)$.
There are polynomially many profiles. The independent uniform
choice $x=u_{q^m}$, $\pi_a=\nu_a$ gives $\Phi=ms$.

There are two candidate distributions for the type seen across
a stub of type $a$. The empirical distribution is $v_a$. If
we ignored all constraints except compatibility, we would draw
a vertex in proportion to its class size among compatible classes.
Call the latter law $w_a$. The matching factorial in \eqref{eq:phi}
has coefficient $d/2$, while a word has $d$ entries. This suggests
using the geometric mean of the two distributions.
For $x_a>0$ set
\[
 Z_a=\sum_{b\sim a}x_b,\qquad
 w_{ab}=x_b/Z_a\quad(b\sim a),\qquad
 h_a=\sum_{b\sim a}(\sqrt{v_{ab}}-\sqrt{w_{ab}})^2.
\]
Symmetry gives $Z_a>0$ and $v_a\ll w_a$. Put
\[
 B_a=\sum_b\sqrt{v_{ab}w_{ab}}=1-h_a/2,\qquad
 t_{ab}=\sqrt{v_{ab}w_{ab}}/B_a .
\]
For a law $t$ on the compatible targets let $C_m(t)$ be the
probability of a valid word in $d$ independent draws from $t$.
\begin{lemma}\label{lem:split}
For every feasible symmetric profile,
\begin{align}
 \Phi-ms
 &\le -\KL(x\|u_{q^m})+\frac d2\sum_a x_a\log\frac{Z_a}{(1-1/q)^m}
 \label{eq:split}\\[-2mm]
 &\hspace{16mm}+\sum_a x_a
     \left(d\log B_a+\log\frac{C_m(t_a)}{p^m}\right).\nonumber
\end{align}
Equality requires $\pi_a$ to be the law of independent $t_a$-draws
conditioned on validity, in every positive row.
\end{lemma}
\begin{proof}
The entropy of $\pi_a$ is bounded above by its cross entropy
against that conditional law, namely
$\log C_m(t_a)-d\sum_b v_{ab}\log t_{ab}$.
Use $md\log(q-1)+m\log p-\KL(\pi_a\|\nu_a)=H(\pi_a)$.
The logarithm of $t_{ab}$ contains half of $\log v_{ab}$ and
half of $\log x_b$. These cancel the matching term in
\eqref{eq:phi}, since both marginals of $y$ are $x$. The remaining
terms give \eqref{eq:split}.
\end{proof}

We first impose exact balance on real profiles. If $m=1$ then
$x=u_q$, $Z_a=1-1/q$ and $C_1(t)\le p$. For the last inequality
average two probabilities, conditioning on the number of draws
hitting that pair. The chance of seeing both increases under
averaging, and repeated averaging gives the uniform law. Thus the
uniform profile is the unique maximizer, since $\log B_a\le-h_a/2$.

If $m=2$, set
\[
 R_{ij}=q x_{(i,j)},\quad
 S=\sum_{ij}(R_{ij}-1/q)^2,\qquad A=\KL(x\|u_{q^2}).
\]
The matrix $R$ is doubly stochastic. For $a=(i,j)$ we have
$Z_a=1-2/q+x_a$. By Jensen's inequality
\begin{equation}\label{eq:proper}
 \frac d2\sum_a x_a\log\frac{Z_a}{(1-1/q)^2}
  \le\frac d2\log\left(1+\frac{S}{(q-1)^2}\right)
  \le\frac{dS}{2(q-1)^2}.
\end{equation}
The task is to control $C_2$ to the same accuracy. In particular an
additive error of order $1/q$ in the rate, independent of $S$,
could hide a second maximum.

For independent
uniform colours $R$ has all entries $1/q$ and $S=0$. When the
second colouring is a permutation of the first, $R$ is a
permutation matrix and $S=q-1$.

\section{Two coupled coupon collectors}\label{sec:coupon}
In this section a draw is a pair in $[q-1]^2$ with law $t$ and
marginals $\alpha,\beta$. All estimates are uniform under
\eqref{eq:range}. Put $\Delta_{ij}=t_{ij}-\alpha_i\beta_j$.
We measure how far the marginals are from uniform by
\[
 M=\sum_i(\sqrt{(q-1)\alpha_i}-1)^2
            +\sum_j(\sqrt{(q-1)\beta_j}-1)^2 .
\]
We also count the cells whose mass is a substantial fraction
of the mass of a uniform row. Write
\begin{align*}
 N_*&=\#\{(i,j):(q-1)t_{ij}\ge 1/40\},\\
 N_\delta&=\#\{(i,j):(q-1)t_{ij}\ge1-\delta\}.
\end{align*}
Matrix norms below are Frobenius norms. The distinction between a
small but fixed $\delta$ and a quantity tending to zero is useful.
\begin{proposition}\label{prop:coupons}
For any fixed $0<\delta<1/10$,
\begin{align}
 \log\frac{C_2(t)}{p^2}
  \ \le\ &(1+o_d(1))e^{-d/q} N_\delta + o_d((\log d)/q)N_*
 \label{eq:coupons}\\
  &+O\big(q^{-3/4}(\log d)^2\big)M+O(q^{1/4})\|\Delta\|^2.\nonumber
\end{align}
The constants and rates may depend on $\delta$. In particular the
bound vanishes at the uniform product law.
\end{proposition}

The leading term counts nearly coincident requirements. If
a cell has mass close to $1/(q-1)$, hitting its row and hitting
its column are almost the same event. The saving can be as
large as one missing-label probability, about $e^{-d/q}$.
The estimate must charge
strictly less for smaller cells. Near complete independence it
must vanish to second order. We give the details in that order
of ideas, first quantifying the effect of changing a few draws,
then differentiating along an interpolation.

\subsection*{Requirements and a comparison estimate}
Call a row good if $|(q-1)\alpha_i-1|\le q^{-1/8}$, and similarly for
columns. We may ask for any subset of good rows and any subset of
good columns to be hit. Let $C$ denote the chance that $d$ draws
satisfy all these requirements. Rows and columns are called
\emph{labels}, with the two alphabets kept distinct. The estimates
also hold with requirements on just one alphabet.

\begin{lemma}\label{lem:avoid}
Uniformly over such laws and requirements, $C\ge q^{-5}$ for
large $d$. Let $F$ be any set of cells of mass $f\le 10/(q-1)$.
In $d-s'$ draws, $0\le s'\le 4$, condition every draw to avoid
$F$ and drop at most eight of the requirements. The probability
$C'$ of meeting the remaining requirements satisfies
\[
                 C'\le (1+O((\log d)^4/q)) C .
\]
\end{lemma}
\begin{proof}
Poissonize with mean $d-d^{2/3}$. The cell counts are independent
Poisson variables. The events of hitting labels are increasing, so
the probability of their intersection is at least the product of
their probabilities. This elementary correlation inequality follows
by conditioning on one independent variable at a time and using
nonnegative covariance for two increasing functions of a scalar.
Each good label has miss probability $(1+o_d(1))e^{-d/q}$,
since $q^{-1/8}\log d=o_d(1)$. There are at most $2(q-1)$
requirements. The product of their hit probabilities is at least
$\exp(-(2+o_d(1))q e^{-d/q})$ and the Poisson upper tail beyond
$d$ is negligible. This gives the asserted lower bound by
\eqref{eq:scales}.

Generate a word of length $d$ from the original law by starting with
$d$ independent draws conditioned to avoid $F$ and independently
replacing each, with probability $f$, by an independent draw in $F$.
If $f=0$ no replacements are made. First suppose no requirements
are dropped. Consider the event that all requirements are met by
the first $d-s'$ positions of the avoiding word.
The probability of losing a label occurring at least twice there
is at most $f^2$ per label. We claim that, except on an event of
probability $o(q^{-10})$, at most $O((\log d)^4)$ of the required labels
occur just once there.

Indeed at most $20(\log d)^2$ required labels lose more than
$1/((q-1)(\log d)^2)$ of their original mass upon excluding
$F$ before renormalisation. On each axis, for any
$h=\lceil(\log d)^4\rceil$ of the others, their total count
is binomial of mean at least
$\frac{hd}{q-1}(1-O((\log d)^{-2}))$. For a binomial variable of
mean $\mu>h$ the chance of a count at most $h$ is bounded by
$(e\mu/h)^h e^{-\mu}$. This bound decreases with $\mu$.
Thus the probability that some $h$ of these labels all occur
just once is at most
\[
   \binom{q-1}{h}\left[O(\log d)\exp\left(-\frac d{q-1}
                   +O\left(\frac1{\log d}\right)\right)\right]^h
           \le\left[O\left(\frac{(\log d)^2}{h}\right)\right]^h ,
\]
by \eqref{eq:scales}. This proves the claim. Conditional on the avoiding word, the
replacement probability of losing one of these singletons is at
most $O((\log d)^4/q)$.

Consequently $C\ge (1-O((\log d)^4/q))C'-o(q^{-10})$ in the case
of no dropped requirements. Use $C\ge q^{-5}$ to absorb the error. Apply
this case to the original experiment with the reduced list of
requirements, of success probability $C_0$. For any one dropped
label, the probability of success on this list and missing that
label is at most $(1+o_d(1))e^{-d/q}C_0$, by excluding that label alone.
Thus $C\ge(1-O(e^{-d/q}))C_0$. Applying the no-deletion case with the
reduced list and the specified $F$ proves the result.
\end{proof}

We need a reverse estimate only when the two affected lines have
no large partners. In the next lemma the requirements include
$i$ and $j$ on the respective axes.
\begin{lemma}\label{lem:reverse}
Let $F$ be the union of row $i$ and column $j$, and take $s'=1$,
dropping just these two requirements. If all entries in these two
lines are at most $\frac{1}{20(q-1)}$, then
$C'\ge(1-O(q^{-1/2}))C$.
\end{lemma}
\begin{proof}
Start with an original word of length $d$. Discard the last draw
and redraw the first $d-1$ positions in $F$, each conditional on
avoiding $F$. Fix another required row $u$. If the original word
succeeds but $u$ is lost, there was no occurrence of $u$ outside $F$
in the first $d-1$ draws. Moreover either the last draw was in $u$
or one of the first $d-1$ draws was in $(u,j)$. Fix the witnessing
draw and its value. Drop its at most two requirements, and in the
second case also expose the last draw and drop its requirements.
The remaining draws avoid $u\setminus F$. By
Lemma~\ref{lem:avoid} the probability of the loss together with
original success is at most
\[
 (1+O((\log d)^4/q))C\,(\alpha_u+d t_{uj})
              (1-\alpha_u+t_{uj})^{d-2}.
\]
The last factor is at most $q^{-19/20+o_d(1)}$, while the sum of
the preceding parentheses over $u$ is $O(\log d)$ since $j$ is good.
The column estimate is identical. This proves the lemma.
\end{proof}

\subsection*{Marginal costs}
Now require exactly the good labels. Let $P(\alpha)$ be the
probability that all good rows are hit in $d$ draws. We claim
\begin{equation}\label{eq:marginal}
  \log (P(\alpha)/p)\le O\big(q^{-3/4}(\log d)^2\big) M ,
\end{equation}
and similarly for the columns. Write $b_0$ for the number of bad
rows. From the definition of $M$,
\begin{equation}\label{eq:bad}
 b_0=O(q^{1/4}M),\qquad
 \sum_{i\ {\rm bad}} |(q-1)\alpha_i-1|=O(q^{1/8}M).
\end{equation}
Indeed $|x-1|/(\sqrt x-1)^2=(\sqrt x+1)/|\sqrt x-1|$.
If all rows are bad, \eqref{eq:marginal} follows from $-\log p=O(\log d)$
and \eqref{eq:bad}. Otherwise average the good probabilities, which
can only increase coverage as in Section~\ref{sec:words}. For
uniform draws, dropping the $b_0$ requirements costs $O(b_0 e^{-d/q})$
in the logarithm, by dropping one at a time as in
Lemma~\ref{lem:avoid}. We must still change the total mass of good
rows from $1-b_0/(q-1)$ to $\sum_{i\ {\rm good}}\alpha_i$, keeping them
equiprobable. The remaining mass is a blank. Throughout this
interpolation the good rows stay good. Differentiating the coverage
polynomial with respect to total good mass gives $d$ times the
average probability of missing precisely a given required row in
$d-1$ draws, among the required rows. By Lemma~\ref{lem:avoid},
this is at most $O(d e^{-d/q})$ times the coverage probability. The change
in mass is at most $\frac1{q-1}\sum_{i\ {\rm bad}}|(q-1)\alpha_i-1|$.
This proves \eqref{eq:marginal}.

\subsection*{Interpolation at fixed marginals}
Let $t(u)=\alpha\otimes\beta+u\Delta$ for $0\le u\le1$.
Write $C(u)$ for the chance of covering the good labels under
$t(u)$. Thus $C_2(t)\le C(1)$ and $C(0)=P(\alpha)P(\beta)$.
Write $I,J$ for the good rows and columns. Since every row and
column sum of $\Delta$ vanishes,
\begin{equation}\label{eq:deriv}
 C'(u)=d\sum_{i\in I,j\in J}\Delta_{ij} B_{ij}(u),
\end{equation}
where $B_{ij}$ is the probability that precisely row $i$ and
column $j$ are missing among the requirements in $d-1$ draws.
Indeed, mark the draw being differentiated. If an axis has no
missing requirement before the marked draw, its value on that
axis is unrestricted and the sum cancels. If either axis has two
missing requirements, success is impossible.

Two estimates will control linear terms. First put
$f_i=\one_{\{i\in I\}}e^{-d\alpha_i}$,
$g_j=\one_{\{j\in J\}}e^{-d\beta_j}$. Then
\begin{equation}\label{eq:linear}
 d\left|\sum_{ij}\Delta_{ij} f_i g_j\right|
  \le O\big(q^{1/4}e^{-2d/q} M\log d\big).
\end{equation}
Indeed, we may subtract $e^{-d/(q-1)}$ from each factor since
the row and column sums of $\Delta$ vanish. The corresponding
sums of $|\Delta|$ are at most $2\alpha_i,2\beta_j$.
By $2|ab|\le a^2+b^2$ it suffices to bound
\[
          d\sum_i\alpha_i(f_i-e^{-d/(q-1)})^2
\]
and its column analogue. On good rows the mean value theorem gives
$|f_i-e^{-d/(q-1)}|\le O(e^{-d/q}\log d)|(q-1)\alpha_i-1|$.
Here $\alpha_i=O(1/q)$, and the squared deviations sum to $O(M)$
by the definition of $M$. On bad rows use $f_i=0$ and
$\sum_{\rm bad}(q-1)\alpha_i=O(q^{1/4}M)$ from \eqref{eq:bad}.
Since $(\log d)^2=o(q^{1/4})$, these are the required bounds.

Second, the right side of \eqref{eq:linear} also bounds
$|C'(0)|/C(0)$. To verify this, replace $f_i$ by the probability
of missing precisely row $i$ among the required rows in $d-1$
draws, divided by $P(\alpha)$, and zero for bad rows. Replace
$g_j$ similarly. These factors give $C'(0)/C(0)$ after summing
with $d\Delta_{ij}$ by independence. Each is $O(e^{-d/q})$ by
Lemma~\ref{lem:avoid}. For two good rows $i,h$ their difference
in absolute value is at most
\begin{equation}\label{eq:swap}
                O(d e^{-d/q})|\alpha_i-\alpha_h|.
\end{equation}
Indeed the difference of the two numerators is the difference
between probabilities of avoiding $i$ or avoiding $h$, in each case
covering all required rows other than $i,h$. In both experiments
the other cells have identical masses and the allowed one of
$i,h$ acts as a blank. If $\alpha_h\ge\alpha_i$, mark a blank
in the extra mass $\alpha_h-\alpha_i$ in the experiment avoiding
$i$. A union bound over its positions and Lemma~\ref{lem:avoid}
on the remaining $d-2$ draws give \eqref{eq:swap}.
Subtract on each axis the value for a good label with the smallest
absolute deviation from uniform. The same weighted square estimate
as before applies, since the sum of squared deviations over the
good labels bounds their number times the smallest squared deviation.
If either good set is empty the derivative is zero.

\subsection*{Small entries}
Suppose $N_*=0$. In particular $(q-1)t_{ij}(u)\le 1/40$ at intersections
of good rows and good columns for large $q$. We show
\begin{equation}\label{eq:second}
              |C''(u)|/C(u)\le O(q^{1/4})\|\Delta\|^2 .
\end{equation}
Mark two draws. Among the other $d-2$ draws, exactly $a=1,2$
required rows and $b=1,2$ required columns must be missing for a
nonzero contribution. Zero missing on either axis gives zero by
cancellation. For given missing sets $A_0,B_0$ the coefficient after
summing over the two marked draws, apart from $d(d-1)$, is
\[
 \begin{array}{c|c}
 (a,b)&\text{coefficient}\\ \hline
 (1,1)&\Delta_{ij}^2\\
 (1,2)&-2\Delta_{ij}\Delta_{ij'}\\
 (2,1)&-2\Delta_{ij}\Delta_{i'j}\\
 (2,2)&2(\Delta_{ij}\Delta_{i'j'}+\Delta_{ij'}\Delta_{i'j})
 \end{array}
\]
where the indices enumerate the missing sets. For instance requiring
one missing row means that the first or the second draw must hit it.
In inclusion--exclusion only the term requiring both to hit it
survives the zero column sums. This gives the minus sign on a
singleton axis. The sum of the absolute coefficients for each
$(a,b)$ is at most $O(q^{a+b-2})\|\Delta\|^2$ by
$2|xy|\le x^2+y^2$.

The union of the missing lines has mass at least
$[(a+b)(1-q^{-1/8})-ab/40]/(q-1)$. Exclude it and apply
Lemma~\ref{lem:avoid}. The probability of this precise pattern is
at most $C(u) q^{-a-b+1/10+o_d(1)}$. Multiplying the last two
estimates by $d(d-1)$ proves \eqref{eq:second}. Since
$(\log C)''\le |C''|/C$, integration with the bound on $C'(0)$
and \eqref{eq:marginal} proves Proposition~\ref{prop:coupons}
in this case.

\subsection*{Large entries}
Suppose $N_*\ge1$. For good $i,j$ write $s_{ij}=\alpha_i+\beta_j$.
Excluding the two lines and using Lemma~\ref{lem:avoid} gives
\begin{equation}\label{eq:Bij}
 B_{ij}(u)/C(u)\le (1+O((\log d)^4/q))\exp[-d(s_{ij}-t_{ij}(u))].
\end{equation}
Here $(1-x)^{d-1}=e^{-dx}(1+O((\log d)/q))$ for $0\le x\le 3/(q-1)$.
For a negative $\Delta_{ij}$ we want a lower bound. Mark any
good row containing an entry $t_{ij'}\ge1/(40(q-1))$, and similarly
mark good columns. Also mark good rows for which some
$\alpha_i\beta_{j'}>1/(20(q-1))$, and similarly for good columns.
If the latter marking occurs there is a marginal of size at least
$1/25$, so $M=\Omega(q)$ and every good line on both axes can be
marked at a total cost of $O(M)$. Otherwise the number of marked
lines is at most $2N_*$. Outside marked lines
Lemma~\ref{lem:reverse} applies uniformly in $u$, giving
\[
 B_{ij}(u)/C(u)\ge(1-O(q^{-1/2}))e^{-ds_{ij}}.
\]

Integrate \eqref{eq:deriv} divided by $C(u)$. First account for the
baseline $d\sum\Delta_{ij} f_i g_j$, bounded in \eqref{eq:linear}.
For negative entries the error above this baseline is at most
\[
 O(d e^{-2d/q})\left(q^{-1/2}+(N_*+M)/q\right).
\]
Indeed $e^{-ds_{ij}}=O(e^{-2d/q})$ on good pairs, $\sum|\Delta_{ij}|\le2$,
and a marked good line has absolute sum $O(1/q)$. The error is
$o_d((\log d)/q) N_*+O((\log d)^2 q^{-3/4})M$, using $N_*\ge1$.

For a positive entry with $(q-1)t_{ij}<1/40$, the excess in the upper
bound \eqref{eq:Bij} over the baseline, after multiplying by
$d\Delta_{ij}$, is at most
\[
  O(d e^{-2d/q})\left(\frac{(\log d)^4}{q}\,\Delta_{ij}
                       +d q^{1/40+o_d(1)}\Delta_{ij}^2\right).
\]
This uses $d\alpha_i\beta_j=O((\log d)/q)$ and $e^x-1\le x e^x$ for
$x\ge0$. Summing gives $o_d((\log d)/q)+O(q^{1/4})\|\Delta\|^2$.
For a positive entry with $(q-1)t_{ij}\ge1/40$, bound its entire
integral by
\begin{align*}
 &\left(1+O\left(\frac{(\log d)^4}q\right)\right)\int_0^1
        d\Delta_{ij} e^{-d(s_{ij}-t_{ij}(u))}\,\dd u\\
 &\hspace{15mm}\le
 \left(1+O\left(\frac{(\log d)^4}q\right)\right)e^{-d(s_{ij}-t_{ij})}.
\end{align*}
This is at most $(1+o_d(1))e^{-d/q}$ since
$s_{ij}-t_{ij}\ge\max(\alpha_i,\beta_j)$. It is
$q^{-1-\delta+o_d(1)}$ if $(q-1)t_{ij}<1-\delta$. Inserting
\eqref{eq:marginal} proves Proposition~\ref{prop:coupons}.
The integration is important here. A supremum bound on the
derivative would lose a factor of order $\log d$.

\section{The global maximum}\label{sec:global}
We apply the bound \eqref{eq:coupons} to each compatible
$(q-1)$-by-$(q-1)$ submatrix $t_a$. Fix $\delta$ sufficiently small in
terms of $\gamma$ in \eqref{eq:scales}. Define
\[
 J_\delta=\#\{(i,j):R_{ij}\ge 1-2\delta\},\qquad
 \bar h=\sum_a x_a h_a .
\]
We claim
\begin{equation}\label{eq:total}
 \sum_a x_a \log\frac{C_2(t_a)}{p^2}
  \le (1+o_d(1))e^{-d/q}J_\delta
              + o_d((\log d)/q) S+o_d(d)\bar h.
\end{equation}
The important feature is that an error can be paid for using
either of the two costs already present in \eqref{eq:split}.
Changing the overlap costs relative entropy. Changing the
conditional edge law costs $-d\log B_a\ge dh_a/2$ in its row.
Throughout this section $x$ has exactly uniform marginals.

\subsection*{Comparing the laws}
For each $a$, the vectors $\sqrt{t_a}$ and $\sqrt{w_a}$ are at
squared distance $O(h_a)$. Indeed the unnormalized vector with
entries $(v_{ab}w_{ab})^{1/4}$ lies coordinatewise between
$\sqrt{v_a}$ and $\sqrt{w_a}$, and normalization at most doubles
its distance from a unit vector. This distance bound passes to
marginals by the reverse triangle inequality on each line.

For $a=(i,j)$ and $u\ne i$, summing over compatible columns gives
\begin{align*}
 (q-1) w_{a,(u,v)}&=\frac{(q-1)R_{uv}}{qZ_a}\qquad(v\ne j),\\
 (q-1)\sum_{v\ne j}w_{a,(u,v)}&=\frac{(q-1)(1-R_{uj})}{qZ_a}.
\end{align*}
Here $(q-1)/(qZ_a)=1+O(1/q)$. Hence any entry of $(q-1)t_a$ above
$1-\delta$ either corresponds to an entry of $R$ above $1-2\delta$
or costs $\Omega_\delta(1/q)$ in squared distance. The same argument
at threshold $1/40$ gives
\begin{equation}\label{eq:Ns}
 N_\delta(t_a)\le J_\delta+O_\delta(qh_a),\qquad
 N_*(t_a)\le O(S+qh_a).
\end{equation}
In the latter bound there are at most $O(S)$ entries of $R$
above $1/100$.

For a marginal of $w_a$ the difference from one after multiplying
by $q-1$ is bounded on row $u$ by
$O(|R_{uj}-1/q|+|R_{ij}-1/q|/q)$, by the displayed formula
and $Z_a-(1-1/q)^2=(R_{ij}-1/q)/q$. Sum squares over the lines and
average over $a$ with weights $x_a$. The column index $j$ is
uniform, as is $i$. Since $|\sqrt x-1|\le |x-1|$ we obtain
\begin{equation}\label{eq:Ms}
 \sum_a x_a M(t_a)\le O(S/q+q\bar h).
\end{equation}

For the squared norm term, we use a truncation. If $h_a\ge q^{-1/2}$ use
$\log(C_2(t_a)/p^2)\le-2\log p=O(\log d)=o_d(d)h_a$. Otherwise the maximum entry of $t_a$, and each of
its marginal probabilities, is $O(1/q+h_a)=O(q^{-1/2})$, by the
square root estimate and the bounds for $w_a$. Thus
$\|t_a-w_a\|^2=O(q^{-1/2}h_a)$ and the same holds for their
respective marginals. Also
$\|w_a-u_{(q-1)^2}\|^2=O(S/q^2)$ by the formula for $w_a$.
The product of the marginals of $w_a$ is within squared distance
$O(S/q^2)$ of $u_{(q-1)^2}$, since each marginal has squared distance
$O(S/q)$ from uniform by Cauchy--Schwarz and norm $O(q^{-1/2})$.
The product map is Lipschitz in Euclidean norm on pairs of
probability vectors, by expanding one factor at a time. Hence
\[
 \|\Delta(t_a)\|^2=O(S/q^2+q^{-1/2}h_a)
                          \qquad(h_a<q^{-1/2}).
\]
Together with \eqref{eq:Ns}--\eqref{eq:Ms} this proves
\eqref{eq:total}. For instance the cost $O((\log d)^2 q^{-3/4})M$ gives
$O((\log d)^2 q^{-7/4})S+O((\log d)^2 q^{1/4})\bar h$ after averaging.

\subsection*{Paying for the matching classes}
We have
\begin{equation}\label{eq:A}
 A=\frac1q\sum_{ij}\left[R_{ij}\log(qR_{ij})-R_{ij}+1/q\right]
              \ge (1-o_d(1))\frac{\log d}{q} S .
\end{equation}
For $0\le x\le (\log d)^{-2}$ the bracket as a function of $x$ is at
least $\frac12 (\log d)^2(x-1/q)^2$, by its second derivative. For
$x>(\log d)^{-2}$ it is at least $x(\log q-2\log\log d-1)$ and
$x\ge(x-1/q)^2$ for $x\le1$ in this range. Also
$J_\delta\le S/(1-2\delta-1/q)^2$. Consequently
\eqref{eq:split}, \eqref{eq:proper} and \eqref{eq:total} imply
\[
 \Phi-2s
 \le \left[-1+\tfrac12+
   \frac{1/2-\gamma}{(1-2\delta)^2}+o_d(1)\right]\frac{\log d}{q} S
       -(\tfrac12-o_d(1))d\bar h .
\]
For sufficiently small $\delta$ the bracket is strictly negative.
Equality requires $R_{ij}=1/q$ and $v_a=w_a$ everywhere, and
Lemma~\ref{lem:split} then requires $\pi_a=\nu_a$.
This proves uniqueness of the global maximum at exact balance.

\section{The quadratic form and the cycle operator}\label{sec:local}
We now work at fixed $d,q$. The Gaussian calculation uses only
the stub counts. Its determinant will also identify the cycle
statistics needed for a high probability statement.
The calculation has a useful interpretation. Two stubs drawn
at the same vertex are exchangeable, but their targets are
correlated because the word must cover all letters. Following
an edge and then sampling the next stub alternates reversal
with precisely this correlation operator.

There are $[q(q-1)]^m$ directed compatible pairs. Index vectors
by these pairs and write $E_0=[q(q-1)]^m/2$ for the number of
unoriented pairs. Let $\mathcal H=\one^\perp$ be the zero-sum
space, $\mathcal R$ the permutation reversing a pair,
$P=(I+\mathcal R)/2$ and $\mathcal S=P\mathcal H$. Then
$\dim\mathcal S=E_0-1$. The mean count per directed pair is
$\ell=nd/(2E_0)$. Put
\[
          X=(N-\ell\one)/\sqrt{\ell}.
\]
Under the independent experiment in \eqref{eq:exact} the covariance
of $X$ on $\mathcal H$ is
\begin{equation}\label{eq:V}
                V=I+(d-1)F_m .
\end{equation}
Here $F_m$ is the transition matrix from the directed type of a
first stub to that of a distinct second stub at the same centre.
It is symmetric since the stubs are exchangeable with uniform
one-stub marginal. To see \eqref{eq:V}, expand the outer product
of the count vector at a vertex. The $d$ same-stub terms contribute
$I$, the $d(d-1)$ other terms contribute $(d-1)F_m$, and subtracting
the mean has no effect on $\mathcal H$.

In the single-colouring case let $B$ average over the second
coordinate at fixed centre. Then
\[
 F_1=B+\theta(I-B),\quad
 \theta=\frac{p_{d-1}/p-1}{q-2},\quad
 -O((\log d)/q^2)\le\theta\le0 ,
\]
where $p_{d-1}$ is the uniform coverage probability in $d-1$
draws. Indeed the probability the two target labels coincide,
given coverage, is $p_{d-1}/((q-1)p)$ by merging the two draws.
Moreover $p-p_{d-1}$ is the probability a particular label alone
is missing in $d-1$ draws, by revealing the last draw.
Lemma~\ref{lem:avoid} bounds this by $O(e^{-d/q})p$. For two colourings
$F_2=F_1\otimes F_1$, since the two coordinates of the uniform
word are independent. These descriptions give $V>0$ on
$\mathcal H$.

Set $T_m=\mathcal R F_m$, with the reversal on the appropriate
space, and $T=T_1$. The matrix $T$ advances a directed edge
$(i,j)$ to $(j,h)$ using the conditional law of the next stub
at $j$. We have $T_2=T\otimes T$ in the natural order.
Let $T_0$ denote $T$ restricted to the orthogonal complement of
constants in its single-colouring space.
\begin{lemma}\label{lem:spectrum}
Every eigenvalue of $T_0$ has modulus $O(\sqrt{\log d}/q)$, and any
positive real eigenvalue is at most $|\theta|$. In particular
$(d-1)\rho(T_0)^2<1$ where $\rho$ denotes spectral radius.
\end{lemma}
\begin{proof}
For each zero-sum vector $f$ on $[q]$ consider the functions
$f(i),f(j)$ on directed edges. Their span is invariant since
$T f(i)=f(j)$ and $T f(j)=\theta f(i)-(1-\theta)f(j)/(q-1)$, using
the two functions as inputs. Thus the eigenvalues on this space
satisfy
\[
         \lambda^2+\frac{1-\theta}{q-1}\lambda-\theta=0 .
\]
The roots have the asserted modulus bound and neither is positive
real. Take a basis of zero-sum vectors. The corresponding subspaces
span the functions of either endpoint modulo constants, with no
linear dependence since $q\ge3$. On the orthogonal complement
of all endpoint functions $T=\theta\mathcal R$, which proves the
remaining assertions.
\end{proof}

\begin{lemma}\label{lem:det}
For $m=1,2$ the operator $2PV^{-1}P-I$ on $\mathcal S$ is positive
definite, and
\begin{equation}\label{eq:det}
 \det_{\mathcal H} V\ \det_{\mathcal S}(2PV^{-1}P-I)
           =\det_{\mathcal H}(I-(d-1)T_m).
\end{equation}
\end{lemma}
\begin{proof}
On $\mathcal H$, the matrix $2PV^{-1}-\mathcal R$ is block upper
triangular in the symmetric and antisymmetric decomposition, with
diagonal blocks $2PV^{-1}P-I$ and $I$. Multiply on the right by
$V$ to get $I-(d-1)\mathcal R F_m$. This gives the determinant.
Replace $d-1$ by $t\in[0,d-1]$ throughout, keeping $F_m$ fixed.
Then $I+tF_m$ stays positive on $\mathcal H$. On that space the
eigenvalues of $T_m$ are those of $T_0$ for $m=1$, and for $m=2$
two copies of these and the pairwise products. By
Lemma~\ref{lem:spectrum} no positive real eigenvalue is at least $1/(d-1)$.
Thus the determinant never vanishes. At $t=0$ the symmetric block
is the identity. Its eigenvalues remain positive by continuity.
\end{proof}

\subsection*{Relaxing balance}
Here are details connecting this matrix to the rate in
\eqref{eq:phi}. Write $W$ for the count vector contributed by one
decorated vertex. The relative entropy of a law on decorated vertices
against the independent experiment is
$\KL(x\|u_{q^m})+\sum_a x_a\KL(\pi_a\|\nu_a)$. At fixed mean
$\E W=dy$, its minimum is the Cram\'er rate
\[
 I(dy)=\sup_{u\in\mathcal H}
     \left(\langle u,dy\rangle-\log\E e^{\langle u,W\rangle}\right),
\]
where the expectation inside the logarithm uses the original law.
Near $y_0=\one/(2E_0)$ this follows directly by exponential tilting.
The gradient of $\log\E e^{\langle u,W\rangle}$ maps a neighbourhood
of zero in $\mathcal H$ invertibly onto a neighbourhood of $dy_0$
in the affine space of total $d$, since its Hessian there is
$dV/(2E_0)$. The tilt has the prescribed mean and the chain rule for
relative entropy proves minimality. The Hessian of $I$ at $dy_0$
on $\mathcal H$ is $2E_0 V^{-1}/d$ by inverse differentiation.
Maximizing \eqref{eq:phi} at fixed symmetric $y$ therefore gives
\begin{align}
 n(\Phi_{\max}(y)-ms)
 &=-nI(dy)+\tfrac{nd}2\KL(y\|y_0)\nonumber\\
 &=-\tfrac12 X^{\mathsf T}V^{-1}X+\tfrac14\|X\|^2
               +O_{d,q}(\|X\|^3/\sqrt n).
 \label{eq:local}
\end{align}
Thus a fixed neighbourhood of $y_0$ has a strict quadratic maximum
on the entire symmetric space, with no balance constraints.

Outside this neighbourhood the exact-balance result gives a
strict rate loss by compactness. Indeed one can use the joint law
of centre and word as the variable, and all entropies in
\eqref{eq:phi} are continuous there, also at zero centre mass.
If the strict loss did not persist for some sufficiently small
$\eta>0$, a sequence with $\eta\downarrow0$ would have a limit
contradicting uniqueness at exact balance. Choose a common such
$\eta$ for both moments. It follows that outside
$\|X\|\le \log n$ the contribution to \eqref{eq:exact} is
$o(e^{nms})$, using the polynomial number of profiles and
\eqref{eq:local}. Inside this ball the balance constraint is
automatic for large $n$.

\section{The lattice and the prefactor}\label{sec:lattice}
The exponential rates alone give no useful second moment ratio.
Here we evaluate the constants, taking care with the lattice.
For instance a row of the stub array counts all stubs of a class
and is necessarily a multiple of $d$. Omitting this restriction
in just one of the two Gaussian calculations would give a
spurious factor in the answer.

\begin{lemma}\label{lem:lat}
In the hyperplane of total $nd$ the affine lattice of sums of $n$
independent $W$'s consists of integer arrays whose row sums are
multiples of $d$. Its covolume is $\sqrt{2E_0}\,d^{q^m-1}$.
The intersection with symmetric arrays is nonempty for $nd$ even
and has covolume $2^{(E_0-1)/2}\sqrt{E_0}\,d^{q^m-1}$ in its affine span.
Here the affine lattice means a translate of the group generated
by differences of possible values, without imposing positivity.
Its covolume is the Euclidean volume of a fundamental parallelepiped
in the affine span.
\end{lemma}
\begin{proof}
Within a given row, reserve $q-1$ positions covering all letters in
each coordinate. Since $d>q-1$ another position can be varied freely.
Thus all unit transfers within a row are differences of words.
Changing the centre transfers $d$ units of row total. These
differences generate the lattice claimed. The zero-sum integer
lattice in $2E_0$ coordinates has covolume $\sqrt{2E_0}$, by taking
the differences with the last basis vector. Requiring all row sums
to vanish modulo $d$ has index $d^{q^m-1}$, since all residue vectors
of sum zero occur.

On symmetric arrays use the $E_0$ unoriented counts, of total $nd/2$.
The signless incidence matrix of the compatibility graph maps integer
edge counts onto all integer vectors of even total. Indeed the
graph is connected and contains triangles for $q\ge3$. Between
any two vertices there is an even walk, and an alternating sum
along it gives the difference of their unit vectors. One edge
column then gives the required total two. Thus on edge vectors
of sum zero the image is the full zero-sum vertex lattice. The
modulo $d$ condition again has index $d^{q^m-1}$, and feasibility
at total $nd/2$ follows by taking a vertex vector $(nd,0,\dots,0)$.
Finally, duplicating each edge coordinate multiplies lengths by
$\sqrt2$ in dimension $E_0-1$. This gives the second covolume.
\end{proof}

\begin{proposition}\label{prop:moment}
With the balance tolerance chosen above, for $m=1,2$,
\[
           \E Y^m\sim e^{nms}
                \det_{\mathcal H}(I-(d-1)T_m)^{-1/2}.
\]
\end{proposition}
\begin{proof}
Uniformly for $\|X\|\le\log n$ on the lattice of
Lemma~\ref{lem:lat}, the independent experiment gives
\begin{equation}\label{eq:lclt}
 \PP(N)=
 (1+o_n(1))
 \frac{\sqrt{2E_0}\,d^{q^m-1}}
      {(2\pi\ell)^{(2E_0-1)/2}\sqrt{\det_{\mathcal H}V}}
                \exp(-X^{\mathsf T}V^{-1}X/2).
\end{equation}
For completeness, tilt the law of $W$ to mean $N/n$ as above.
Its parameter is $O_{d,q}(\log n/\sqrt n)$. Under the tilt
Fourier inversion in a lattice basis gives the central local
limit estimate uniformly. In detail, take the first possible
value as origin and express differences in an integer basis of
the difference lattice. In these coordinates the characteristic
function has modulus less than one off zero on the frequency
torus, because the support differences generate the full lattice.
This strict bound is uniform away from zero for all sufficiently
small tilts. Near zero the logarithm of the centred characteristic
function has quadratic part minus half the covariance form and
uniform error $O(\|\xi\|^3)$ by finite support. On
$\|\xi\|\le n^{-2/5}$ the error times $n$ is $o(1)$, and between
this ball and a fixed small ball the integral is exponentially
small in $n^{1/5}$. Integrating the Gaussian gives the central
density, multiplied in Euclidean coordinates by the covolume in
Lemma~\ref{lem:lat}. The tilted covariance converges uniformly to
the original one. Undoing the tilt costs $\exp(-n I(N/n))$.
The cubic remainder is $O_{d,q}((\log n)^3/\sqrt n)=o(1)$,
giving \eqref{eq:lclt}.

For symmetric $N$ in the same range Stirling's formula gives
\[
 \frac{\prod_{\{a,b\}}N_{ab}!}{(nd-1)!!}
  =(1+o_n(1))\frac{(2\pi\ell)^{E_0/2}}{\sqrt2}\,
              (2E_0)^{-nd/2}\exp(\|X\|^2/4).
\]
Here and below products are over compatible edges. The power
$(2E_0)^{-nd/2}$ combines with the first factor of
\eqref{eq:exact} to give $e^{nms}$. The remaining sum over
symmetric arrays is a Gaussian Riemann sum on $\mathcal S$,
of mesh tending to zero, with density
$\ell^{(E_0-1)/2}/(2^{(E_0-1)/2}\sqrt{E_0}\,d^{q^m-1})$ by
Lemma~\ref{lem:lat}. By Lemma~\ref{lem:det} the integrand has a
Gaussian tail, so one may first restrict to a fixed ball and then
let its radius grow. Translates of the lattice give the same limit.
The integral is
\[
  \int_{\mathcal S}\exp\left(-X^{\mathsf T}V^{-1}X/2+
                               \|X\|^2/4\right)\dd X
  =\frac{(4\pi)^{(E_0-1)/2}}
         {\sqrt{\det_{\mathcal S}(2PV^{-1}P-I)}} .
\]
The covolumes alone contribute the ratio
$\sqrt{2E_0}/(2^{(E_0-1)/2}\sqrt{E_0})=2^{1-E_0/2}$.
The remaining scalar factor is
\[
 \frac{(2\pi\ell)^{E_0/2}}{\sqrt2\,(2\pi\ell)^{(2E_0-1)/2}}
       \ell^{(E_0-1)/2}(4\pi)^{(E_0-1)/2}=2^{E_0/2-1}.
\]
They cancel. Equation~\eqref{eq:det} now proves the formula.
\end{proof}

\section{Cycles and high probability}\label{sec:cycles}
Let $X_j$ count cycles of length $j$ in the pairing, counting a
loop as a $1$-cycle and a pair of parallel edges as a $2$-cycle.
For this section the subscript on $X_j$ refers only to cycle
counts. Set
\[
 \lambda_j=\frac{(d-1)^j}{2j},\qquad
 1+\delta_j=\tr T^j.
\]
In particular $\delta_1=-1$. For $j\ge2$ we have $\delta_j>-1$,
since the complete type graph has a closed walk of every such
length and all the compatible transitions have positive probability
when $d\ge q+1$.

\begin{lemma}\label{lem:cycles}
The finite-dimensional laws of the cycle counts under the pairing
law converge to independent Poisson variables of means $\lambda_j$.
Under the law with density $Y/\E Y$ the same holds with means
$\lambda_j(1+\delta_j)$.
\end{lemma}
\begin{proof}
We compute joint falling factorial moments, writing
$(a)_h=a(a-1)\cdots(a-h+1)$. In the unweighted law a cycle of
length $j$ can be specified in
$(n)_j[d(d-1)]^j/(2j)$ ways, and its specified stub pairs occur
with probability $\prod_{i=0}^{j-1}(nd-2i-1)^{-1}$. These
conventions cover $j=1,2$. For a fixed list of vertex-disjoint
cycles the leading factors multiply. Overlaps of distinct cycles
have a component with more edges than vertices, giving $O(1/n)$
in total, by counting vertex choices and prescribed pairs.

Under the weighted law, first generate a decorated configuration
as in \eqref{eq:exact} for $m=1$, with the indicated factorial
weights and symmetry constraint. Then match opposite pools by
independent uniform bijections. The empirical joint law of centre
and word concentrates exponentially at its uniform value, by
uniqueness of the maximum, compactness and Proposition~\ref{prop:moment}.
Thus at a fixed number of distinct vertices their joint laws converge
to independent copies of the uniform law, by exchangeability and
sampling without replacement. Also $N_{ab}/n\to d/(q(q-1))$ for each
compatible pair. Outside any fixed small neighbourhood the
exponentially small probability absorbs the polynomial bound on
cycle counts.

For a directed traversal with consecutive centre colours $i,j,h$,
the probability at the middle vertex of centre $j$ and specified
incoming and outgoing stub targets $i,h$ tends to
\[
                 \frac{1}{q(q-1)}T_{(i,j),(j,h)}.
\]
Each prescribed edge then costs asymptotically $q(q-1)/(nd)$ in the
matching, since a fixed number $t$ of prescribed matches in one
pool has probability $1/(N_{ab})_t$. The factors $q(q-1)$ cancel
and summing the remaining products around the cycle gives
$\tr T^j$. Loops are impossible. For fixed disjoint cycles the
same computation multiplies, and on profiles with pool sizes of
order $n$ the overlapping contribution is again $O(1/n)$.
This proves all the claimed factorial moments and hence the
Poisson limits.
\end{proof}

By Proposition~\ref{prop:moment} and the tensor decomposition in
Lemma~\ref{lem:det},
\begin{align}
 \lim_{n\to\infty}\frac{\E Y^2}{(\E Y)^2}
 &=\det(I-(d-1)T_0\otimes T_0)^{-1/2}\nonumber\\
 &=\exp\left(\sum_{j\ge1}\lambda_j\delta_j^2\right)<\infty .
 \label{eq:ratio}
\end{align}
Indeed $\tr T_0^j=\delta_j$ and the logarithmic determinant series
converges absolutely by Lemma~\ref{lem:spectrum}. The cancellation
of the two one-coordinate determinants is done \emph{before}
expanding the logarithm.

Why is the exact equality in \eqref{eq:ratio} important?
Observing a few cycle counts explains part of the variance of
$Y/\E Y$. The equality says that as the number of observed
lengths grows, the unexplained variance tends to zero. Here is
the argument in detail. Write $Z_j$ for independent Poisson variables of
means $\lambda_j$. The likelihood ratio for the two limiting
laws on the first $h$ coordinates is
\[
 W_h=\prod_{j\le h}(1+\delta_j)^{Z_j}e^{-\lambda_j\delta_j},
                    \qquad 0^0=1.
\]
This mean-one martingale has second moment
$\exp(\sum_{j\le h}\lambda_j\delta_j^2)$, so it converges in
$L^2$ to $W_\infty$. This limit is positive whenever $Z_1=0$,
almost surely. Indeed $\delta_j\to0$ and for $j\ge2$ the log
of the $j$th factor is
\[
 \lambda_j(\log(1+\delta_j)-\delta_j)
              +(Z_j-\lambda_j)\log(1+\delta_j).
\]
The deterministic series is absolutely summable by \eqref{eq:ratio}.
The independent centred terms have summable variances by the
same estimate, so their series converges almost surely.

For any bounded function $g$ of the first $h$ coordinates, the two
Poisson limits of Lemma~\ref{lem:cycles} and \eqref{eq:ratio} give
\[
 \lim_n \E\left[\left(Y/\E Y-g(X_1,\ldots,X_h)\right)^2\right]
       =\E[(W_\infty-g(Z_1,\ldots,Z_h))^2].
\]
Truncations of $W_h$ make the right side arbitrarily small as
$h$ and then the truncation level grow. It follows by approximation
that $Y/\E Y$ converges jointly with $X_1,X_2$ to
$W_\infty,Z_1,Z_2$ (test against bounded Lipschitz functions).
Simplicity is exactly $X_1=X_2=0$ and has positive limiting
probability. Conditional on simplicity the limit is positive
almost surely. Hence $\PP(Y=0\mid X_1=X_2=0)\to0$, as claimed
in Lemma~\ref{lem:isolated}.\qed

\section{Smaller palettes}\label{sec:cores}
For the remaining palettes we need only prevent the chain from
changing the colours of some nonempty set. We can now dispense
with the second moment.

Suppose we start from a proper colouring and delete a vertex
whenever some other colour is missing from its remaining
neighbourhood. Continue until no such vertex remains. What
survives is precisely the frozen core. Indeed, no vertex of the
core can be the first of its vertices to be deleted, and the
survivors themselves satisfy the defining property of the core.
In particular the order of deletion is immaterial.

The difficulty is that a small number of deletions could empty
an entire colour class. At that point all other vertices could
be deleted. We therefore stop as soon as any one class loses
a prescribed fraction of its vertices. We will bound the number
of colourings for which the process could reach this stopping
time, and compare with the total number of colourings.

\begin{lemma}\label{lem:corecount}
Let $B$ count proper $q$-colourings with empty frozen core.
For all sufficiently large $d$ and
\begin{equation}\label{eq:corerange}
              \log d+10\le d/q\le 2\log q,
\end{equation}
put
\[
   a=\frac15\left(1-\frac{q\log d}{d}\right),\qquad
   s_{\rm all}=\log q+\frac d2\log(1-1/q).
\]
There is an absolute constant $c>0$ such that
\begin{equation}\label{eq:corecount}
        \E B\le \exp\left\{n\left(s_{\rm all}
                   -c\,\frac{a^2d}{q^2}+o_n(1)\right)\right\}.
\end{equation}
\end{lemma}

\begin{proof}
Allow at most a fraction $a$ of each class to be deleted. By \eqref{eq:corerange} we have $d/(2\log d)\le q<d$ and
\begin{equation}\label{eq:corebudget}
  0<a<1/10,\qquad
  t:=\frac{ad}{q}=\frac{d/q-\log d}{5}\ge2 .
\end{equation}
The key is to put random marks on the stubs in the pairing model.
Before any deletion is made, these marks will identify a small
set of vertices containing all those that could be deleted up
to the stopping time.

\stage{1}{Count the colourings with uneven classes or pools.}
Fix the sizes $n_i$ of the colour classes and the numbers
$N_{ij}=N_{ji}$ of edges between classes $i$ and $j$. In a proper
colouring $N_{ii}=0$ and $\sum_j N_{ij}=dn_i$. Call these data
the profile. Put $x_i=n_i/n$ and, for $n_i>0$, write
\[
 v_{ij}=\frac{N_{ij}}{dn_i},\qquad
 w_{ij}=\frac{x_j}{1-x_i}\quad(j\ne i).
\]
Of the two probability vectors $v_i=(v_{ij})_{j\ne i}$ and
$w_i=(w_{ij})_{j\ne i}$, the first is the law of the colour
seen across a uniform stub from class $i$. The second is the
colour law of a uniform vertex outside that class.

We may restrict attention to profiles satisfying
\begin{equation}\label{eq:coreprofile}
     |qx_i-1|\le a/2\quad\text{for all }i,\qquad
     qv_{ij}\ge 1-a\quad\text{for all }i\ne j.
\end{equation}

To see this, use the profile count in the proof of
Lemma~\ref{lem:poor} with all vertices active. Up to an additive
$O_{d,q}(\log n/n)$, the logarithm of the expected number of
proper colourings of this profile divided by $n$ is
\begin{align*}
 F&= H(x)-\frac d2\sum_i x_i\sum_{j\ne i}v_{ij}\log\frac{v_{ij}}{x_j}\\
 &=H(x)+\frac d2\sum_i x_i
        \big(\log(1-x_i)-\KL(v_i\|w_i)\big)\\
 &\le s_{\rm all}-\frac d2\left(\sum_i(x_i-1/q)^2
                       +\sum_i x_i\KL(v_i\|w_i)\right).
\end{align*}
Empty rows and terms with $v_{ij}=0$ contribute zero.
The first equality uses $y_{ij}=x_i v_{ij}$ for the fraction
of stubs directed from $i$ to $j$. For the inequality use $H(x)\le\log q$
and
\[
 \sum_i x_i\log(1-x_i)\le\log\left(1-\sum_i x_i^2\right)
        \le\log(1-1/q)-\sum_i(x_i-1/q)^2 .
\]
If the first bound in \eqref{eq:coreprofile} fails, the sum of
squares is at least $a^2/(4q^2)$. Otherwise
$w_{ij}\ge(1-a/2)/q$. A failure of the second bound then gives
\[
 \begin{aligned}
  \KL(v_i\|w_i)&\ge\sum_{j\ne i}(\sqrt{v_{ij}}-\sqrt{w_{ij}})^2\\
       &\ge \frac1q\left(\sqrt{1-a/2}-\sqrt{1-a}\right)^2
       \ge \frac{a^2}{16q}.
 \end{aligned}
\]
The first inequality follows from $-\log z\ge 1-z$ applied to
$\sqrt{w_{ij}/v_{ij}}$ in the positive entries. Since
$x_i\ge1/(2q)$ in this case and there are only polynomially many
profiles, the excluded profiles already satisfy
\eqref{eq:corecount}. We also record that the calculation up to
the bound by $s_{\rm all}$ works for every $q\ge2$.

\stage{2}{Expose the matching as vertices are deleted.}
Fix a colouring and a profile satisfying \eqref{eq:coreprofile}.
Conditional on these data, the $dn_i$ stubs of class $i$ receive
a uniform arrangement of $N_{ij}$ labels $j$ for each $j\ne i$,
independently across classes. The stubs labelled $j$ form the
pool $i\to j$. Given the labels, the bijections between opposite
pools are independent and uniform.

As before, to estimate a probability we may first draw the labels
independently with law $v_i$ on class $i$ and then condition on
the prescribed totals, at a polynomial cost.

Reveal all the labels but none of the matches. Give every stub
an independent uniform mark in $[0,1]$, hidden from the deletion
rule. A vertex of colour $i$ can be deleted if some $j\ne i$ is
absent from the labels on its unmatched stubs. Choose the first
such surviving vertex in a fixed ordering. For each of its unmatched stubs,
in a fixed order, take as partner the unmatched stub of
\emph{least mark} in the opposite pool. Remove the pair and continue. After the
deletions stop, complete the remaining bijections uniformly.

This generates the correct law. Given the labels, the orders
of the marks in the pools are initially independent uniform
orders. At each step the initiating stub is specified by the
history of labels and pairs. Removing this stub without looking
at its rank leaves a uniform order. In the opposite pool the
first stub is uniform, and conditional on its identity the
remaining order is uniform. Thus the assertion about the orders
persists by induction. In particular every request has a uniform
partner among the remaining possibilities. At the end of each
deletion the unexposed pairs are exactly the edges between
surviving vertices, so the labels give precisely the information
needed for the next deletion.

\stage{3}{Bound the marks used by the first deletions.}
Stop also if the number of deletions in any class $i$ first
reaches $r_i=\lceil a n_i\rceil$. Call a stub \emph{early} if
its mark is at most $3a$. We claim that, except with
probability at most $\exp(-c\,adn/q^2)$, both of the following
hold in every pool $i\to j$.
\begin{enumerate}
\item At least $2.7aN_{ij}$ stubs are early.
\item Every set of $r_i$ vertices of colour $i$ contains at most
      $1.2aN_{ij}$ stubs in this pool.
\end{enumerate}
Indeed, conditional on the labels the first count is binomial
with mean $3aN_{ij}$. For a fixed set in the second assertion,
in the independent label experiment the count is binomial with
mean $dr_i v_{ij}=(a+o_n(1))N_{ij}$. Each failure probability
is at most $\exp(-c a N_{ij})$ by the Chernoff bounds, before
the polynomial cost of conditioning in the second assertion.
The number of sets to consider in class $i$ is at most
\[
    \binom{n_i}{r_i}
       \le\exp\big\{n_i(a\log(e/a)+o_n(1))\big\}.
\]
By \eqref{eq:coreprofile}, $N_{ij}\ge (1-a)dn_i/q$, and by
\eqref{eq:corebudget}, $\log(e/a)=O(\log\log d)=o_d(d/q)$.
The union bound therefore gives the claim, since $n_i\ge n/(2q)$.

On this event, at most $1.2aN_{ij}$ stubs in pool $i\to j$
can initiate a match up to and including the stopping deletion.
At most as many can be taken as partners, by applying the
second assertion to $j\to i$. Since $2.4<2.7$, an early stub
is always available when a partner is requested. Hence every
stub taken as a partner is early.

\stage{4}{Count the vertices that can be deleted.}
Call a vertex of colour $i$ vulnerable if for some $j\ne i$
it has no stub labelled $j$ with mark greater than $3a$.
This is a property of the original labels and marks. Until the
vertex itself is deleted, its stubs can disappear only as
partners. Thus on the event of Step~3 every vertex deleted
before we stop, including the last, is vulnerable. Indeed, if
a vertex initially has a stub of mark greater than $3a$ for
each other colour, it retains all these stubs and so cannot be
chosen. We can thus count vulnerable vertices
\emph{without} conditioning on the event of Step~3.

In the independent label experiment these events are independent
from vertex to vertex. By \eqref{eq:coreprofile} and
$(1-3a)(1-a)\ge1-4a$, their probabilities are at most
\[
 \sum_{j\ne i}(1-(1-3a)v_{ij})^d
 \le q\exp\left(-(1-4a)\frac dq\right)
 =\frac qd e^{-t}=\frac a t e^{-t}\le a e^{-t}.
\]
Let $X_i$ be the number of vulnerable vertices in class $i$.
Then $\E e^{tX_i}\le\exp(a n_i)$, so by \eqref{eq:corebudget}
\[
  \PP(X_i\ge r_i)\le e^{-a n_i(t-1)}
        \le e^{-a n_it/2}\le \exp(-c\,a^2dn/q^2).
\]
We can absorb the polynomial cost of conditioning on the totals
and the union over classes by reducing $c$.

If the two bounds of Step~3 hold and $X_i<r_i$ for every $i$,
deletion must stop with vertices remaining in every class.
Multiplying the conditional failure probability by the expected
number of colourings of each profile and summing, including the
profiles excluded in Step~1, proves \eqref{eq:corecount}.
Conditioning on simplicity costs only a bounded factor.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} in the range \eqref{eq:disconnectedrange}]
In \eqref{eq:range} we have an isolated colouring by
Lemma~\ref{lem:isolated}. For smaller palettes let $Z_{\rm all}$
be the number of proper colourings and let
$s_{\rm all}=\log q+(d/2)\log(1-1/q)$.
Fix $2\le q\le d/(\log d+10)$. The first moment calculation in
Step~1 of the proof of Lemma~\ref{lem:corecount}, summed over
profiles and conditioned on simplicity, gives
\[
     \E Z_{\rm all}\le
          \exp\{ns_{\rm all}+O_{d,q}(\log n)\}.
\]
If $d/q>2\log q$, then $s_{\rm all}<\log q-d/(2q)<0$, so with
high probability there is no proper colouring. Hence we may
assume \eqref{eq:corerange} and use Lemma~\ref{lem:corecount}.

First suppose that $d\le(2q-1)\log q-2$. Since $q\ge d/(2\log d)$
and $2>2\log 2$, we are strictly below the threshold
\[
       d_{\rm RSB}(q)=(2q-1)\log q-2\log 2+o_q(1)
\]
of Chen, Wang and Zhang. Their count for the uniform simple
$d$-regular graph~\cite[Theorem~4.3(3) and Definition~2.5]{cwz},
at edge weight zero, gives
\[
                \frac1n\log Z_{\rm all}
                   \ \xrightarrow{\ \mathrm{p}\ }\ s_{\rm all}.
\]

As $a^2d/q^2$ is positive at fixed $d,q$, Markov's inequality
and \eqref{eq:corecount} give $B<Z_{\rm all}$ with high probability.
Thus some colouring has nonempty core.

Now suppose that $(2q-1)\log q-2<d\le2q\log q$. We no longer
need a lower bound on the number of colourings. Indeed,
\begin{align*}
 s_{\rm all}
 &\le \log q+\big((q-\tfrac12)\log q-1\big)\log(1-1/q)\\
 &=\frac1q+O\left(\frac{\log q}{q^2}\right).
\end{align*}
On the other hand, $d/q=(2+o_q(1))\log q$ and
$\log d=(1+o_q(1))\log q$. Hence $a=1/10+o_q(1)$ and
\[
        \frac{a^2d}{q^2}
           =\left(\frac1{50}+o_q(1)\right)\frac{\log q}{q}.
\]
The saving in \eqref{eq:corecount} exceeds the entire exponent
$s_{\rm all}$. Thus $\E B$ tends to zero. With high probability
every proper colouring has a nonempty core in this range, if
there are any proper colourings at all.

We can intersect these events for the finitely many $q$ at fixed
$d$. Throughout \eqref{eq:disconnectedrange} we have found a
colouring with a nonempty core. No vertex of the core can be the
first to change colour, and all $q$ colours occur there. Thus
the $q!$ permutations of this colouring lie in distinct components.

The indicator of a component has positive variance and zero
Dirichlet form, so $\gap(P)=0$. Starting in a component of
$\mu$-mass at most $1/q!$, the chain stays there for all time.
Its distance from $\mu$ is therefore at least
$1-1/q!\ge1/2$, proving $t_{\rm mix}(1/4)=\infty$.
\end{proof}

\section*{Acknowledgements}

MJ would like to thank Amin Coja-Oghlan, Ross Kang and
Matthew Kwan for enlightening discussions on this problem
during the MATRIX--MFO Tandem Workshop \emph{Combinatorial
Interchange}.

\appendix
\section{Graph estimates from a uniform pairing}\label{sec:graphproof}
We give the random graph estimates used in Parts~I--III. The proof of
\eqref{eq:expander} is the small and large products argument of
Kahn and Szemer\'edi, in the spirit of Cook, Goldstein and
Johnson~\cite{cgj}. We give a weighted variant separately, as it
is important there to allow weights chosen after seeing the graph.

\subsection*{Pairings}
In the pairing model of Section~\ref{sec:transferone}, conditioning
on simplicity costs only a bounded factor at fixed $d$~\cite{wormald}. Count a loop by its stub pair and
a double edge by its two stub pairs, counting all pairs even in
a higher multiplicity. Their respective expected counts tend to
$(d-1)/2$ and $(d-1)^2/4$. Indeed the numbers of prescriptions are
$n\binom d2$ and $2\binom n2\binom d2^2$, and $j$ specified
disjoint pairs occur with probability
\begin{equation}\label{eq:pair}
        [(dn-1)(dn-3)\cdots(dn-2j+1)]^{-1}.
\end{equation}
For every fixed $k$ the $k$th factorial moment of their total
count tends to the $k$th power of the sum of the two limits.
Vertex-disjoint prescriptions give this limit by the same count.
Any consistent overlap of distinct prescriptions produces a union
with more edges than vertices in at least one component and at
least as many in the others. Its contribution is $O_d(1/n)$ for
each of finitely many patterns. Inclusion--exclusion truncated at
odd and even orders, followed by $k\to\infty$, gives limiting
simplicity probability $\exp(-(d-1)/2-(d-1)^2/4)>0$.
A connected pattern with $v$ vertices and $e$ edges has
$O_{d,v,e}(n^{v-e})$ expected copies by \eqref{eq:pair}.
A ball of fixed radius has bounded size at fixed $d$. With two
cycles it contains a connected pattern with $e>v$, so with high
probability every such ball has at most one cycle. The expected
number of vertices whose ball contains a cycle is bounded as
well, by counting rooted patterns with $e\ge v$.

Recall also the counting bound from Section~\ref{sec:paths}.
For an integer $h$ with $ht\le d/4$,
\begin{equation}\label{eq:smallpair}
 \PP(\exists S,\ |S|=tn,\ e_G(S)\ge h|S|)
 \le\left[\frac e t\left(\frac{edt}h\right)^h\right]^{tn}
\end{equation}
in the pairing model. For $0<t\le d^{-2}$ use $h=6$.
For $0<t\le \sqrt{\log d}/d$ use $h=\lceil10 \log d/\log\log d\rceil$.
In both cases the bracket increases with $t$ and is smaller
than $1/2$ at the right endpoint for large $d$. In the second
case its logarithm there is at most $(-4+o_d(1))\log d$. Summing as
in Section~\ref{sec:paths} proves the corresponding sparsity
bounds with high probability.

\subsection*{A switching estimate}
Write $N=dn$ and let $\sigma$ map each stub to its partner.
Give each possible unordered pair $ab$ a real weight $w_{ab}=w_{ba}$,
setting $w_{aa}=0$. We need a bound governed by the sum of the
squares of the weights. A bound using just the largest weight
would lose too much for a vector with a few large entries.

\begin{lemma}\label{lem:switch}
Put
\[
 Y=\sum_{a<b} w_{ab}\one_{\{\sigma(a)=b\}},\quad
 V_2=\frac1{N-1}\sum_{a<b}w_{ab}^2,\quad b_0=\max_{a,b}|w_{ab}|.
\]
For $u>0$, if $b_0>0$, then
\[
 \PP(|Y-\E Y|>u)\le2\exp\{-c u^2/(V_2+b_0u)\}.
\]
\end{lemma}
\begin{proof}
We use the coupling idea of Cook, Goldstein and Johnson \cite{cgj}.
Force $a,b$ to be partners, joining their former partners if
necessary. The resulting matching is uniform given the pair,
by permutation symmetry. Its weight $Y^{ab}$ differs from $Y$
by at most $4b_0$. Write $\E_z$ for expectation under the density
$e^{zY}/\E e^{zY}$. For $|z|\le 1/(4b_0)$ this observation gives
\[
 \PP_z(\sigma(a)=b)=\frac{1}{N-1}\E_z e^{z(Y^{ab}-Y)}
                 \le \frac{e}{N-1}.
\]
In particular a partner is still nearly uniform in the sense of
this upper bound, even after the change of law.

Differentiate $K(z)=\log\E e^{zY}$ and use the same identity
once more. Since $|e^t-1|\le e|t|$ for $|t|\le1$,
\[
 |K'(z)-K'(0)|\le
  \frac{e|z|}{N-1}\sum_{a<b}|w_{ab}|\E_z|Y^{ab}-Y| .
\]
The sum is at most $C\sum_{a<b}w_{ab}^2$. Indeed the new
pairs cost at most $|w_{ab}|+|w_{\sigma(a)\sigma(b)}|$.
Since $\sigma$ permutes the unordered pairs, Cauchy--Schwarz
bounds their contribution to the sum by $2\sum_{a<b}w_{ab}^2$. The removed weights are bounded by
$|w_{a\sigma(a)}|+|w_{b\sigma(b)}|$. Their total contribution
is at most
\[
 \frac{e}{N-1}\sum_a\left(\sum_{b\ne a}|w_{ab}|\right)^2
                        \le 2e\sum_{a<b}w_{ab}^2 .
\]
These bounds also cover a pair already present, where the change
is zero. Integrate to get
$K(z)-z\E Y\le C z^2 V_2$. Apply the exponential Markov bound
with both signs of $z$, taking its magnitude a small absolute
constant times $\min(u/V_2,1/b_0)$.
\end{proof}

For a symmetric real array $C=(c_{ij})$ on the vertices, give
a pair at $i,j$ weight $2c_{ij}$. If $A$ counts matched edges,
with each loop counted twice, then
\begin{equation}\label{eq:pairweighted}
 Y=\sum_{i,j}A_{ij}c_{ij},\qquad
 \E Y=\frac{d^2\sum_{i,j}c_{ij}-d\sum_i c_{ii}}{dn-1},\qquad
 V_2\le\frac{2d^2}{dn-1}\sum_{i,j}c_{ij}^2 .
\end{equation}

\subsection*{The ordinary spectral estimate}
Write $e(X,Y)=\one_X^\T A\one_Y$, counting both orders when
applicable. We need one upper tail estimate for all pairs of
nonempty sets. For $a=|X|\le b=|Y|$ and $\mu_0=dab/n$, with
high probability either
\begin{equation}\label{eq:discrep}
   e(X,Y)\le C_0\mu_0
   \quad\text{or}\quad e(X,Y)\log\frac{e(X,Y)}{\mu_0}
                              \le C_1 b\log(en/b).
\end{equation}
Indeed, if $e(X,Y)\ge t$ then at least $\lceil t/2\rceil$
distinct matched pairs join the sets. For $t>C_0\mu_0$ a
possible event requires $b<n/C_0$ since $t\le da$. Prescribe
$\lceil t/2\rceil$ disjoint pairs out of at most $d^2ab$
possibilities. Using \eqref{eq:pair} and dividing by the
factorial of their number gives probability at most
$(4e\mu_0/t)^{t/2}$ for $C_0$ large. Apply this to the smallest
integer $t$ violating both bounds. There are at most
$\exp(2b\log(en/b))$ choices at fixed sizes. Take $C_0,C_1$
sufficiently large and sum over the at most $n^2$ sizes.

Take a Euclidean unit vector $x$. First keep only products
$x_i x_j$ of magnitude at most $\sqrt d/n$, setting the others
to zero in $C$. In \eqref{eq:pairweighted}, $V_2=O(d/n)$ and
the mean differs from $(d/n)\sum c_{ij}$ by $O(1/n)$ since
$\sum |c_{ij}|\le n$ and $\sum_i |c_{ii}|\le1$.
Lemma~\ref{lem:switch} with $u=K\sqrt d$ gives a tail at most
$2\exp(-cK n)$ for $K\ge1$. Choose a fixed $1/4$-net of the
unit sphere of size at most $9^n$. A maximal $1/4$-separated
set works by packing disjoint balls of radius $1/8$ in a ball
of radius $9/8$. Taking $K$ sufficiently large proves the
centred small product bound $O(\sqrt d)$ on the entire net.

For larger products the centring term costs at most
$\sqrt d\sum_{i,j}x_i^2x_j^2=\sqrt d$. We bound the contribution
of $A$ in absolute value, for every $x$ at once. Let $S_i$ contain
the coordinates with magnitudes in
$(2^{i-1}/\sqrt n,2^i/\sqrt n]$ for $i\ge1$, and put all smaller
coordinates into $S_0$. Write $a_i=4^i|S_i|/n$, so
$\sum_i a_i\le5$. Only pairs with $2^{i+j}>\sqrt d$ enter.
By symmetry consider nonempty levels with $|S_i|\le |S_j|$.
Put
\[
  \Lambda=\frac{e(S_i,S_j)n}{d|S_i||S_j|},\qquad
  h=\frac{2^{i-j}}{\sqrt d},\qquad
  B_j=\log(en/|S_j|).
\]
After division by $\sqrt d$ the contribution is at most
\[
   T_{ij}=\frac{2^{i+j}e(S_i,S_j)}{n\sqrt d}
      =\frac{a_i a_j\Lambda}{h4^j}.
\]
If $\Lambda\le C_0$ this is at most $C_0a_i a_j$. If $h\ge1$,
use $e(S_i,S_j)\le d|S_i|$ to get $T_{ij}\le a_i/h$, summable
geometrically over $j$ at fixed $i$. Otherwise \eqref{eq:discrep}
gives $T_{ij}\le C_1 h a_j B_j/\log\Lambda$.
\begin{itemize}
\item When $\log\Lambda\ge B_j/4$, sum $O(h a_j)$ first over
$i$ with $h<1$.
\item When $h\le2^{-j}$, sum $O(h a_j B_j)$ first over $i$.
The result is summable over $j$ since
$a_jB_j=a_j\log(e4^j/a_j)=O(1+j)$.
\item In the remaining case $\Lambda<(e4^j/a_j)^{1/4}$ and
$h>2^{-j}$. Substitution in the exact expression for $T_{ij}$
gives $T_{ij}\le C a_i a_j^{3/4}2^{-j/2}$, again summable.
\end{itemize}
Thus the full centred quadratic form is $O(\sqrt d)$ at each
net point. Approximating a unit eigenvector of greatest absolute
eigenvalue changes that form by at most half the operator norm.
Move this error to the left and condition on simplicity. This
proves \eqref{eq:expander}.

\subsection*{The weighted estimate}
\begin{proof}[Proof of \eqref{eq:cut} and Lemma~\ref{lem:weighted}]
Write $M=M_G$. We can take $\log d\le D\le d$, replacing $D$ by
$\min(D,d)$ if necessary.
Let $X$ be a set and $b$ a nonnegative vector supported on $Y$
with nonzero entries in
$\{1,2,\ldots,2^h\}$ for $0\le h\le\lceil\log_2 d\rceil$.
We allow $X,Y$ to intersect. Write $m=|X|+|Y|$.
With high probability all such tests satisfy
\begin{equation}\label{eq:test}
 |\one_X^{\mathsf T}M b|
 \le C\left(\sqrt{\frac dn |X|\|b\|_2^2 m\log d}
                   +2^h m\log d\right).
\end{equation}
For $m\le n/d^2$ use that every nonempty set of size
$s\le n/d^2$ spans fewer than $6s$ edges with high probability.
Indeed the pairing union bound in \eqref{eq:smallpair}
gives $[(e/x)(edx/6)^6]^s$ at $x=s/n$, which is summable with
sum $o_n(1)$ by splitting at $\sqrt n$. Apply this to $X\cup Y$
and use $dm/n\le 1/d$ to bound the centring term.

For larger $m$ take
$C=(\one_X b^\T+b\one_X^\T)/2$ in \eqref{eq:pairweighted}.
Then $V_2\le C' (d/n)|X|\|b\|_2^2$, the maximum pair weight
is at most $2^{h+1}$ and the mean differs from the centring
term by $O(2^h m/n)$. Apply Lemma~\ref{lem:switch}.
At each $m>n/d^2$ the number of tests is at most
$\exp(C_0 m\log d)$, by $\binom{2n}{m}(2d)^m$ choices for a fixed
$h$. Take the deviation to be a sufficiently large multiple of the sum
in parentheses in \eqref{eq:test} and sum over $m,h$.

We will use a fractional version. Suppose $0\le p_x\le1$,
and $b_y$ is a random choice of $0$ or a fixed integer
$B_y\in[1,2^h]$, the latter with probability $\beta_y$. Choose
$X$ by independent inclusion with probabilities $p_x$, independently
of the entire vector $b$, and let $Y$ be its nonzero support.
Write $P_0=\sum p_x$, $R_0=\sum\beta_y$ and
$V_0=\sum\beta_y B_y^2$. Averaging \eqref{eq:test} gives
\begin{equation}\label{eq:frac}
 |p^{\mathsf T} M \E b|
  \le C\left(\sqrt{\frac dn P_0 V_0(P_0+R_0)\log d}
                           +2^h (P_0+R_0)\log d\right).
\end{equation}
Indeed $\E\sqrt{|X|\|b\|_2^2 m}\le
(\E[|X|\|b\|_2^2]\E m)^{1/2}$ and the first expectation factors.
This averaging is deterministic on the graph event just proved.
Taking all $B_y=1$ with $h=0$ proves \eqref{eq:cut}.

Take both inclusion vectors equal to $z$ and all $B_y=1$.
Writing $Z=\sum z_x$, the assumption gives $z^{\mathsf T}A_G z\le DZ$.
For $Z>0$ we obtain $dZ/n\le D+C(\sqrt{dZ(\log d)/n}+\log d)$, hence
\begin{equation}\label{eq:mass}
       dZ/n\le C D,\qquad \sum_y |M_{xy}|z_y\le C D
                                      \quad(z_x>0).
\end{equation}
The case $Z=0$ is immediate.

\par\medskip\noindent\emph{Summing the levels.}
Normalise $\sum z_xu_x^2=1$, the zero case being trivial, and
write
\[
 X_i=\{x:2^i\le |u_x|<2^{i+1}\},\quad
 Z_i=\sum_{x\in X_i}z_x,\quad R_i=\sum_{j\ge i} Z_j .
\]
Only finitely many $X_i$ are nonempty. We have
$\sum_i4^i Z_i\le1$ and $\sum_i4^i R_i\le4/3$.
Take $h=\lfloor\log_2\sqrt{D/\log d}\rfloor$.
For each $i$ group together the levels $i\le j\le i+h$ on
the right of the bilinear form and keep level $i$ on the left.
Separate the two signs on each side. On the left use
$p_x=z_x|u_x|/2^{i+1}$ on the chosen signed level and zero elsewhere.
On the right use $B_y=2^{j-i}$ and
$\beta_y=z_y|u_y|/2^{j+1}$ on the corresponding signed levels,
zero inclusion probability elsewhere. Then
$P_0\le Z_i$, $R_0\le R_i$, $V_0\le4^{-i}$.
Multiplying \eqref{eq:frac} by $4^{i+1}$ and summing the signs
bounds the absolute contribution at $i$ by
\[
 C\left(\sqrt{\frac{d\log d}{n}}\,2^i\sqrt{Z_i R_i}
                                      + 2^h 4^i R_i\log d\right).
\]
By Cauchy--Schwarz $\sum_i 2^i\sqrt{Z_iR_i}\le\sqrt{4Z/3}$,
so the sum is $O(\sqrt{D\log d})$ by \eqref{eq:mass}. The transposed
strict part is bounded in the same way by using $i<j\le i+h$.
Grouping the right levels before applying concentration avoids a
factor growing with their number.

For $j>i+h$ the absolute row estimate \eqref{eq:mass} at level $j$
bounds the contribution of the pair by
$CD\,2^{i-j}4^j Z_j$. Sum first over $i$ and then over $j$ to
get $O(D2^{-h})=O(\sqrt{D\log d})$, also for the transpose.
This proves \eqref{eq:weighted}.
\end{proof}

\end{document}